\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amssymb,amsmath,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\PassOptionsToPackage{hyphens}{url}\usepackage{url}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\hypersetup{pdftitle={Nonexistence criteria for signed difference sets},pdfauthor={Addison J. Johnson}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{computation}[theorem]{Computation}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\fQ}{\mathfrak{Q}}
\newcommand{\fq}{\mathfrak{q}}
\newcommand{\SDS}{\mathrm{SDS}}
\newcommand{\conj}[1]{\overline{#1}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\lit}[1]{\par\smallskip\noindent{\small\textsc{Literature.} #1}\par\smallskip}

\newcommand{\NCertR}{1}
\newcommand{\NCertRows}{194}
\newcommand{\NCertTower}{20}
\newcommand{\NControlRows}{176}
\newcommand{\NCurAnyPthree}{13{,}586}
\newcommand{\NCurHitsB}{2{,}016}
\newcommand{\NCurHitsG}{61}
\newcommand{\NCurHitsMS}{37}
\newcommand{\NCurHitsP}{139}
\newcommand{\NCurNoSetRows}{20{,}803}
\newcommand{\NCurOnlyPthree}{669}
\newcommand{\NCurOpenRows}{731}
\newcommand{\NCurSetRows}{791}
\newcommand{\NFirstFourndrxxs}{14}
\newcommand{\NFirstGordon}{54}
\newcommand{\NFirstHere}{293}
\newcommand{\NFirstHereAlso}{222}
\newcommand{\NFirstLeungSchmidt}{25}
\newcommand{\NFirstSolverz}{236}
\newcommand{\NGordonThreeOpen}{824}
\newcommand{\NNoReplay}{3{,}264}
\newcommand{\NNoSetRows}{20{,}593}
\newcommand{\NOldHitsB}{2{,}003}
\newcommand{\NOldHitsG}{30}
\newcommand{\NOldHitsMS}{38}
\newcommand{\NOldHitsP}{132}
\newcommand{\NOnlyBounded}{167}
\newcommand{\NOnlyClosed}{391}
\newcommand{\NOnlyLean}{263}
\newcommand{\NOnlyManyLabels}{265}
\newcommand{\NOnlyMultiple}{35}
\newcommand{\NOnlyOneLabel}{357}
\newcommand{\NOnlyPthree}{622}
\newcommand{\NOnlyRederived}{101}
\newcommand{\NOnlySearch}{64}
\newcommand{\NOnlySingle}{223}
\newcommand{\NOpenRows}{22{,}325}
\newcommand{\NRowsLeungSchmidt}{200}
\newcommand{\NRowsSchmidt}{39}
\newcommand{\NSetRows}{701}
\newcommand{\NSketchOnly}{674}
\newcommand{\NStillOpenRows}{1{,}031}
\newcommand{\NThirteen}{13}

\newcommand{\report}[1]{report~\ref{rep:#1}}

\title{Nonexistence criteria for signed difference sets}
\author{A. J. Johnson}
\newcommand{\DepositStatus}{Preprint, version 1.2 of 24 December 2026}

\begin{document}

\begin{abstract}
We study nonexistence criteria for signed difference sets in finite abelian groups, each under its
own hypotheses, aimed at the case in which a prime divides both the group order $v$ and
$n=k-\lambda$. Divisibility of character values, from decomposition groups, and Ma's lemma restrict
the images of such a set on quotients. Bounds on the ternary coefficients, the parity of the zeros
in a coset and the sizes of the two sign populations strengthen those restrictions. The paper also
states, with proofs, a signed multiplier criterion with threshold
$\beta=\lambda+\min(k,v-|s|)-|s|$, where $s$ is the sum of the coefficients, and a prime-norm
classification: if $n$ is a prime dividing $v$, the group is cyclic of order $n$ and the set is a
translate of the quadratic character up to sign. The quadratic-character construction is Gordon's.
Literature lines after the statements cite the earlier and concurrent work that was found; what is cited
is not claimed. A table counts stored checker hits for selected checker functions; it is a dated snapshot
of version 1.1 of a deposited dataset (29 November 2026), and the text says how those functions relate
to the printed criteria and what version 1.15 records. AI systems produced this work. No
person has checked the mathematical arguments.
\end{abstract}

\maketitle

\noindent{\small\textbf{Status.} \DepositStatus. Version 1.0 is Zenodo
\href{https://doi.org/10.5281/zenodo.24769058}{doi:10.5281/zenodo.24769058} (4 December 2026);
Section~\ref{sec:changes} lists what changed. AI systems produced the mathematics, code and text
under the author's direction. The author is not a specialist in this area. No person has checked
the mathematical arguments. Human understanding: none.\par}
\medskip

\section{Introduction}\label{sec:intro}

Let $G$ be a finite abelian group of order $v$. A \emph{signed $(v,k,\lambda)$ difference set} in $G$
is an element $D$ of the group ring $\Z[G]$ with coefficients in $\{-1,0,1\}$, exactly $k$ of them
non-zero, such that
\[DD^{*}=n+\lambda G,\]
where $n=k-\lambda>0$ and $D^{*}$ is $D$ with every group element replaced by its inverse. Here the integer $n$ stands
for $n$ times the identity of $G$, and $G$ in the group ring denotes the sum of all elements of $G$.
Signed difference sets were introduced by Gordon~\cite{gordon}. They contain the ordinary
difference sets (coefficients $0,1$) and the group-invariant weighing matrices ($\lambda=0$).
Gordon's table~\cite{lajolla} gives, for each of its parameter and group keys at orders below $500$, the
status known to exist, known not to exist, or open. This paper counts rows against version 2.0 of the
table (12 November 2026); Section~\ref{sec:current} also gives
the open count at tag v3.0 (15 December 2026).

Two sample conclusions. If $n$ is a prime dividing $v$, then $G$ is cyclic of order $n$ and $D$ is a
translate of the quadratic character or of its negative (Theorem~\ref{thm:prime}); the proof uses
character values, a local group ring and the classical quadratic Gauss sum. If $G$ has exactly
three involutions, $v-k=6$, $n$ is even and $v+\lambda-2|s|\equiv2\pmod4$, where $s$ is the sum of
the coefficients of $D$, then the six zeros of $D$ form three pairs in three cosets of the subgroup
of order four that the involutions generate, $16$ divides $v$, and at least $v/8-8$ coefficients
have the rarer sign (Theorem~\ref{thm:holes}); the proof reduces the equation satisfied by $G-D$
modulo $2$ and modulo $4$ and uses no characters.

The arguments below combine classical character divisibility and multiplier methods with bounds
specific to signed coefficients. The classical methods are the self-conjugacy argument of
Turyn~\cite{turyn} and the multiplier theorems; Section~\ref{sec:classical} recalls what each of
them gives for signed sets. A third classical tool, Schmidt's field
descent~\cite{schmidt1999}, needs no self-conjugacy, and it applies to signed sets: if $G/U$ is
cyclic of order $w>1$ and $U$ has order $h$, a character of order $w$ of $G/U$ takes on $D$ a
value $\sum_ib_i\zeta_w^{i}$ with $|b_i|\le h$ and squared modulus $n$, so for $n>1$ the form of the
bound printed by Tan~\cite[Result~2.12 and Corollary~4.1]{tan} gives
$n\le h^{2}F(w,n)^{2}/\varphi(F(w,n))$, where $F(w,n)$ is the divisor of $w$ defined there. Field
descent is not used in this paper. Its exclusions on the rows of Gordon's table are recorded in the
credit column of version 1.15 of the dataset~\cite{datasetcur}, which names
Schmidt~\cite{schmidt1999} as first public source of \NRowsSchmidt\ rows and Leung and
Schmidt~\cite{LeungSchmidt2005} of \NRowsLeungSchmidt\ (theorems of 1999 and 2005, applied to the rows by
this project in December 2026); Section~\ref{sec:related} gives the overlap with
Table~\ref{tab:criteria}.
The descent of Section~\ref{sec:descent} is an iteration of Ma's lemma under self-conjugacy,
not field descent. In the unramified case of the self-conjugacy argument
(He and Wu~\cite[Theorem~3.2]{hewu}), if $p$ is self-conjugate modulo the order $m$ of a non-principal
character with $p\nmid m$, there is a contradiction when $v_p(n)$ is odd. When $v_p(n)$ is even the
argument gives a divisibility of character values. If $p\nmid v$, $v_p(n)$ is even and positive, and $p$ is
self-conjugate modulo $\exp G$, so that the divisibility holds for every non-principal character, Fourier
inversion makes all coefficients of $D$ congruent modulo $p^{v_p(n)/2}$, which rules out every
set with $0<k<v$ (this is used in the concurrent work of~\cite{solverz} and~\cite{gkamal}). When
$p\mid v$, inversion over the full group can lose the divisibility, so Sections~\ref{sec:descent}
to~\ref{sec:holes} use quotient images, Ma's lemma and bounds on their coefficients. For signed sets the exponent bound from Ma's
lemma loses a factor $2$ (Lemma~\ref{lem:two}). The multiplier theorem known for signed sets
(McFarland~\cite[Theorem~1, pp.~26--28]{McFarlandThesis}, for integer group-ring elements, as quoted by
Gordon~\cite[Theorem~5.1]{gordon}) needs $\gcd(v,n)=1$ and a unit that is
a power of every prime of $n$, and the forms with a threshold ``$n_1>\lambda$'' are false for
signed sets (Example~\ref{ex:sharp}). For ordinary difference sets the multiplier conjecture was
disproved in December 2026 (K\"olsch~\cite{Kolsch2026}; Feng, Kang, K\"olsch, Schmidt and
Xiang~\cite{FKSX2026}); Section~\ref{sec:classical} states what these papers prove, and the line after
Theorem~\ref{thm:R} compares them with that theorem. Many open rows of the table lie where both stop:
$n$ a square, and primes dividing both $n$ and $v$.

\subsection*{The framework}
Three kinds of information enter (Section~\ref{sec:framework}).
\begin{enumerate}
\item[(I)] \emph{Prime ideals.} For a non-principal character $\chi$ the algebraic integer
$y=\chi(D)$ satisfies $y\conj y=n$, and the decomposition groups of the primes above $p\mid n$
control the valuations of $y$ and of its conjugates (Lemma~\ref{lem:val}), ramified primes
included. The principal character gives $s^{2}=n+\lambda v$ instead, where $s$ is the sum of the
coefficients of $D$.
\item[(II)] \emph{Back to integers.} Divisibility of character values becomes a statement about
coefficients by Fourier inversion over a group of order prime to $p$ (Lemma~\ref{lem:inv}) or,
when a Sylow $p$-subgroup is cyclic, by Ma's lemma (Lemma~\ref{lem:ma}), which can be iterated.
\item[(III)] \emph{Ternary structure.} The image of $D$ on a quotient with kernel of order $h$ has
entries in $[-h,h]$ whose parity is fixed by the number of zeros in the coset, and whose negative
parts add up to at most the number of entries $-1$ (Lemma~\ref{lem:coset}); the
cross-correlation of $D$ with a rearrangement of itself is bounded below (Lemma~\ref{lem:beta}).
\end{enumerate}
The classical tools use (I) and one consequence of (III), non-negativity, which signed sets lack.
The most frequent mechanism below replaces non-negativity by another part of (III); the
multiplier results of Sections~\ref{sec:mult} and~\ref{sec:R}, the prime-norm classification of
Section~\ref{sec:prime} and the gluing of Section~\ref{sec:gluing} also use group-ring and
character arguments that do not reduce to (III).

\subsection*{The statements}
Throughout, $s$ is the sum of the coefficients of $D$, $U\le G$ has order $h$, and a prime $p$ is
\emph{self-conjugate} modulo $m$ if $p^{i}\equiv-1$ modulo the $p$-free part of $m$ for some
$i\ge0$.
\begin{itemize}
\item \textbf{Descent} (Theorem~\ref{thm:descent}, Proposition~\ref{prop:balanced},
Corollary~\ref{cor:lambda}). If $G/U$ has a cyclic Sylow $p$-subgroup of order $p^{e}\ge p$, $p$
is self-conjugate modulo $\exp(G/U)$ and $p^{2a}\mid n$, then for $1\le j\le\min(a,e)$:
$p^{j}\mid\lambda h$, $p^{j}\mid s$, and $r(q-r)\le(q-1)n/p^{2j}$ where $q=v/(hp^{j})$ and $r$
is the residue of $|s|/p^{j}$ modulo $q$.
\item \textbf{Zeros and support} (Theorems~\ref{thm:Z}, \ref{thm:K}, \ref{thm:moments}). If
moreover $h<p^{a}$: for odd $p$ at least $n/p^{2a}$ cosets of $U$ contain an odd number of zeros;
for every $p$, $k-|s|\ge2(p^{a}-h)n/p^{2a}$; and the coset sums satisfy a linear system on orbit
types.
\item \textbf{Nine-point planes} (Theorem~\ref{thm:plane}). If the Sylow $3$-subgroup is
$C_3\times C_{3^{e}}$, $3$ is self-conjugate modulo $\exp G$ and $9\mid n$, then
$6|s|+k\le3v+4\lambda$.
\item \textbf{Six zeros} (Theorem~\ref{thm:holes}, Proposition~\ref{prop:noii}). If $G$ has three
involutions, $v-k=6$, $n$ is even and $v+\lambda-2|s|\equiv2\pmod4$, the zero set consists of
three pairs in three cosets of $G[2]$, and $D$ has at least $v/8-8$ entries of the rarer sign.
\item \textbf{Multipliers through the cross-correlation} (Theorem~\ref{thm:mult},
Lemma~\ref{lem:div}, Proposition~\ref{prop:fibres}). Put $F_t=D^{(t)}D^{*}-\lambda G$.
For $t$ prime to $v$, if a positive integer $B$ divides every coefficient of $F_t$ and $B>\beta$, then $t$ is a
multiplier; three divisibility
lemmas give such $B$, two of them at primes dividing $v$, one of them exact.
\item \textbf{Multipliers on the part prime to $n$} (Theorem~\ref{thm:R},
Proposition~\ref{prop:integral}, Proposition~\ref{prop:moving}, Corollary~\ref{cor:Rcrit}). For a
quotient $Q=Q_r\times Q_u$ with $Q_r$ the part at the primes of $n$, let $t\in T(Q)$: a unit
that is $1$ on $Q_r$ and such that every prime $q\mid n$ is self-conjugate modulo $\exp Q$ or $t$
is a power of $q$ modulo the $q$-free part of $\exp Q$. Then every character component of the
image of $D$ is a translate of itself under $t$; a prime dividing $n$ exactly once never changes
the translation; and if exactly one prime $q$ with $q^{2}\mid n$ divides $|Q_r|$, it either does
not change the translation or forces a period modulo $q$. Being $1$ on $Q_r$ alone is not enough
(Example~\ref{ex:sharp}(ii), where $Q=G=C_{13}$, $Q_r=1$ and $t=2$ is not a multiplier).
\item \textbf{Prime norm} (Theorem~\ref{thm:prime}). If $n$ is a prime dividing $v$, then $v=n$
and $D$ is a translate of $\pm$ the quadratic character.
\item \textbf{Gluing} (Propositions~\ref{prop:radon} and~\ref{prop:forms}). On $\F_p^{r}$ the
cyclic images of $D$ determine $D$, and their moments are the values of forms.
\end{itemize}

\subsection*{Literature labels}
The statements carry lines headed \textsc{Literature}. They report the comparisons
in \report{litreport} and \report{rediscoveryp3} of Section~\ref{sec:ai} (machine-written) and the later source readings summarised in
Section~\ref{sec:related}. The line after Lemma~\ref{lem:shapes} covers the conclusion of
Theorem~\ref{thm:holes}. No separate comparison was made for Proposition~\ref{prop:noii} or for the
argument of Example~\ref{ex:33}. The labels are: \emph{found in} a source (the paper cites it and claims
nothing), a \emph{special case of} a source, \emph{generalizes} a source, and \emph{not found in
the sources checked}. The last is the strongest label used here; it is not a claim of novelty.
Sections~\ref{sec:descent}, \ref{sec:holes}, \ref{sec:mult}, \ref{sec:R} and~\ref{sec:prime} each
begin by naming the earlier results from which they start.

\subsection*{Gordon's table}
Section~\ref{sec:table} counts, for selected checker functions of the deposited dataset~\cite{dataset},
their recorded hits among the \NNoSetRows\ rows (of the \NOpenRows\ Open rows of version~2.0 of Gordon's
table) that the dataset records as excluded (its verdict ``no set''), with the dataset's evidence tiers.
The table is a snapshot of version 1.1 of the dataset (29 November 2026); Section~\ref{sec:current}
gives the totals of version 1.15 and of Gordon's table at version~3.0.

\subsection*{What has been checked}
The statements and proofs were written by AI systems in the course of the project recorded
in~\cite{dataset}, and no person has checked them; Section~\ref{sec:ai} says which systems and how.
The program \texttt{numbers.py} that accompanies the paper runs 21 example checks and reconstructs the table
and counts from pinned extracts; a few small illustrations were checked by hand only. A proof is the only support of every general statement.

\section{Framework}\label{sec:framework}

\subsection{Notation}
$G$ is a finite abelian group of order $v$, written multiplicatively inside $\Z[G]$. For
$Y=\sum_gY(g)g\in\Z[G]$ and an integer $t$ put $Y^{*}=\sum Y(g)g^{-1}$, $Y^{(t)}=\sum Y(g)g^{t}$
and $|Y|=\sum Y(g)$. An integer $m$ in $\Z[G]$ stands for $m$ times the identity $1$ of $G$, and
a subgroup $A$ also stands for $\sum_{g\in A}g$, so that $YG=|Y|G$. A
\emph{signed $(v,k,\lambda)$ difference set} is $D\in\Z[G]$ with coefficients in $\{-1,0,1\}$,
exactly $k$ of them non-zero, and
\begin{equation}\label{eq:def}
DD^{*}=n+\lambda G,\qquad n=k-\lambda>0 .
\end{equation}
$P$, $N$ and $Z$ are the sets where $D$ is $1$, $-1$ and $0$, and $s=|D|=|P|-|N|$. The principal
character gives $s^{2}=n+\lambda v$, and a non-principal character $\chi$ gives
$\chi(D)\conj{\chi(D)}=n$; conversely these equations for all characters imply~\eqref{eq:def}.
Translates $gD$ and $-D$ are signed difference sets with the same parameters.

For $U\le G$ of order $h$ let $Q=G/U$ and let $X=\sum_{c\in Q}x_cc\in\Z[Q]$ be the image of $D$:
$x_c$ is the sum of $D$ over the coset $c$. For an integer $m$, $\zeta_m=e^{2\pi i/m}$. For a
character $\chi$ and $t$ prime to $\exp G$, $\chi(Y^{(t)})=\chi^{t}(Y)=\sigma_t(\chi(Y))$, where
$\sigma_t$ is the automorphism $\zeta\mapsto\zeta^{t}$ of $\Q(\zeta_{\exp G})$.

\begin{lemma}[images]\label{lem:image}
$XX^{*}=n+\lambda hQ$. Hence $\sum_cx_c^{2}=n+\lambda h$, and for $1\ne u\in Q$
\[\textstyle \sum_cx_cx_{cu}=\lambda h,\qquad \sum_c(x_c-x_{cu})^{2}=2n .\]
\end{lemma}
\lit{The sum and the square sum are Gordon's~\cite[Lemma~5.2]{gordon} (intersection numbers); the shifted
correlations are in He and Wu~\cite[Lemma~4.1, (4.1) to (4.4)]{hewu}; the square-difference form
follows by expanding.}

\begin{proof}
The projection $\Z[G]\to\Z[Q]$ is a ring homomorphism that commutes with $*$ and sends $G$ to
$hQ$. The coefficient of $u$ in $XX^{*}$ is $\sum_cx_{cu}x_c$. Expanding the square gives
$2(n+\lambda h)-2\lambda h$.
\end{proof}

\subsection{Primes above a divisor of \texorpdfstring{$n$}{n}}

\begin{definition}
Let $q$ be a prime and $m\ge1$, $m=q^{c}m'$ with $q\nmid m'$. We call $q$ \emph{self-conjugate
modulo $m$} if $q^{i}\equiv-1\pmod{m'}$ for some $i\ge0$ (this holds when $m'\le2$).
\end{definition}

\begin{lemma}[valuations]\label{lem:val}
Let $K=\Q(\zeta_m)$, $m=q^{c}m'$ as above, $t$ prime to $m$, and $y\in\Z[\zeta_m]$ with
$y\conj y=r$ for a non-zero integer $r$. Let $\fQ$ be a prime of $K$ above $q$.
\begin{enumerate}
\item[(i)] If $t\equiv q^{j}\pmod{m'}$ for some $j\ge0$, then $\sigma_t(\fQ)=\fQ$ and
$v_{\fQ}(\sigma_t(y)\conj y)=v_{\fQ}(r)$.
\item[(ii)] If $q$ is self-conjugate modulo $m$, then $v_{\fQ}(y)=v_{\fQ}(\conj y)=v_{\fQ}(r)/2$,
and $v_{\fQ}(\sigma_t(y)\conj y)=v_{\fQ}(r)$ for every $t$ prime to $m$.
\end{enumerate}
\end{lemma}

\begin{corollary}[Turyn]\label{cor:turyn}
If $q$ is self-conjugate modulo $m$, $y\in\Z[\zeta_m]$ and $q^{2a}\mid y\conj y$, then $q^{a}\mid
y$ in $\Z[\zeta_m]$.
\end{corollary}
\lit{Corollary~\ref{cor:turyn} is found in Turyn~\cite[Lemma~3 and the remark after it]{turyn};
Lemma~\ref{lem:val} is its formulation through decomposition groups. The signed consequence for odd
valuations at unramified primes is He and Wu~\cite[Theorem~3.2]{hewu}. The case $q=2$, $m=4m'$ with $m'$ odd,
$t\equiv1\pmod4$, $t\equiv2\pmod{m'}$ of Lemma~\ref{lem:val}(i) is Tan~\cite[Lemma~5.1]{Tan2026CW}.}

\begin{proof}[Proof of Lemma~\ref{lem:val} and Corollary~\ref{cor:turyn}]
$K$ is the compositum of $\Q(\zeta_{q^{c}})$, where $q$ is totally ramified, and $\Q(\zeta_{m'})$,
where $q$ is unramified with Frobenius $\zeta_{m'}\mapsto\zeta_{m'}^{q}$. So the decomposition
group of $\fQ$ in $\mathrm{Gal}(K/\Q)=(\Z/q^{c})^{\times}\times(\Z/m')^{\times}$ is
$(\Z/q^{c})^{\times}\times\langle q\rangle$, for every $\fQ$ above $q$
(see~\cite[Chapter~2]{washington}). (i) Then $\sigma_t$ lies in it, so
$v_{\fQ}(\sigma_ty)=v_{\sigma_t^{-1}\fQ}(y)=v_{\fQ}(y)$ and
$v_{\fQ}(\sigma_t(y)\conj y)=v_{\fQ}(y\conj y)$. (ii) Complex conjugation is $\sigma_{-1}$, and
$-1\equiv q^{i}\pmod{m'}$, so it fixes every prime $\fQ'$ above $q$; hence
$v_{\fQ'}(y)=v_{\fQ'}(\conj y)=v_{\fQ'}(r)/2$. The number $v_{\fQ'}(r)=v_q(r)\,v_{\fQ'}(q)$ is the
same for all $\fQ'$ above $q$, so $v_{\fQ}(\sigma_ty)=v_{\sigma_t^{-1}\fQ}(y)=v_{\fQ}(r)/2$ as
well. For the corollary, if $y=0$ there is nothing to prove. Otherwise complex conjugation fixes
every $\fQ$ above $q$, as in (ii), so $v_{\fQ}(y)=v_{\fQ}(\conj y)=\tfrac12v_{\fQ}(y\conj y)\ge
a\,v_{\fQ}(q)$ for every $\fQ$ above $q$, and $y/q^{a}$ is integral at every prime of $K$.
\end{proof}

\begin{lemma}[inversion]\label{lem:inv}
Let $A$ be a finite abelian group, $L$ a number field with ring of integers $\cO_L$,
$L'=L(\zeta_{\exp A})$, and $Y\in\cO_L[A]$. Let $q$ be a prime and $a\ge0$. If
$v_{\fQ}(\chi(Y))\ge a\,v_{\fQ}(q)$ for every character $\chi$ of $A$ and every prime $\fQ$ of
$L'$ above $q$, then $v_{\fq}(|A|\,Y(g))\ge a\,v_{\fq}(q)$ for every $g\in A$ and every prime
$\fq$ of $L$ above $q$. In particular, if $M$ is an integer prime to $|A|$ and
$\chi(Y)\in M\cO_{L'}$ for every $\chi$, then $Y\in M\cO_L[A]$.
\end{lemma}
\lit{Follows from the Fourier inversion formula printed by Arasu and
Hollon~\cite[Theorem~3.11]{arasuhollon} and by Gordon and Schmidt~\cite[Result~2.4]{gordonschmidt},
together with integrality and contraction to $L$; the valuation form is a consequence of that
identity, not a statement of either source. On contraction, the valuation above of an element below is
its valuation below times the relative ramification index.}

\begin{proof}
$|A|\,Y(g)=\sum_\chi\chi(Y)\conj\chi(g)$, and each term has valuation at least $a\,v_{\fQ}(q)$ at
every $\fQ$ above $q$. The left side lies in $L$, and for an element of $L$ the valuation at $\fQ$
is the ramification index of $\fQ$ over the prime $\fq$ of $L$ below it times the valuation at
$\fq$; the same factor relates $v_{\fQ}(q)$ and $v_{\fq}(q)$, which gives the inequality at $\fq$.
For the last sentence apply this to each prime $q\mid M$ with
$q^{a}\,\|\,M$: $|A|$ is a unit at $q$, so $Y(g)/M$ is integral at every prime of $L$.
\end{proof}

\begin{lemma}[Ma]\label{lem:ma}
Let $Q$ be a finite abelian group whose Sylow $p$-subgroup is cyclic of order $p^{e}\ge p$, let
$P_1$ be its subgroup of order $p$, and let $Y\in\Z[Q]$ with $\chi(Y)\equiv0\pmod{p^{b}}$ for
every character $\chi$ of $Q$ that is non-trivial on $P_1$. Then $Y=p^{b}Y_1+P_1Y_2$ with
$Y_1,Y_2\in\Z[Q]$.
\end{lemma}
\lit{Found in Schmidt and Smith~\cite[Result~2.9]{schmidtsmith} (author manuscript), where it is
credited to Ma~\cite{mathesis} (see also~\cite[Chapter~VI, Corollary~13.5]{BethJungnickelLenz}
and~\cite[Corollary~1.2.14]{pott}, the readable sources that Schmidt and Smith name; not opened); Tan~\cite[Result~2.7]{tan} prints it for all non-trivial
characters.}

\begin{proof}
Write $Q=\langle g\rangle\times H$ with $g$ of order $p^{e}$ and $p\nmid|H|$, and let
$\rho\colon\Z[Q]\to\Z[\zeta][H]$, $\zeta=\zeta_{p^{e}}$, send $g$ to $\zeta$. The kernel of
$\Z[x]/(x^{p^{e}}-1)\to\Z[\zeta]$ is generated by $\Phi_{p^{e}}(x)=\sum_{i<p}x^{ip^{e-1}}$, and
$\Phi_{p^{e}}(g)=P_1$, so $\ker\rho=P_1\Z[Q]$. For a character $\tau$ of $H$,
$\tau(\rho(Y))=\chi(Y)$ for the character $\chi$ of $Q$ with $\chi(g)=\zeta$ and $\chi|_H=\tau$,
which is non-trivial on $P_1$. So every character value of $\rho(Y)\in\Z[\zeta][H]$ is divisible
by $p^{b}$, and by Lemma~\ref{lem:inv} ($A=H$, $L=\Q(\zeta)$, $M=p^{b}$) $\rho(Y)=p^{b}W$ with
$W\in\Z[\zeta][H]$. Choose $Y_1\in\Z[Q]$ with $\rho(Y_1)=W$. Then $Y-p^{b}Y_1\in\ker\rho$.
\end{proof}

\subsection{The ternary structure}

\begin{lemma}[coset arithmetic]\label{lem:coset}
Let $z_c$ be the number of zeros of $D$ in the coset $c$ of $U$. Then
\begin{enumerate}
\item[(i)] $|x_c|\le h-z_c$ and $x_c\equiv h-z_c\pmod 2$;
\item[(ii)] $-\min(h,|N|)\le x_c\le\min(h,|P|)$;
\item[(iii)] $\sum_c\max(0,-x_c)\le|N|$, $\sum_c|x_c|\le k$, and at most $v-k$ cosets have
$x_c\not\equiv h\pmod2$.
\end{enumerate}
\end{lemma}
\lit{Part (i) is found in He and Wu~\cite[Lemma~4.1]{hewu}; (ii) and (iii) are immediate.}

\begin{proof}
If the coset holds $p_c$ entries $1$ and $n_c$ entries $-1$, then $x_c=p_c-n_c$ and
$p_c+n_c=h-z_c$. This gives (i) and (ii), $\max(0,-x_c)\le n_c$, $|x_c|\le p_c+n_c$, and
$z_c\ge1$ when $x_c\not\equiv h$.
\end{proof}

\subsection{Where the classical tools stop}\label{sec:classical}
\emph{Self-conjugacy.} If $p$ is self-conjugate modulo $m\mid\exp G$ with $p\nmid m$ and $\chi$ has
order $m>1$, Lemma~\ref{lem:val}(ii) in $\Q(\zeta_m)$, where $p$ is unramified, shows that
$v_p(n)$ is even~\cite[Theorem~3.2]{hewu}. When $n$ is a square this says nothing, and what
remains is the divisibility $p^{a}\mid\chi(D)$ of Corollary~\ref{cor:turyn}. For ordinary
difference sets Turyn turns it into the exponent bound $p^{a}\le h$ on a quotient with cyclic
Sylow $p$-subgroup, because the coset sums lie in $[0,h]$. For signed sets they lie in $[-h,h]$
and the same proof gives only $p^{a}\le2h$ (Lemma~\ref{lem:two}); $p^{a}\le h$ can fail
(Example~\ref{ex:cw}).

\emph{Multipliers.} The first and second multiplier theorems show that $F_t=D^{(t)}D^{*}-\lambda
G$ is divisible by some $n_1\mid n$ and then use that $D^{(t)}D^{*}$ has non-negative
coefficients, so that $n_1>\lambda$ makes $F_t$ non-negative. For signed sets that step fails
(Example~\ref{ex:sharp}). What survives is the form with $n_1=n$, which needs every prime of $n$
and, because the divisibility comes from inversion over $G$, $\gcd(v,n)=1$.

For ordinary difference sets in abelian groups the multiplier conjecture, which goes back to Hall and
Ryser~\cite{hallryser}, says that every prime dividing $n$ and not $v$ is a multiplier.
K\"olsch~\cite{Kolsch2026} posted counterexamples on 4 December 2026. Feng, Kang, Schmidt and Xiang
posted five infinite families on 6 December. Their joint version with K\"olsch of 11
December~\cite{FKSX2026} introduces torsion multipliers. Theorem~6.2 there proves finite order for the
distinguished counterexample prime in each family. The second version of~\cite{Kolsch2026} says that it is
merged into the joint paper. All of the examples of the
joint paper lie in noncyclic groups and have $\gcd(v,n)>1$; the smallest is a $(765,192,48)$
difference set in $C_3\times C_{255}$, and the conjecture stays open for cyclic groups. These papers
are not used here.

\section{Descent on a cyclic Sylow subgroup}\label{sec:descent}

The projected descent (Lemma~\ref{lem:descent}) follows from the induction in the proof of Lemma~3.1
of~\cite{adjm}; it iterates Ma's lemma, here in the form used by Schmidt and Smith~\cite{schmidtsmith}. The
statements after it are consequences for signed sets, and use the image identities of Gordon~\cite{gordon} and of He and Wu~\cite{hewu}. Statements of the
concurrent project solverz~\cite{solverz}, cited below, cover the first step and the levels $j=1$
and $j=2$.

Fix $U\le G$ of order $h$, $Q=G/U$ with image $X$, and a prime $p$. We write $H(p,a,U)$ for the
hypotheses
\begin{enumerate}
\item[(H1)] the Sylow $p$-subgroup $S$ of $Q$ is cyclic of order $p^{e}\ge p$;
\item[(H2)] $p$ is self-conjugate modulo $\exp Q$;
\item[(H3)] $p^{2a}\mid n$ with $a\ge1$.
\end{enumerate}
$P_j$ is the subgroup of order $p^{j}$ of $S$, and an \emph{orbit} is a coset of $P_1$ in $Q$.
(H1) forces $p\mid v$. Put $N_a=n/p^{2a}$.

\begin{lemma}\label{lem:S}
Assume $H(p,a,U)$. Then $p^{a}\mid\chi(X)$ for every non-principal character $\chi$ of $Q$,
$X=p^{a}A+P_1B$ with $A,B\in\Z[Q]$, and $x_c\equiv x_{cu}\pmod{p^{a}}$ for every coset $c$ and
every $u\in P_1$.
\end{lemma}

\begin{proof}
For non-principal $\chi$ the value $\chi(X)$ lies in $\Z[\zeta_{\exp Q}]$ and has
$\chi(X)\conj{\chi(X)}=n$, so Corollary~\ref{cor:turyn} gives the divisibility. Lemma~\ref{lem:ma}
with $b=a$ gives the decomposition, and $P_1B$ is constant on orbits.
\end{proof}

\begin{lemma}[descent]\label{lem:descent}
Assume $H(p,a,U)$ and $0\le j\le\min(a,e)$. The image $Y_j$ of $X$ in $\Z[Q/P_j]$ equals
$p^{j}T_j$ with $T_j\in\Z[Q/P_j]$, and $p^{a-j}\mid\chi(T_j)$ for every non-principal character
$\chi$ of $Q/P_j$.
\end{lemma}

\begin{proof}
Induction on $j$; for $j=0$, $T_0=X$ and the claim is Lemma~\ref{lem:S}. Let $1\le
j\le\min(a,e)$. The Sylow $p$-subgroup of $Q/P_{j-1}$ is cyclic of order $p^{e-j+1}\ge p$ with
subgroup of order $p$ equal to $P_j/P_{j-1}$, and the $p$-free part of the exponent is unchanged.
By induction every non-principal character value of $T_{j-1}$ is divisible by $p^{a-j+1}$, and
$a-j+1\ge1$. Lemma~\ref{lem:ma} gives $T_{j-1}=p^{a-j+1}A+(P_j/P_{j-1})B$. The image of
$P_j/P_{j-1}$ in $\Z[Q/P_j]$ is $p$, so the image of $T_{j-1}$ is $pT_j$ with
$T_j=p^{a-j}\conj A+\conj B$, and $Y_j=p^{j-1}\cdot pT_j$. A non-principal character $\chi$ of
$Q/P_j$ is one of $Q$, and $\chi(T_j)=\chi(X)/p^{j}$.
\end{proof}

\subsection*{Consequences for signed sets}

\begin{theorem}[congruences and inequality]\label{thm:descent}
Assume $H(p,a,U)$ and $1\le j\le\min(a,e)$. Then
\begin{enumerate}
\item[(C)] $p^{j}\mid\lambda h$, $p^{j}\mid s$, and $(n+\lambda hp^{j})/p^{2j}\equiv s/p^{j}\pmod2$;
\item[(F)] $p^{j}|s|\le n+\lambda hp^{j}$.
\end{enumerate}
\end{theorem}
\lit{The all-level induction already occurs in the proof of Arasu, Davis, Jedwab, Ma and
McFarland~\cite[Lemma~3.1, equations (3.2) to (3.5)]{adjm} (1996). We use its intermediate decomposition,
which needs only the non-principal characters, and project it to each quotient. Compare Ma and
Schmidt~\cite[Lemma~2.3]{maschmidt}, which assumes divisibility at every character.
Lemma~\ref{lem:descent} also follows by iterating~\cite[Results~2.8--2.9]{schmidtsmith}
(Millar~\cite[Lemma~3.2.5]{millar} states the form for every non-trivial character), so that (C) and
(F) follow at once from published tools (\report{rediscoveryp3}).
The concurrent project solverz~\cite{solverz} states Lemma~\ref{lem:S} (its Lemma \texttt{mastep} and
claim C21) and Lemma~\ref{lem:descent} at levels $j=1,2$, with Lean proofs (claims C34 and C36,
9 to 11 November 2026; idea I22 states all levels without proof); its integer vector $Z=T_j$ gives (C)
and (F) at $j=1,2$ (claims C33, C26, C34, C39), and it credits the method to Arasu, Gordon and
Zhang~\cite{agz}.}

\begin{proof}
The kernel of $G\to Q/P_j$ has order $hp^{j}$, so by Lemma~\ref{lem:image}
$Y_jY_j^{*}=n+\lambda hp^{j}(Q/P_j)$ and
\[T_jT_j^{*}=n/p^{2j}+(\lambda h/p^{j})\,(Q/P_j).\]
The left side has integer coefficients and $n/p^{2j}$ is an integer. If $Q/P_j$ is not trivial,
the coefficient of a non-identity element is $\lambda h/p^{j}$; if it is trivial, the single
coefficient is $n/p^{2j}+\lambda h/p^{j}$. Either way $p^{j}\mid\lambda h$. The coefficients of
$T_j$ are integers with sum $s/p^{j}$ and square sum $E_j=(n+\lambda hp^{j})/p^{2j}$. For integers
$\sum t^{2}\ge\sum|t|\ge|\sum t|$ and $\sum t^{2}\equiv\sum t\pmod 2$.
\end{proof}

\begin{remark}\label{rem:adjm}
Ma and Schmidt~\cite[Lemma~2.3]{maschmidt} print a multi-level form of Lemma~\ref{lem:ma}: if
$\chi(y)\equiv0\pmod{p^{a}}$ for \emph{every} character, then
$y=p^{a}x_0+p^{a-1}P_1x_1+\dots+p^{a-r}P_rx_r$. It cannot be applied to $X$ directly, because
$p^{a}$ need not divide $s$: the image on $C_6$ of the signed $(42,18,2)$ difference set in
$C_{42}$ stored in~\cite{dataset} has $|s|=10$, with $n=16$ and $p^{a}=4$. (By the credit column
of~\cite{datasetcur}, a set with these parameters in this group was first public in
solverz~\cite{solverz}, between 22 October and 19 November 2026, and later also in~\cite{dataset} and in
Stapleton~\cite{Stapleton} (8 December 2026). Gordon's AI results list~\cite{GordonAI} also credits
J\'er\'emy Dauger on $C_{42}$ (27 November 2026).)
\end{remark}

(F) uses only $\sum t^{2}\ge|\sum t|$. The least square sum of an integer vector of given length
and given sum gives more.

\begin{proposition}[balanced bound]\label{prop:balanced}
Assume $H(p,a,U)$ and $1\le j\le\min(a,e)$. Put $q=v/(hp^{j})$, $\sigma=|s|/p^{j}$ and let $r$ be
the residue of $\sigma$ modulo $q$. Then
\[ r(q-r)\ \le\ (q-1)\,n/p^{2j}. \]
If $|s|<v/h$ this is (F); if $|s|\ge v/h$ it implies (F).
\end{proposition}
\lit{At $j=1,2$ the bound is implied by the value-count test of solverz~\cite{solverz} (claim C39,
Lean \texttt{DividedDemands.false\_of\_anyCountsMag}), and the integer inequality is its moments test
(claim C13). The closed form $r(q-r)\le(q-1)n/p^{2j}$ for general $j$ is not found in the sources
checked; neither He and Wu's quotient moments nor Ma and Schmidt's energy bounds print it.}

\begin{proof}
Replace $D$ by $-D$ if necessary, so that $s\ge0$. $T_j$ has $q$ integer coefficients $t_c$ with
$\sum t_c=\sigma$ and $\sum t_c^{2}=E_j$. Write $\sigma=qf+r$, $0\le r<q$. Every integer $t$
satisfies $(t-f)(t-f-1)\ge0$, that is $t^{2}\ge(2f+1)t-f(f+1)$. Summing,
$E_j\ge(2f+1)\sigma-qf(f+1)=qf^{2}+(2f+1)r$, so
\[qE_j-\sigma^{2}\ \ge\ q^{2}f^{2}+(2f+1)rq-(qf+r)^{2}=r(q-r).\]
On the other hand $s^{2}=n+\lambda v$ and $v=hp^{j}q$ give
$\sigma^{2}=n/p^{2j}+(\lambda h/p^{j})q$, hence $qE_j-\sigma^{2}=(q-1)n/p^{2j}$, and the bound is
equivalent to the integer inequality $E_j\ge qf^{2}+(2f+1)r$, which is used next. If $\sigma<q$ then
$r=\sigma$, and $\sigma(q-\sigma)\le qE_j-\sigma^{2}$ reads $\sigma\le E_j$, which is (F). If
$\sigma\ge q$ then $f\ge1$ and $E_j\ge qf^{2}+(2f+1)r\ge qf+r=\sigma$ is (F).
\end{proof}

Equality holds in the integer inequality for the vector with $r$ coefficients $f+1$ and $q-r$
coefficients $f$: at fixed length $q$ and fixed sum $\sigma$ this balanced vector has the least
square sum, $qf^{2}+(2f+1)r$, so the lower bound for $E_j$ is the best one in terms of $q$ and
$\sigma$. Whether a given larger square sum is attained is a separate question, which neither this
bound nor the parity in (C) decides: three integers with sum $0$ cannot have square sum $4$ (the
only ways to write $4$ as a sum of three squares give $(\pm2,0,0)$ up to order), although $4$
passes both tests.

\begin{corollary}\label{cor:lambda}
Let $p$ divide $|G|$, let the Sylow $p$-subgroup of $G$ be cyclic of order $p^{e}$, and let
$p^{2a}\mid n$ with $a\ge1$. Then $p^{\min(a,e)}$ divides $\lambda$ and $s$.
\end{corollary}
\lit{The divisibility of $s$ is the cyclic case of claim C22 of solverz~\cite{solverz} (any $p$-group
quotient; Lean \texttt{not\_hasSDS\_of\_sylow}), and that of $\lambda$ is its claim C33 at exponent $1$
and follows from C22 with $s^{2}=n+\lambda v$ when $e\le a$; both also follow by
iterating~\cite[Result~2.9]{schmidtsmith} on the cyclic Sylow quotient. The statement is therefore
a special case of concurrent work, not claimed here.}

\begin{proof}
$G=S\times G'$ with $|G'|=h$ prime to $p$. Take $U=G'$. Then $Q\cong S$ is cyclic of order
$p^{e}\ge p$, which is (H1); the $p$-free part of $\exp Q$ is $1$, which gives (H2). By (C),
$p^{j}\mid\lambda h$ and $p^{j}\mid s$ for $j=\min(a,e)$, and $\gcd(h,p)=1$.
\end{proof}

\begin{example}[the hypotheses of Corollary~\ref{cor:lambda}]\label{ex:guard}
(i) \emph{Without $p\mid|G|$ no positive power of $p$ follows.} (For $e=0$ the conclusion, with
$p^{0}=1$, is empty.) The word with coefficient $1$ on $4,8,10,11,12,13,16,17,19$ and $-1$ on $5,15$ is a
signed $(20,11,2)$ difference set in $C_{20}$; $9\mid n=9$, the Sylow $3$-subgroup is trivial and
$3\nmid2$. (ii) \emph{$S$ cyclic is needed.} The signed
$(45,37,1)$ difference set in $C_3\times C_{15}$ stored in~\cite{dataset} has $9\mid n=36$ and
$3\nmid1$ (a set with these parameters in this group was first public in solverz~\cite{solverz}, in the
same period as in Remark~\ref{rem:adjm}, and later also in the two sources named there). (iii) \emph{$p^{2}\mid n$ is needed.} The quadratic character on $C_{13}$ is a signed
$(13,12,-1)$ difference set with $13\mid n=13$ and $13\nmid-1$. For ordinary difference sets the
corollary adds nothing at $j=1$: $s=k$, and $p\mid v$, $p\mid n$ give $p\mid k$ and $p\mid\lambda$.
\end{example}

\section{Zeros and support}\label{sec:zeros}

\begin{lemma}[two values]\label{lem:two}
Assume $H(p,a,U)$ and $h<p^{a}$. Then every orbit carries either one value, or two values
$r<r+p^{a}$ with $-h\le r$ and $r+p^{a}\le h$. If $m_o$ is the number of cosets of the orbit $o$
that carry the larger value ($m_o=0$ for a one-valued orbit), then
\[\textstyle \sum_om_o(p-m_o)=(p-1)N_a .\]
In particular some orbit is two-valued, and $p^{a}\le2h$.
\end{lemma}
\lit{The inequality $p^{a}\le2h$ is a special case of Turyn~\cite[Lemma~5]{turyn}, by restriction
to a cyclic character component; for $\lambda=0$ see also Arasu and
Hollon~\cite[Theorem~4.2]{arasuhollon}, and in the signed mixed-quotient form claim C21 of
solverz~\cite{solverz}. The count $\sum_om_o(p-m_o)=(p-1)N_a$ is the case $h<p^{a}$ of the defect
identity of solverz's idea I24 and claim C46. The decomposition of a quotient image by coefficient
values and orbits used in this section has an antecedent for circulant weighing matrices in Arasu,
Leung, Ma, Nabavi and Ray-Chaudhuri~\cite[Theorems~3.3, 4.3 and~7.1]{ArasuEtAlWeight16}, who
contract to integer weighing matrices and analyse the lifts by coefficient and support types
(theorem numbers as reported by a machine review of 3 December 2026; the paper was not re-opened
for this version).}

\begin{proof}
By Lemma~\ref{lem:S} the values on an orbit are congruent modulo $p^{a}$, and by
Lemma~\ref{lem:coset} they lie in $[-h,h]$, which contains at most two integers of a residue
class because $2h<2p^{a}$. Sum the last identity of Lemma~\ref{lem:image} over the $p-1$
non-identity elements $u$ of $P_1$: the right side is $2n(p-1)$, and on the left every ordered
pair of distinct cosets of one orbit occurs once, contributing $p^{2a}$ if the values differ. An
orbit has $2m_o(p-m_o)$ such pairs. Since $N_a>0$ a two-valued orbit exists, and its values
differ by $p^{a}\le2h$.
\end{proof}

\begin{theorem}[zero count]\label{thm:Z}
Assume $H(p,a,U)$ with $p$ odd and $h<p^{a}$. Then at least $n/p^{2a}$ cosets of $U$ contain an
odd number of zeros of $D$. In particular $v-k\ge n/p^{2a}$, and if $v-k<n/p^{2a}$ then
$p^{a}\le h$.
\end{theorem}
\lit{Follows at once from the Ma step of Schmidt and Smith~\cite[Results~2.8--2.9]{schmidtsmith}
(compare Millar~\cite[Lemma~3.2.5]{millar}) and the signed coset identities of He and
Wu~\cite[Lemma~4.1]{hewu}, by the deduction given here; the bound itself is not printed in the
sources checked (\report{rediscoveryp3}). The case $v=k$ is classical (Turyn~\cite[Theorem~6]{turyn}
applied to $N$).}

\begin{proof}
$p^{a}$ is odd, so the two values of a two-valued orbit have different parities. By
Lemma~\ref{lem:coset}(i), $z_c\equiv h-x_c\pmod2$; hence the cosets of the orbit with the larger
value have $z_c$ of one parity and the others of the other parity. At least $\min(m_o,p-m_o)$
cosets of the orbit have $z_c$ odd, and $\min(m_o,p-m_o)\ge m_o(p-m_o)/(p-1)$ because
$\max(m_o,p-m_o)\le p-1$. Summing over the orbits and using Lemma~\ref{lem:two} gives at least
$N_a$ cosets with $z_c$ odd, each of which holds a zero.
\end{proof}

\begin{theorem}[support]\label{thm:K}
Assume $H(p,a,U)$ and $h<p^{a}$, for any prime $p$. Then
\begin{enumerate}
\item[(K)] $k-|s|\ \ge\ 2(p^{a}-h)\,n/p^{2a}$;
\item[(E)] if $h=2$, then $p^{a}\in\{3,4\}$ and $v-k\ge2|s|-2\lambda-c\,n/p^{2a}$ with $c=5$ for
$p^{a}=3$ and $c=8$ for $p^{a}=4$.
\end{enumerate}
\end{theorem}
\lit{The support bound (K) follows at once from~\cite[Results~2.8--2.9]{schmidtsmith} and~\cite[Lemma~4.1]{hewu}
by the deduction given here, and is not printed in the sources checked (\report{rediscoveryp3});
the support and parity facts of He and Wu~\cite[Lemma~4.1, Theorem~4.4]{hewu} are inputs, and the
weighing-matrix support reduction of Arasu and Ma~\cite[Theorem~3.11]{arasuma} does not give either
bound.}

\begin{proof}
Let $s\ge0$. (K) In a two-valued orbit the smaller value is $r\le h-p^{a}<0$ and the larger is
$r+p^{a}\ge p^{a}-h>0$. Hence
\[\textstyle \sum_c(|x_c|-x_c)\ge2(p^{a}-h)\sum_o(p-m_o),\qquad
\sum_c(|x_c|+x_c)\ge2(p^{a}-h)\sum_om_o,\]
the sums on the right over the two-valued orbits. For $1\le m\le p-1$ both $m$ and $p-m$ are at
least $m(p-m)/(p-1)$, so both sums on the right are at least $N_a$ by Lemma~\ref{lem:two}. With
$\sum_c|x_c|\le k$ (Lemma~\ref{lem:coset}) this gives $k-s\ge2(p^{a}-h)N_a$ and
$k+s\ge2(p^{a}-h)N_a$.

(E) $2<p^{a}\le4$ by Lemma~\ref{lem:two}. Let $\psi(x)=x^{2}-2x+\epsilon(x)$, where
$\epsilon(x)=1$ for odd $x$ and $0$ for even $x$; on $-2,-1,0,1,2$ its values are $8,4,0,0,0$. By
Lemmas~\ref{lem:image} and~\ref{lem:coset}, $\sum_c\psi(x_c)=n+2\lambda-2s+\zeta$, where $\zeta$ is
the number of cosets with $x_c$ odd, and $\zeta\le v-k$. A one-valued orbit contributes at least
$0$. For $p^{a}=3$ a two-valued orbit has values $(-2,1)$ or $(-1,2)$ and $m\in\{1,2\}$; its
contribution $8(3-m)$ or $4(3-m)$ is at least $2m(3-m)$. For $p^{a}=4$ it has values $(-2,2)$,
$m=1$, and contributes $8=8m(2-m)$. So $\sum_c\psi(x_c)\ge g(p-1)N_a$ with $g=2$, respectively
$g=8$, and $v-k\ge\zeta\ge2s-2\lambda-(p^{2a}-g(p-1))N_a$.
\end{proof}

The proof of Theorem~\ref{thm:K} uses the orbits one at a time. All such information is in a
linear system.

\begin{theorem}[moment system]\label{thm:moments}
Assume $H(p,a,U)$ and $h<p^{a}$, with $s\ge0$. Let $\mathcal T$ be the set of value multisets that
Lemma~\ref{lem:two} allows for an orbit: $(r^{p})$ with $|r|\le h$, and $(r^{p-m},(r+p^{a})^{m})$
with $1\le m\le p-1$, $-h\le r\le h-p^{a}$. For $\tau\in\mathcal T$ put $w(\tau)=m(p-m)$ ($0$ if
constant), $\epsilon(\tau)=\sum x^{2}$, $\sigma(\tau)=\sum x$, $\alpha(\tau)=\sum|x|$ and
$\zeta(\tau)$ the number of entries $x\not\equiv h\pmod2$. If $y_\tau$ is the number of orbits of
type $\tau$, then
\[\textstyle
\sum y_\tau=\frac{v}{hp},\quad \sum wy=(p-1)N_a,\quad \sum\epsilon y=n+\lambda h,\quad
\sum\sigma y=s,\quad \sum\alpha y\le k,\quad \sum\zeta y\le v-k .\]
Consequently, if an integer vector $u\in\Z^{6}$ has $u_5,u_6\le0$,
$u\cdot(1,w,\epsilon,\sigma,\alpha,\zeta)(\tau)\le0$ for every $\tau\in\mathcal T$, and
$u\cdot(v/(hp),(p-1)N_a,n+\lambda h,s,k,v-k)>0$, no signed difference set exists.
\end{theorem}
\lit{Claim C46 of solverz~\cite{solverz} (dated 11 November 2026; its Lean file is named there but
is not in the tree at the pinned commit) uses the same relations and the same Farkas certificate,
without the restriction $h<p^{a}$; the theorem is a special case of it. The certificate is a special
case of Farkas' lemma (\cite{goemans}, the lemma after Theorem~3.1), with two slack columns.}

\begin{proof}
The six relations are the number of orbits, Lemma~\ref{lem:two}, Lemma~\ref{lem:image}, the
principal character, and Lemma~\ref{lem:coset}(iii). For the last sentence add the relations with
weights $u_i$; the two inequalities are multiplied by $u_5,u_6\le0$ and turn around. This gives
$\sum_\tau y_\tau\,u\cdot(1,w,\epsilon,\sigma,\alpha,\zeta)(\tau)\ge
u\cdot(v/(hp),(p-1)N_a,n+\lambda h,s,k,v-k)>0$, while every term on the left is at most $0$.
\end{proof}

Theorem~\ref{thm:Z} is the certificate $u=(0,1,0,0,0,1-p)$, because $\zeta\ge w/(p-1)$ on
$\mathcal T$ for odd $p$; (F) at $j=1$ is the certificate $u=(0,p^{2a-1},-1,1,0,0)$, because
$\epsilon=\sigma^{2}/p+p^{2a-1}w$ and $p\mid\sigma$ on $\mathcal T$. The system does not contain
(F) at $j\ge2$, which couples the orbits: for $\SDS(352,160,16)$ on $C_2\times C_{176}$, with
$p=2$, $a=2$, $h=2$, $n=144$, $s=76$, nine orbits $(-2,2)$, seven $(2,2)$, twenty-four $(1,1)$ and
forty-eight $(0,0)$ meet all six relations, but (F) at $j=2$ fails: $4\cdot76=304>272=n+4\lambda h$.
(The row itself was first decided in public by solverz~\cite{solverz}, between 22 October and
19 November 2026, by the credit column of~\cite{datasetcur}.)

\begin{example}[the count is attained]\label{ex:cw}
The word
\[1,1,0,0,0,1,1,0,0,-1,0,0,-1,1,0,0,0,1,-1,0,0,0,0,0\]
is a signed $(24,9,0)$ difference set in $C_{24}$, a circulant weighing matrix of weight $9$.
Arasu and Hollon~\cite[Theorem~3.2]{arasuhollon} give the existence spectrum of these matrices (from Ang, Arasu, Ma and
Strassler~\cite{AngArasuMaStrassler2008}, not opened),
which contains $v=24$; this particular word is checked from the definition by \texttt{numbers.py}.
With $U=\{0,12\}$: $h=2$, $Q=C_{12}$, $3$ is self-conjugate modulo $4$, $h<3=p^{a}$, $N_a=1$. The
coset sums are $2,2,-1$ on one orbit and $0$ on the others, and exactly one coset holds an odd
number of zeros. So the count of Theorem~\ref{thm:Z} is attained, and $p^{a}\le h$ fails for
signed sets with zeros.
\end{example}

\begin{example}[the hypotheses of Theorem~\ref{thm:Z}]\label{ex:menon}
(i) \emph{$p$ odd.} $(-1,1,1,1)$ on $C_4$ is a signed $(4,4,0)$ difference set with no zero;
with $U=1$, $p=2$, $a=1$, $h=1<2$, $N_a=1$. Likewise $D=G-2E$ for a $(16,6,2)$ difference set
$E$ in $C_2\times C_8$ has no zero and $DD^{*}=16$; with $U=C_2\times1$, $h=2<4=2^{a}$.
(ii) \emph{(H1) and $h<p^{a}$.} Let $E=\{(x,0),(0,y),(x,x):x,y\ne0\}\subset C_6\times C_6$ and
$D=G-2E$, a signed $(36,36,0)$ difference set with no zero; $p=3$, $a=1$, $N_a=4$. With $U=1$
the Sylow $3$-subgroup of $Q$ is not cyclic and $h=1<3$. With $U=1\times\langle2\rangle$,
$Q=C_6\times C_2$ satisfies $H(3,1,U)$ with $h=3=p^{a}$, and one orbit carries $-3,3,3$.
\end{example}

Whether $v-k=n/p^{2a}$ can occur in Theorem~\ref{thm:Z} is open. Equality needs every two-valued
orbit to have exactly one deviant coset holding an odd number of zeros; the moment system does not
exclude it ($\SDS(348,315,18)$ on $C_{348}$, $h=2$, $N_a=33$, meets Theorem~\ref{thm:moments} with
equality and is excluded by He and Wu~\cite[Theorem~3.2]{hewu}: $4\mid348$, $3\equiv-1\pmod4$
and $v_3(297)=3$ is odd).

\section{Two transverse descents: nine-point planes}\label{sec:plane}

When the Sylow $p$-subgroup has rank two, Lemma~\ref{lem:S} applies to several quotients at once.
For $p=3$ and the smallest case this gives an inequality.

\begin{theorem}[nine-point planes]\label{thm:plane}
Let the Sylow $3$-subgroup of $G$ be isomorphic to $C_3\times C_{3^{e}}$ with $e\ge1$, let $3$ be
self-conjugate modulo $\exp G$, and let $9\mid n$. Then
\[6|s|+k\ \le\ 3v+4\lambda .\]
\end{theorem}
\lit{Follows at once from the line congruence of Schmidt and Smith~\cite[Result~2.9]{schmidtsmith}
in two independent directions, a count on a ternary $3\times3$ plane and the quotient energy of He
and Wu~\cite[Lemma~4.1]{hewu}; the inequality is not printed in the sources checked
(\report{rediscoveryp3}).}

\begin{proof}
Let $s\ge0$. The elements of order dividing $3$ form a subgroup $H\cong\F_3^{2}$ with four
subgroups (``lines'') of order $3$. Write the Sylow $3$-subgroup as
$\langle x\rangle\times\langle y\rangle$ with $x$ of order $3$ and $y$ of order $3^{e}$, and
$w=y^{3^{e-1}}$. If $L$ is one of the three lines $\langle xw^{i}\rangle$, then the Sylow
$3$-subgroup of $G/L$ is generated by the image of $y$, so it is cyclic of order $3^{e}$. Fix two
such lines $L\ne L'$.

For $U=L$ the hypotheses $H(3,1,L)$ hold: (H1) by the choice of $L$, (H2) because the $3$-free
part of $\exp(G/L)$ is that of $\exp G$, and (H3) by $9\mid n$. The subgroup of order $3$ of the
Sylow $3$-subgroup of $G/L$ is $H/L$, so an orbit of $G/L$ is a coset of $H$, split into three
cosets of $L$. By Lemma~\ref{lem:S} the sums of $D$ over the three cosets of $L$ in a coset of $H$
are congruent modulo $3$. The same holds for $L'$.

Fix a coset of $H$ (a ``plane''), identify it with $\F_3^{2}$ by choosing an origin, and let
$w(x)\in\{-1,0,1\}$ be the coefficients of $D$ on it. Let $\ell$ be a linear form with kernel $L$.
The three line sums are congruent to some $c$, so $z=\sum_xw(x)\equiv3c\equiv0$ and
$\sum_x\ell(x)w(x)\equiv c\,(0+1+2)\equiv0\pmod 3$. The same holds for $\ell'$ with kernel $L'$;
$\ell$ and $\ell'$ are independent, hence
\begin{equation}\label{eq:moment}
z\equiv0\pmod3\qquad\text{and}\qquad\textstyle\sum_xw(x)\,x=0\ \text{ in }\F_3^{2}.
\end{equation}
Let $u$ be the number of non-zero $w(x)$. We claim $3u\le(z-6)^{2}+18$. Since $u\le9$, this holds
unless $(z-6)^{2}<9$, and then $z=6$ because $3\mid z$. If $z=6$ and $u>6$, then $u=8$ ($u\equiv
z$ modulo $2$), so the plane has seven entries $1$, one entry $-1$ at a point $a$ and one zero at
a point $b\ne a$. The sum of all points of $\F_3^{2}$ is $0$, so $\sum_xw(x)x=-2a-b=a-b\ne0$,
against~\eqref{eq:moment}.

Sum the claim over the $v/9$ planes: $\sum u=k$, $\sum z=s$, and $\sum z^{2}$ is the sum of the
coefficients of $DD^{*}$ on $H$, which is $n+9\lambda=k+8\lambda$. Hence
$3k\le k+8\lambda-12s+54v/9$, which is the claim.
\end{proof}

Of the $3^{9}$ ternary words on a plane, $729$ satisfy~\eqref{eq:moment} and none of them violates
the local inequality, while with the congruence for one line only eighteen planes violate it
(checked by \texttt{numbers.py}): the second line is needed. For $n=144$ the inequality reads
$2|s|\le v+\lambda-48$.

\section{Parity of zeros: coset covers}\label{sec:holes}

For $p=2$ the zeros do not enter through Theorem~\ref{thm:Z} (Example~\ref{ex:menon}). They enter
through $J-D$, where $J=G$ is the sum of all group elements, reduced modulo $2$ and modulo $4$.
Normalise $s\ge0$ and put $\mu=v+\lambda-2s$. We regard $N$ and $Z$ as elements of $\Z[G]$ with
coefficients $0,1$. For a subset $A$ and $g\in G$, $(AA^{*})(g)=|A\cap gA|$.

The parity identity of Lemma~\ref{lem:mod4}(i) is, away from the identity, the one stated in the
machine-generated preprint~\cite{proofxivzero}. The identities modulo $4$ and the restrictions on
the shape of a six-point zero set use the further hypotheses stated below.

\begin{lemma}\label{lem:mod4}
$X=J-D=2N+Z$ satisfies $XX^{*}=n+\mu J$. If $n$ is even and $\mu\equiv2\pmod4$, then
\begin{enumerate}
\item[(i)] every coefficient of $ZZ^{*}$ is even;
\item[(ii)] $(NZ^{*}+ZN^{*})(g)$ is odd for every $g\ne1$ with $(ZZ^{*})(g)=0$;
\item[(iii)] $(ZZ^{*})(u)\equiv2\pmod 4$ for every involution $u$.
\end{enumerate}
\end{lemma}

\begin{proof}
$XX^{*}=JJ^{*}-JD^{*}-DJ^{*}+DD^{*}=(v-2s+\lambda)J+n$, and
$XX^{*}=4NN^{*}+2(NZ^{*}+ZN^{*})+ZZ^{*}$. Modulo $2$ this gives (i). At $g\ne1$, modulo $4$:
$2(NZ^{*}+ZN^{*})(g)+(ZZ^{*})(g)\equiv2$, which gives (ii). For an involution $u$, $(ZN^{*})(u)$
counts the pairs $(z,a)$ with $z=ua$, that is $a=uz$, and equals $(NZ^{*})(u)$; so
$2(NZ^{*}+ZN^{*})(u)\equiv0$ and (iii) follows.
\end{proof}

\begin{proposition}[cover inequality]\label{prop:cover}
Let $n$ be even and $\mu\equiv2\pmod4$, and let $L$ be the subgroup generated by the quotients
$z^{-1}z'$ of zeros. Let $b_L(Z)$ be the least number of translates of $Z$ and of $Z^{*}$, all
inside one coset of $L$, whose sum has an odd coefficient at every point of that coset. Then
\[|N|\ \ge\ b_L(Z)\cdot\tfrac12\bigl(|G/L|-|(G/L)[2]|\bigr),\]
where $(G/L)[2]$ is the set of elements of order at most $2$ of $G/L$. If $G/L$ has no element of
order greater than $2$ the right side is read as $0$ and the statement is empty; otherwise a coset
$c\ne c^{-1}$ exists, the proof below shows that a cover inside one coset of $L$ exists, and
$b_L(Z)$ is defined.
\end{proposition}

\begin{proof}
Translating $D$ we may assume $Z\subseteq L$; then $b_L(Z)$ does not depend on the coset. Let
$c$ be a coset of $L$ with $c\ne c^{-1}$; in particular $c\ne L$. No element of $c$ is a quotient of two zeros, so by
Lemma~\ref{lem:mod4}(ii) $NZ^{*}+ZN^{*}$ is odd at every point of $c$. A term $az^{-1}$ of $NZ^{*}$
lies in $c$ exactly when $a\in c$, and a term $za^{-1}$ of $ZN^{*}$ lies in $c$ exactly when $a\in
c^{-1}$. So on $c$ the function is the sum of the translates $aZ^{*}$ for $a\in N\cap c$ and
$a^{-1}Z$ for $a\in N\cap c^{-1}$, all inside $c$, and at least $b_L(Z)$ negatives lie in $c\cup
c^{-1}$ (here $c\ne c^{-1}$ is used: no negative is counted twice). The sets $c\cup c^{-1}$ for different
pairs $\{c,c^{-1}\}$ are disjoint, and there are $(|G/L|-|(G/L)[2]|)/2$ such pairs.
\end{proof}

\begin{lemma}\label{lem:four}
Under the hypotheses of Proposition~\ref{prop:cover}, if $G/L$ has an element of order greater than $2$
(so that $b_L(Z)$ is defined), $|Z|=6$ and $|L|=16$, then $b_L(Z)\ge4$.
\end{lemma}

\begin{proof}
One or two translates cover at most $12<16$ points. Suppose three translates have an odd sum at
each of the $16$ points. Their multiplicities add up to $18$ and are odd, so one point has
multiplicity $3$ and the other fifteen have multiplicity $1$. Two of the three are translates of
the same set ($Z$ or $Z^{*}$), say $xA$ and $yA$. Their common points have multiplicity at least
$2$, hence $3$, so $xA\cap yA$ is the single point of multiplicity $3$ (that point lies in all three
translates, so the intersection is not empty). If $x=y$ this is false,
and if $x\ne y$ then $|xA\cap yA|=(AA^{*})(xy^{-1})$ is even by Lemma~\ref{lem:mod4}(i).
\end{proof}

\begin{lemma}[two shapes]\label{lem:shapes}
Let $G$ have exactly three involutions, $T=G[2]$, and let $D$ be a signed $(v,k,\lambda)$
difference set in $G$ with $v-k=6$, $n$ even and $\mu=v+\lambda-2|s|\equiv2\pmod4$. Then, up to
translation, one of the following holds.
\begin{enumerate}
\item[(i)] $Z$ consists of three pairs $\{g_i,g_iu_i\}$, $i=1,2,3$, in three different cosets of
$T$, where $u_1,u_2,u_3$ are the three involutions. In this case $16\mid v$, the group $L$ of
Proposition~\ref{prop:cover} has order $16$, and
\[\tfrac12(k-|s|)\ \ge\ 2\bigl(v/16-|(G/L)[2]|\bigr)\ \ge\ v/8-8 .\]
\item[(ii)] $Z$ consists of three points of one coset of $T$ and one point in each of three other
cosets of $T$.
\end{enumerate}
\end{lemma}
\lit{Lemma~\ref{lem:mod4}(ii) and (iii), Proposition~\ref{prop:cover}, Lemma~\ref{lem:four} and this
lemma are not found in the sources checked. That comparison (\report{litreport}) was made with the
two-shape statement, which is this lemma. Theorem~\ref{thm:holes} combines it with
Proposition~\ref{prop:noii}; a later machine search (\report{rediscoveryp3}) looked for the three-pair
conclusion with its bound $v/8-8$ in the sources it read and did not find it. The parity of the
zero set when $v-\lambda$ is odd is stated in a
machine-generated preprint~\cite{proofxivzero}, which does not use the negative set modulo $4$;
away from the identity, Lemma~\ref{lem:mod4}(i) is the case $v\equiv\lambda\pmod2$ of its parity
identity (Lean \texttt{zero\_count\_mod\_two}), which $\mu\equiv2\pmod4$ gives. For weighing
matrices of odd order, the bound $(v-k)^{2}-(v-k)+1\ge v$ printed by Best, Kharaghani and
Ramp~\cite[Lemma~7 and Corollary~8]{BestKharaghaniRamp} (credited there to Geramita, Geramita and
Wallis) uses the parity of the overlap of the non-zero positions of two rows; the test modulo $4$
here also uses the negative positions. He and Wu~\cite[Theorems~4.4 and~4.7]{hewu} obtain congruences
modulo $8$ from the parity of the support on cosets, when $D$ has one zero and the subgroup has odd
order, and when $D$ has between $1$ and $m$ zeros in $C_p^{m}$ with $p$ odd; they use the square sum of
the coset sums, and treat neither subgroups of even order nor the negative positions.}

\begin{proof}
Let $s\ge0$, so $|N|=(k-s)/2$. For an involution $u$, $(ZZ^{*})(u)$ is twice the number of
unordered pairs of zeros $\{z,zu\}$, so by Lemma~\ref{lem:mod4}(iii) each involution occurs an odd
number of times as the quotient of an unordered pair of zeros in a common coset of $T$. A coset of
$T$ with two zeros gives one involution once, a coset with three zeros gives each involution once,
and a coset with four gives each twice. Let $a_u$ be the number of cosets with exactly two zeros
whose quotient is $u$, and $b$ the number of cosets with three zeros. Then $a_u+b$ is odd for each
$u$. If $b=0$, each $a_u\ge1$ and the six zeros are three pairs: shape (i) (a coset with four zeros would
leave two zeros for three involutions, so it does not occur). If $b=1$, each $a_u$
is even, and since only three zeros remain, $a_u=0$: shape (ii). $b\ge2$ would need each
$a_u\ge1$ again, more than six zeros.

Assume (i). In $\F_2[G]$, $Z=\sum_ig_i(1+u_i)$. Since $(1+u_i)^{2}=0$ and $(1+u_i)(1+u_j)=T$ for
$i\ne j$, $ZZ^{*}=T\sum_{i\ne j}g_ig_j^{-1}$. By Lemma~\ref{lem:mod4}(i) this is $0$, so in $G/T$
each element occurs an even number of times among the six quotients
$\alpha^{\pm1},\beta^{\pm1},\gamma^{\pm1}$, where $\alpha=\conj g_1\conj g_2^{-1}$,
$\beta=\conj g_2\conj g_3^{-1}$, $\gamma=\conj g_3\conj g_1^{-1}$ are non-trivial with
$\alpha\beta\gamma=1$. Suppose one of them is not an involution, say $\alpha\ne\alpha^{-1}$. Then
$\alpha$ equals one of $\beta^{\pm1},\gamma^{\pm1}$; say $\alpha=\beta^{\pm1}$ (the case of
$\gamma$ is symmetric). $\alpha=\beta^{-1}$ gives $\gamma=1$, so $\alpha=\beta$ and
$\gamma=\alpha^{-2}$. Now $\gamma=\alpha^{\pm1}$ would give $\alpha^{3}=1$ (and $\alpha$ three
times) or $\alpha=1$; so $\gamma=\gamma^{-1}$, and $\alpha$ has order $4$. If all three are
involutions, they generate a group of order $4$, since $\gamma=\alpha\beta$. In both cases the
quotients of the $\conj g_i$ generate a subgroup of order $4$ of $G/T$, and $L$, which contains
$T$ and maps onto that subgroup, has order $16$. If $G/L$ has a coset different from its inverse,
Proposition~\ref{prop:cover} and Lemma~\ref{lem:four} give
$|N|\ge4\cdot\frac12(v/16-|(G/L)[2]|)$. If it has none, then $|(G/L)[2]|=|G/L|=v/16$, the right
side is $0$ and the inequality is immediate. Finally $|(G/L)[2]|\le4$ because a
quotient of $G$ has $2$-rank at most $2$.
\end{proof}

\noindent For six zeros, $n+\mu=2(k-|s|)+6\equiv2\pmod4$, so the condition $4\mid n$ used by the
dataset's program \texttt{six-hole-count} is equivalent to $\mu\equiv2\pmod4$ here. No cyclotomic or
self-conjugacy condition is used in this section.

\begin{proposition}[the second shape does not occur]\label{prop:noii}
Under the hypotheses of Lemma~\ref{lem:shapes}, shape~(ii) does not occur.
\end{proposition}
\lit{No separate literature comparison was made for this statement; the only search that bears on
it is the one for the conclusion of Theorem~\ref{thm:holes} named in the line of
Lemma~\ref{lem:shapes}. The argument is the one in the
docstring of the criterion \texttt{six-hole-count} in the checker of~\cite{dataset}, re-read by the
referee record (\report{referee797}); it is written out here in full.}

\begin{proof}
The involutions of $G$ are the elements of $T\setminus\{1\}$, so no element outside $T$ has square
$1$. Suppose $Z$ has shape~(ii). Translate $D$ so that the coset of $T$ holding three zeros is $T$
and its missing point is $1$. Then $Z=(T-1)+y_1+y_2+y_3$ with $y_1,y_2,y_3$ in three distinct
non-trivial cosets of $T$. Put $y_0=1$, $Y=y_0+y_1+y_2+y_3$, $w_i=\conj y_i\in Q=G/T$ and
$W=\{w_0,w_1,w_2,w_3\}$, four distinct elements with $w_0=1$. In $\F_2[G]$ we have $Z=T+Y$,
$T^{2}=0$ and $Ty=Ty'$ whenever $\conj y=\conj y'$, so
\[ZZ^{*}=\sum_{i=1}^{3}\bigl(Ty_i+Ty_i^{-1}\bigr)+YY^{*}\qquad\text{in }\F_2[G],\]
and by Lemma~\ref{lem:mod4}(i) this is $0$. The element $YY^{*}$ is the sum of the twelve quotients
$y_ay_b^{-1}$, $a\ne b$, and $y_ay_b^{-1}$ lies in the coset over $w_aw_b^{-1}\ne1$; in particular
it is not in $T$, so its square is not $1$. For each $b$ and each $w$ at most one $a$ has
$w_aw_b^{-1}=w$.

\emph{$W=W^{-1}$.} Let $w=w_i$, $i\ge1$, and suppose $w^{-1}\notin W$. On the coset over $w$ the
term $Ty_i$ is $1$ at each of the four points, no term $Ty_j^{-1}$ meets it, and $YY^{*}$ contributes
the $m$ quotients $y_ay_b^{-1}$ with $w_aw_b^{-1}=w$. All four coefficients are even only if these
quotients meet each of the four points an odd number of times, so $m\ge4$; as $m\le4$, $wW=W$.
Then $W\supseteq\langle w\rangle\ni w^{-1}$, a contradiction.

So $W\setminus\{1\}$ consists of involutions of $Q$ and pairs $\{x,x^{-1}\}$. The involutions of $Q$
lie in $G[4]/T$, which has $2$-rank at most $2$ because $G$ has exactly three involutions. Hence
one of: (a) $W=G[4]/T$, of order $4$ and exponent $2$; (b) $W=\langle
x\rangle$ with $x$ of order $4$; (c) $W=\{1,x,x^{-1},c\}$ with $x\ne x^{-1}$, $c^{2}=1$,
$c\ne x^{2}$. For $w\in W\setminus\{1\}$ both $w$ and $w^{-1}$ are in $W$, so on the coset over $w$
the two full cosets $Ty_i$, $Ty_j^{-1}$ ($w_i=w$, $w_j=w^{-1}$) add $2$ at every point, and the
quotients $y_ay_b^{-1}$ with $w_aw_b^{-1}=w$ must meet every point an even number of times.

(a) Let $y_i$ lie over $c_i$, with $c_3=c_1c_2$. Over $c_1$ the quotients are $y_1$, $y_1^{-1}$,
$y_3y_2^{-1}$, $y_2y_3^{-1}$. As $y_1\ne y_1^{-1}$, either $y_3=y_1y_2$ or $y_2=y_1y_3$. Over
$c_2$ likewise $y_3=y_1y_2$ or $y_1=y_2y_3$. Every choice except $y_3=y_1y_2$ twice gives some
$y_j^{2}=1$; so $y_3=y_1y_2$. Over $c_3$ the quotients are $y_3$, $y_3^{-1}$, $y_1y_2^{-1}$,
$y_2y_1^{-1}$; $y_3=y_1y_2^{-1}$ gives $y_2^{2}=1$ and $y_3=y_2y_1^{-1}$ gives $y_1^{2}=1$, a
contradiction.

(b) Let $p=y_1$, $q=y_2$, $p'=y_3$ lie over $x$, $x^{2}$, $x^{3}$. Over $x^{2}$ the quotients are
$q,q^{-1},p'p^{-1},pp'^{-1}$; as $q^{2}\ne1$, $p'p^{-1}=q^{\pm1}$. Over $x$ they are $p$, $qp^{-1}$,
$p'q^{-1}$, $p'^{-1}$. Pairing $p$ with $p'q^{-1}$ gives $p'=pq$ and $p'=pq^{-1}$, so $q^{2}=1$;
pairing $p$ with $p'^{-1}$ gives $q^{2}=pp'=1$; so $q=p^{2}=p'^{2}$. Then $p'=pq^{\pm1}\in\{p^{3},
p^{-1}\}$ and $p'^{2}=p^{2}$ give $p^{4}=1$, so $p^{2}\in T$ and $x^{2}=1$, against the order of
$x$.

(c) Let $q=y_3$ lie over $c$. Among $w_aw_b^{-1}$, $a\ne b$, the value $c$ is taken only by
$(a,b)=(3,0),(0,3)$: the others are $x^{\pm1}$, $x^{\pm2}$ and $x^{\pm1}c$, and $x^{\pm1}\ne c$
because $c=c^{-1}$ and $x\ne x^{-1}$, $x^{\pm2}\ne c$ by assumption, $x^{\pm1}c\ne c$ because
$x\ne1$. So over $c$ the quotients are $q$ and $q^{-1}$, and $q^{2}=1$, a
contradiction.
\end{proof}

\begin{theorem}[six zeros]\label{thm:holes}
Let $G$ have exactly three involutions, $T=G[2]$, and let $D$ be a signed $(v,k,\lambda)$
difference set in $G$ with $v-k=6$, $n$ even and $\mu=v+\lambda-2|s|\equiv2\pmod4$. Then, up to
translation, $Z$ consists of three pairs $\{g_i,g_iu_i\}$, $i=1,2,3$, in three different cosets of
$T$, where $u_1,u_2,u_3$ are the three involutions; $16\mid v$, the group $L$ of
Proposition~\ref{prop:cover} has order $16$, and
\[\tfrac12(k-|s|)\ \ge\ 2\bigl(v/16-|(G/L)[2]|\bigr)\ \ge\ v/8-8 .\]
\end{theorem}

\begin{proof}
Lemma~\ref{lem:shapes} and Proposition~\ref{prop:noii}.
\end{proof}

\noindent By the remark after Lemma~\ref{lem:shapes}, for $v-k=6$ the two conditions ``$n$ even and
$\mu\equiv2\pmod4$'' say the same as $4\mid n$.

The implementation \texttt{six-hole-count} of~\cite{dataset} uses this theorem, and its column of
Table~\ref{tab:criteria} counts it. Computation~\ref{comp:holes} below is kept as the historical
record of how its row was first excluded; Theorem~\ref{thm:holes} now excludes it directly.

\begin{computation}\label{comp:holes}
A signed $(384,378,234)$ difference set in $C_8\times C_{48}$ has $v-k=6$, $n=144$, $s=300$,
$\mu=18$ and $|N|=39<40=384/8-8$, so by Lemma~\ref{lem:shapes} and the bound of shape~(i) its zero
set would have shape (ii), which Proposition~\ref{prop:noii} excludes. Historically, an earlier draft of this paper excluded shape (ii) on this
group by enumeration: of the $\binom{95}{3}$ triples of non-trivial cosets of $T$, $175$ pass the
necessary condition of Lemma~\ref{lem:mod4}(i) in $G/T$, and none of their $11{,}200$ lifts passes
in $G$ (function \texttt{triple\_type\_census} of that draft's program, which \texttt{numbers.py}
re-runs; it is the draft's code, not an independent enumeration). Shape (i) needs $|N|\ge40$ and
shape (ii) does not occur, so no such set exists. In the dataset the row
has tier ``single route, independently re-derived'', and \texttt{six-hole-count} fires on it.
\end{computation}
\lit{The enumeration is not found in the sources checked; it is a computation of the project.}

\section{Multipliers through the cross-correlation}\label{sec:mult}

The starting points of this section are Turyn's multiplier argument~\cite[Theorem~4]{turyn},
McFarland~\cite[Theorem~1, pp.~26--28]{McFarlandThesis}, for integer group-ring elements, as quoted by
Gordon~\cite[Theorem~5.1]{gordon}, the survey of Gordon and
Schmidt~\cite[Result~2.5 and Theorem~3.1]{gordonschmidt} and, for the rigidity step, the proof of
McFarland's Theorem~6~\cite[pp.~69--70]{McFarlandThesis}, which for ordinary difference sets divides the cross
product and invokes his Theorem~4, and Leung, Ma and Schmidt~\cite{lms}. Arasu and Xiang~\cite{ArasuXiang1995} treat central group-ring elements; their
paper was not obtained, so the comparison of the sparse signed threshold of
Theorem~\ref{thm:mult} with it remains open.

A unit $t$ modulo $\exp G$ is a \emph{multiplier} of $D$ if $D^{(t)}=gD$ for some $g\in G$. Put
\[T_t=D^{(t)}D^{*},\qquad F_t=T_t-\lambda G .\]

\begin{lemma}\label{lem:F}
For every $t$ prime to $v$:
\begin{enumerate}
\item[(i)] $F_tF_t^{*}=n^{2}$, $|F_t|=n$ and $DF_t=nD^{(t)}$;
\item[(ii)] $t$ is a multiplier if and only if $F_t=ng$ for some $g\in G$, if and only if every
coefficient of $F_t$ is non-negative.
\end{enumerate}
\end{lemma}
\lit{Generalizes Gordon and Schmidt~\cite[Result~2.5]{gordonschmidt} (credited there to McFarland)
to signed words; the proof works in the integer group ring. For ordinary difference sets the cross product and
nonnegative-coefficient test go back to R.~H.~Bruck~\cite[proof of Theorem~4.2, p.~472, (4.13) and
(4.14)]{Bruck1955} (1955). See also R.~L.~McFarland~\cite[Lemma~1]{McFarland1965} (1965), and his 1970
thesis~\cite[Lemma~16 and its corollary, pp.~65--66]{McFarlandThesis}. Here the same identities apply to signed
words.}

\begin{proof}
(i) $D^{(t)}D^{(t)*}=(DD^{*})^{(t)}=n+\lambda G$, so $T_tT_t^{*}=(n+\lambda G)^{2}
=n^{2}+(2n\lambda+\lambda^{2}v)G$, and $|T_t|=s^{2}$. Hence
$F_tF_t^{*}=T_tT_t^{*}-2\lambda s^{2}G+\lambda^{2}vG=n^{2}+2\lambda(n+\lambda v-s^{2})G=n^{2}$,
$|F_t|=s^{2}-\lambda v=n$, and $DF_t=D^{(t)}(n+\lambda G)-\lambda sG=nD^{(t)}$.
(ii) If $D^{(t)}=gD$ then $T_t=g(n+\lambda G)$ and $F_t=ng$. If $F_t=ng$ then
$nD^{(t)}=DF_t=ngD$. If $F_t\ge0$: $\sum_xF_t(x)^{2}=n^{2}=(\sum_xF_t(x))^{2}$, so the products
$F_t(x)F_t(y)$, $x\ne y$, which are non-negative, all vanish, and $F_t=ng$.
\end{proof}

\subsection{Divisors of \texorpdfstring{$F_t$}{F\_t}}

Let $e=\exp G$ and, for a prime $q$, let $e_q$ be the $q$-free part of $e$ and $G=G_q\times H_q$
with $G_q$ the Sylow $q$-subgroup; so $e_q=\exp H_q$. Call $q$ \emph{good} for $t$ if $t\equiv
q^{j}\pmod{e_q}$ for some $j\ge0$ or $q$ is self-conjugate modulo $e$.

\begin{lemma}[divisibility]\label{lem:div}
Let $t$ be prime to $v$, $q$ a prime with $q^{a}\mid n$, $a\ge1$, and $w=v_q(v)$.
\begin{enumerate}
\item[(L)] If $q$ is good for $t$, then $q^{\max(0,a-w)}$ divides every coefficient of $F_t$.
\item[(I)] Let $w\ge1$, $t\equiv1\pmod{e_q}$ and $t\not\equiv1\pmod e$, and let $j=v_q(t-1)$
(computed modulo the $q$-part of $e$). Put $\varepsilon=1$ if $a$ is even and $q$ is
self-conjugate modulo $e$, and $\varepsilon=0$ otherwise. Then $q^{\min(a,\,a-w+j+\varepsilon)}$
divides every coefficient of $F_t$ (when the exponent is positive).
\item[(M)] Let $G_q$ be cyclic of order $\ell=q^{w}$, $w\ge1$, and let $q$ be good for $t$. Then
$q$ divides every coefficient of $F_t$ if and only if $q\mid\lambda$, or $q$ is odd and
$t^{(\ell-1)/2}\equiv1\pmod q$.
\end{enumerate}
\end{lemma}
\lit{(L) generalizes the divisibility step in the proof of Gordon and
Schmidt~\cite[Theorem~3.1]{gordonschmidt} to signed words and to the prime-to-$q$ conductor; the
ramified condition appears for $\lambda=0$ in Arasu and Seberry~\cite[Theorem~12]{arasuseberrycw},
quoting Arasu and Xiang~\cite{ArasuXiang1995}. (I) and the exact test (M) are not found in the
sources checked; Arasu and Xiang's paper itself was not available for that comparison. When $n$ is
odd and self-conjugate modulo $e$, the square-class condition in (M) can be compared with the
quadratic Gauss sums of Leung and Schmidt~\cite[Proposition~2.11]{leungschmidt16}, on which
$\sigma_t$ acts by Legendre symbols; that comparison has not been carried out.}

\begin{proof}
For a non-principal character $\chi$ put $y=\chi(D)$; then $y\conj y=n$ and
$\chi(F_t)=\sigma_t(y)\conj y$, while the principal character gives $|F_t|=n$.

(L) By Lemma~\ref{lem:val} (with $m=e$), $v_{\fQ}(\chi(F_t))=v_{\fQ}(n)\ge a\,v_{\fQ}(q)$ for every
$\chi$ and every prime $\fQ$ of $\Q(\zeta_e)$ above $q$. By Lemma~\ref{lem:inv}, $q^{a}\mid
vF_t(g)$.

(I) Let $M=\Q(\zeta_{e_q})$. Consider $F_t-n$, whose character values are $\chi(F_t)-n$. Write a
character of $G$ as $\chi=\psi\eta$ with $\psi$ a character of $G_q$ of order $q^{b}$ and $\eta$ a
character of $H_q$. Since $t\equiv1\pmod{e_q}$, $\chi^{t}=\psi^{t}\eta$. If $b\le j$ then
$\psi^{t}=\psi$, so $\sigma_t(y)=y$ and $\chi(F_t)-n=0$ (also for the principal character). Let
$b>j$, $K_b=M(\zeta_{q^{b}})$ and $\zeta=\zeta_{q^{b}}$. The automorphism $\sigma_t$ of $K_b$ fixes
$M$, and every prime of $M$ above $q$ is totally ramified in $K_b$; so $\sigma_t$ fixes every
prime $\fQ$ of $K_b$ above $q$, and $\alpha=(\sigma_t(y)\conj y-n)/q^{a}$ is integral at all of
them. The elements of $K_b$ integral at all primes above $q$ are the combinations
$\sum_ic_i\zeta^{i}$ with $c_i\in M$ integral at the primes above $q$, because the ring of
integers of $K_b$ is $\Z[\zeta_{e_q}][\zeta]$. The trace of $K_b/M$ maps $\zeta^{i}$ to
$q^{b-1}(q-1)$, $-q^{b-1}$ or $0$ according as $\zeta^{i}$ has order $1$, $q$ or more. The
characters $\psi^{u}\eta$, $u\in(\Z/q^{b})^{\times}$, are the conjugates of $\chi$ under
$\mathrm{Gal}(K_b/M)$, hence for $g\in G$
\[\textstyle\sum_u(\psi^{u}\eta)(F_t-n)\,\conj{(\psi^{u}\eta)(g)}
=q^{a}\,\Tr_{K_b/M}\bigl(\alpha\,\conj{\chi(g)}\bigr)\]
is $q^{a+b-1}$ times an element of $M$ integral above $q$. Summing over $\eta$ and over the cyclic
subgroups $\langle\psi\rangle$ of order $q^{b}>q^{j}$ of the character group of $G_q$, Fourier
inversion shows that $v\,(F_t-n)(g)$ is divisible by $q^{a+j}$. So $v_q((F_t-n)(g))\ge a+j-w$,
and $q^{a}\mid n$ gives the claim with $\varepsilon=0$.

Let $\varepsilon=1$. It suffices to improve the terms with $b=j+1$ by a factor $q$. By
Lemma~\ref{lem:val}(ii), applied in $K_b$, $v_{\fQ}(y)=v_{\fQ}(\conj y)\ge(a/2)v_{\fQ}(q)$, so
$y=q^{a/2}x$ with $x=\sum_ic_i\zeta^{i}$ and $\conj x$ integral above $q$, and
$\alpha=(\sigma_t(x)-x)\conj x$. As $v_q(t-1)=b-1$, $\omega=\zeta^{t-1}$ is a primitive $q$-th
root of unity and $\sigma_t(x)-x=\sum_ic_i\zeta^{i}(\omega^{i}-1)$ is $1-\omega$ times an element
integral above $q$. Finally $\Tr_{K_b/M}((1-\omega)\zeta^{i})$ is divisible by $q^{b}$: with
$\omega=\zeta^{q^{b-1}c}$, $q\nmid c$, the powers $\zeta^{i}$ and $\zeta^{i+q^{b-1}c}$ have the
same order unless one has order $1$ and the other order $q$, and then their traces differ by
$q^{b-1}(q-1)+q^{b-1}=q^{b}$.

(M) Let $\kappa$ be an algebraic closure of $\F_q$ and $G_q=\langle c\rangle$. Since
$q\nmid|H_q|$, the map $Y\mapsto(Y_\eta)_\eta$,
\[\textstyle Y_\eta=\sum_{i,h}Y(c^{i}h)\,\eta(h)\,(1+u)^{i}\in A=\kappa[u]/(u^{\ell}),\]
$\eta$ running over the characters $H_q\to\kappa^{\times}$, is an isomorphism of $\kappa[G]$ onto a
product of copies of $A$. For $r$ prime to $q$ let $\tau_r$ be the automorphism
$u\mapsto(1+u)^{r}-1=ru+\dots$ of $A$; it preserves the order of vanishing at $u=0$ and multiplies
the leading coefficient of an element of order $\rho$ by $r^{\rho}$. We have
$(Y^{(t)})_\eta=\tau_t(Y_{\eta^{t}})$ and $(Y^{*})_\eta=\tau_{-1}(Y_{\eta^{-1}})$, and if $Y$ has
coefficients in $\F_q$ then $Y_{\eta^{q}}$ is $Y_\eta$ with its coefficients raised to the $q$-th
power, so it has the same order. Further $G_\eta=0$ for $\eta\ne1$ and
$G_1=|H_q|\sum_{i<\ell}(1+u)^{i}=|H_q|u^{\ell-1}$. Let $r_\eta\in\{0,\dots,\ell\}$ be the order of
$D_\eta$. As $q\mid n$, \eqref{eq:def} reads $D_\eta\,\tau_{-1}(D_{\eta^{-1}})=\lambda G_\eta$.

Let $\eta\ne1$. Then $r_\eta+r_{\eta^{-1}}\ge\ell$. If $t\equiv q^{j}\pmod{e_q}$ then
$r_{\eta^{t}}=r_\eta$; if $q$ is self-conjugate then $r_{\eta^{-1}}=r_\eta$ for every $\eta$, so
$2r_\eta\ge\ell$ for every $\eta\ne1$. In both cases $r_{\eta^{t}}+r_{\eta^{-1}}\ge\ell$ and
$(F_t)_\eta=\tau_t(D_{\eta^{t}})\tau_{-1}(D_{\eta^{-1}})=0$.

Let $\eta=1$ and $r=r_1$. If $q\mid\lambda$ then $2r\ge\ell$ and
$(F_t)_1=\tau_t(D_1)\tau_{-1}(D_1)=0$. If $q\nmid\lambda$, then
$D_1\tau_{-1}(D_1)=\lambda|H_q|u^{\ell-1}\ne0$ forces $2r=\ell-1$, so $q$ is odd; if $\gamma$ is
the leading coefficient of $D_1$, then $(-1)^{r}\gamma^{2}=\lambda|H_q|$, and
$\tau_t(D_1)\tau_{-1}(D_1)=t^{r}(-1)^{r}\gamma^{2}u^{\ell-1}$. So
$(F_t)_1=(t^{r}-1)\lambda|H_q|u^{\ell-1}$, which vanishes if and only if $t^{(\ell-1)/2}\equiv1\pmod
q$. Since the transform is an isomorphism, $F_t\equiv0\pmod q$ exactly when every component
vanishes, which proves both directions.
\end{proof}

The ``only if'' half of (M) uses only the principal component, so it holds without goodness at
$q$. The condition in (M), $t^{(\ell-1)/2}\equiv1\pmod q$, cannot be dropped: for the quadratic
character on $C_5$ ($P=\{1,4\}$, $N=\{2,3\}$, $\lambda=-1$, $q=\ell=5$) both units $t=2$ and $t=4$
make $q$ good, $2$ is a non-square and $4$ a square modulo $5$, and correspondingly $F_2$ is not
divisible by $5$ while $F_4=5\cdot[0]$.

\subsection{The lower bound and the theorem}

\begin{lemma}\label{lem:beta}
For every $t$ prime to $v$ and every $g\in G$, with $\nu=\min(|P|,|N|)$:
\begin{enumerate}
\item[(i)] $T_t(g)\ \ge\ \max(-2\nu,\ 2|s|-v)\ =\ \lambda-\beta$, where
$\beta=\lambda+\min(k,v-|s|)-|s|$;
\item[(ii)] if $D$ has no zero and $v>1$, then $T_t(g)\equiv v\equiv\lambda\pmod4$.
\end{enumerate}
\end{lemma}

\begin{proof}
$T_t(g)=\sum_xf(x)f'(x)$, where $f$ is the coefficient function of $D$ and $f'$ that of
$g^{-1}D^{(t)}$; both take the value $1$ on $|P|$ points and $-1$ on $|N|$ points. Let $\alpha$
and $\delta$ be the numbers of $x$ with $f(x)f'(x)=1$ and $=-1$. A point counted by $\delta$ lies
in $N\cap P'$ or in $P\cap N'$ (with $P',N'$ for $f'$), and each of these has at most $\nu$
points; so $T_t(g)\ge-\delta\ge-2\nu$. The supports of $f$ and $f'$ have $k$ points each and share
$\alpha+\delta\ge2k-v$ points, so $T_t(g)=(\alpha+\delta)-2\delta\ge2k-v-4\nu=2|s|-v$, since
$k-2\nu=|s|$. Finally $2\nu=k-|s|$ gives $\max(-2\nu,2|s|-v)=|s|-\min(k,v-|s|)$. (ii) With no
zero, $T_t(g)=v-2\delta$ and $\delta=|N\cap P'|+|P\cap N'|=2(|N|-|N\cap N'|)$. For $t=1$ and
$g\ne1$ this gives $\lambda\equiv v$.
\end{proof}

\begin{theorem}[signed multiplier theorem]\label{thm:mult}
Let $t$ be prime to $v$ and let $B$ be a positive integer dividing every coefficient of $F_t$
(then $B\mid n$); for instance the product over the primes $q\mid n$ of the largest power of $q$
that Lemma~\ref{lem:div} gives. Put $S=F_t/B$. Then $SS^{*}=(n/B)^{2}$, $|S|=n/B$, $S(g)\ge-\beta/B$
for every $g$, and $t$ is a multiplier of $D$ if and only if $S\ge0$. In particular $t$ is a
multiplier in each of the following cases:
\begin{enumerate}
\item[(a)] $B>\beta$;
\item[(b)] $k=v>1$ and $\mathrm{lcm}(4,B)>\beta$;
\item[(c)] $B=n$, or, more generally, $B$ is such that every $Y\in\Z[G]$ with
$YY^{*}=(n/B)^{2}$ and $|Y|=n/B$ is $\pm(n/B)g$ for some $g\in G$. This is a hypothesis on $B$,
not a property of all integral words: Example~\ref{ex:sharp}(i) has $B=2<n=4$ and an
$S=F_5/2$ with $SS^{*}=4$ that is not of this form.
\end{enumerate}
\end{theorem}
\lit{The signed coefficient threshold generalizes Turyn~\cite[Theorem~4]{turyn} and the
non-negative coefficient step in Gordon and Schmidt~\cite{gordonschmidt}; in the regime $|s|\ge
v-k$ it follows from the proof of Turyn's Theorem~4 applied to $G-D$, and (b) from the second
multiplier theorem applied to $N$. The sparse threshold $B>\lambda+k-|s|$ (the regime $|s|<v-k$)
is not found in the sources checked. Arasu and Xiang's multiplier theorem for
central elements of $\Z G$~\cite{ArasuXiang1995}, which could contain it, was not obtained; it is
known here through two secondary accounts. Gerlich~\cite[pp.~64--67]{Gerlich2005} reports, for ordinary
difference sets, the threshold $m/(v,m)>\lambda$ of Arasu and Xiang's Theorem~2.4; his Theorem~1 proves a
specialization, and its proof applies both cases of that theorem with $N=G$ (Gerlich's note
was read by machine reviews of 3 and 4 December 2026, not by the session that wrote this line). Arasu and
Seberry~\cite[Theorem~12]{arasuseberrycw} quote the scalar-norm case $RR^{*}=a$ with a condition on their
function $M$. Neither account gives a threshold with $k-|s|$, and neither settles what the original
theorem contains. For clause (c) with $B=n$: for ordinary difference sets see Gordon and
Schmidt~\cite[Result~2.5(b)]{gordonschmidt}. Here the signed case $B=n$ follows by the same norm-one argument
as in their proof of Theorem~3.1. Gordon~\cite[Theorem~5.1]{gordon} is the case
$B=n$, $\gcd(v,n)=1$ in which $t$ is a power of every prime dividing $n$; clause (L) also allows
self-conjugate primes, which Gordon's theorem does not, and the ordinary difference-set result of
Gordon and Schmidt is an antecedent of the signed statement, not the statement itself. For the rigidity hypothesis in (c) see McFarland~\cite[Theorem~4, and the proof of Theorem~6,
pp.~69--70]{McFarlandThesis} and Leung, Ma and Schmidt~\cite{lms}.}

\begin{proof}
The identities and the equivalence are Lemma~\ref{lem:F}; $B\mid|F_t|=n$; and $F_t(g)=T_t(g)-\lambda\ge-\beta$
is Lemma~\ref{lem:beta}. (a) $S(g)>-1$ is an integer. (b) By Lemma~\ref{lem:beta}(ii), $4\mid
F_t(g)$, so $\mathrm{lcm}(4,B)$ divides $F_t(g)>-\mathrm{lcm}(4,B)$. (c) $S=\pm(n/B)g$ and $|S|>0$
fixes the sign; for $B=n$, $SS^{*}=1$ forces $S=\pm g$.
\end{proof}

For ordinary difference sets $\beta=\min(\lambda,v-2k+\lambda)$ and (a) with clause (L) contains the
second multiplier theorem. The bound in (a) is attained:

\begin{example}\label{ex:sharp}
(i) On $C_6$, $D=-[0]+[1]+[3]+[4]$ has $n=4$, $\lambda=0$, $\beta=2$; for $t=5$ clause (L) gives
$B=2=\beta$, the least coefficient of $F_5$ is $-2$, and $5$ is not a multiplier. (ii) On
$C_{13}$, $D=G-2\{0,1,4,6\}$ has $n=12$, $\lambda=1$, $\beta=4$. For $t=2$, $B=4=\beta$, $F_2$ has
a coefficient $-4$, and $2$ is not a multiplier; for $t=3$, $B=12$ and $3$ is a multiplier. So
Hall's condition ``$p>\lambda$'' does not suffice for signed sets.
\end{example}
\lit{McFarland's thesis~\cite[pp.~65--66]{McFarlandThesis} already gives a ternary word on $C_{91}$ with
$\lambda=0$ and $n=36$ for which neither $2$ nor $3$ is a multiplier. It is an antecedent for the failure of the
ordinary threshold; the two words above have $B=\beta$.}

\begin{proposition}[fixed fibres and reflection]\label{prop:fibres}
Let $B$ and $S$ be as in Theorem~\ref{thm:mult}, $m=n/B$, and $K=\{x^{t-1}:x\in G\}$.
\begin{enumerate}
\item[(i)] The sum of the coefficients of $S$ is $m$ on $K$ and $0$ on every other coset of $K$.
\item[(ii)] If $D^{(u)}=D$ for every $u$ in a group $H_0$ of units, then $S^{(u)}=S$ for $u\in
H_0$; if moreover $t^{2}\in H_0$, then $S^{(-t)}=S$.
\item[(iii)] Hence, if $D$ is fixed by $H_0$ and every $Y\in\Z[G]$ with these symmetries, with
the coset sums of (i), with $-\beta/B\le Y(x)\le m$ and $\sum_xY(x)^{2}=m^{2}$, is a multiple of a
group element, then $t$ is a multiplier.
\end{enumerate}
\end{proposition}
\lit{Not found in the sources checked as a combined test; the ingredients (projection modulo $K$,
the involution identity) follow from~\cite[Result~2.5]{gordonschmidt} and Arasu, Gordon and
Zhang~\cite[Lemma~2.5]{agz}. Leung, Ma and
Schmidt~\cite[Theorem~3.3 and the proof of Theorem~1.4]{lms} use a symmetry $X^{(z)}=X$ and a lower
bound on the identity coefficient to force a normalized cross-correlation to be trivial for
ordinary difference sets, where the bound is $-\lambda/n_1$; parts (ii) and (iii) use that idea
with the signed bound $-\beta/B$, together with the coset sums of (i) and the reflection
$S^{(-t)}=S$.}

\begin{proof}
(i) Modulo $K$ the elements $x^{t}$ and $x$ agree, so the image of $D^{(t)}$ in $\Z[G/K]$ is that
of $D$, and the image of $F_t$ is that of $DD^{*}-\lambda G=n$. (ii) $(D^{(t)}D^{*})^{(u)}
=(D^{(u)})^{(t)}(D^{(u)})^{*}=D^{(t)}D^{*}$ and $G^{(u)}=G$. If $D^{(t^{2})}=D$, then
$(D^{(t)}D^{*})^{(-t)}=(D^{(t^{2})})^{*}D^{(t)}=D^{*}D^{(t)}$. (iii) $S$ is such a $Y$
(Theorem~\ref{thm:mult} and $\sum S(x)^{2}=m^{2}$, which also gives $S(x)\le m$), so $S=\pm mg$,
and $|S|=m>0$ fixes the sign; Theorem~\ref{thm:mult} gives the multiplier.
\end{proof}

\begin{example}\label{ex:eight}
$D=(-1,1,0,0,1,1,0,0)$ on $C_8$ has $DD^{*}=4$ and $\beta=2$. For $t=5$ clause (I) of
Lemma~\ref{lem:div} gives the divisor $4=n$ ($w=3$, $j=2$, $\varepsilon=1$), so Theorem~\ref{thm:mult}
already shows that $5$ is a multiplier. The example only illustrates how (i) to (iii) work with a smaller
divisor: take $B=2$, which is all that (M) gives ($2\mid\lambda=0$) and for which
Theorem~\ref{thm:mult}(a) does not apply. Then $m=2$ and $K=\{0,4\}$. A
non-monomial $Y$ of sum $2$ and square sum $4$ with entries $\ge-1$ has three entries $1$ and one
$-1$; by (i) both points of $K$ are $1$ and the other two entries lie in one coset of $K$ with
opposite signs. With $H_0=\{1\}$ and $t^{2}=1$, (ii) gives $Y^{(3)}=Y$: multiplication by $3$
exchanges the cosets $\{1,5\}$ and $\{3,7\}$, so the coset is $\{2,6\}$, and it exchanges $2$ and
$6$, which excludes opposite signs. So (iii) shows that $5$ is a multiplier; indeed
$D^{(5)}=D$.
\end{example}

\begin{lemma}[fixed translates]\label{lem:centre}
(i) If $t$ is a multiplier of $D$, some translate of $D$ is fixed by $x\mapsto x^{t}$, and for that
translate $P$ and $N$ are unions of orbits of $\langle t\rangle$ on $G$. (ii) If $\gcd(s,v)=1$, one
translate of $D$ is fixed by all multipliers of $D$.
\end{lemma}

\begin{proof}
(i) Let $D^{(t)}=gD$. If $\chi^{t}=\chi$ then $\chi(D)=\chi(D^{(t)})=\chi(g)\chi(D)$, and
$\chi(D)\ne0$ unless $\chi$ is principal, so $\chi(g)=1$. The characters with $\chi^{t}=\chi$ are
those trivial on $\{x^{1-t}\}$, so $g=c^{1-t}$ for some $c$, and $(cD)^{(t)}=c^{t}gD=cD$. (ii) For
$Y\in\Z[G]$ put $\Pi(Y)=\prod_xx^{Y(x)}\in G$; then $\Pi(cY)=c^{|Y|}\Pi(Y)$ and
$\Pi(Y^{(t)})=\Pi(Y)^{t}$. Choose $c$ with $c^{s}=\Pi(D)^{-1}$ and put $D'=cD$, so $\Pi(D')=1$. If
$D'^{(t)}=g'D'$ then $1=\Pi(D')^{t}=g'^{s}$, so $g'=1$.
\end{proof}

\begin{corollary}[orbit count]\label{cor:orbits}
Let $\mathcal M$ be a set of units each of which is a multiplier of every signed $(v,k,\lambda)$
difference set in $G$. If one exists, then for every $t\in\mathcal M$ there are disjoint unions of
orbits of $\langle t\rangle$ on $G$ with $|P|$ and $|N|$ points; if $\gcd(s,v)=1$, the same holds
for the orbits of the group generated by $\mathcal M$. An element of order $d$ lies in an orbit of
size $|\{t\bmod d\}|$, $t$ in the group.
\end{corollary}
\lit{Orbit counting after fixing a translate is found in Gordon~\cite[Section~5]{gordon} and in
Theorems z15, z27 and z28 of solverz~\cite{solverz}. Individual centring follows from McFarland's
thesis~\cite[Lemma~10, pp.~23--26]{McFarlandThesis}; for $s=0$ apply it to $D+G$. That a multiplier fixes some
translate is also the last
sentence of Gordon's~\cite[Theorem~5.1]{gordon} (McFarland) for the units of that theorem, is quoted for
$\lambda=0$ and cyclic $G$ by Tan~\cite[Results~2.2 and~2.3]{Tan2026CW}, and is classical
for ordinary difference sets; Lemma~\ref{lem:centre}(i) is the same conclusion for every multiplier of a
signed set, proved by characters, and is not claimed here. The product normalization for ordinary
sets, used for Lemma~\ref{lem:centre}(ii), is credited to J.~Jans by McFarland and
Rice~\cite[Section~2, p.~376]{mcfarlandrice}. For the signed normalization under $\gcd(s,v)=1$ see also solverz
(Step~4 of its multiplier theorem, claim C9). The proof of McFarland and Rice~\cite[Theorem~2]{mcfarlandrice}
gives simultaneous centring here as well. This is an inference from a theorem on ordinary difference sets, not
a signed statement of that paper; the argument is as follows. Adding $G$ when $s=0$ keeps the norm modulo $G$
and makes every character value non-zero, so each multiplier has one translation, and a translate is fixed by
all multipliers as soon as this holds in the image on each factor of a decomposition of $G$ into cyclic groups
of prime power order. If the multipliers act on such a factor through a cyclic group, centre the image for a
multiplier that induces a generator. Otherwise the factor has order $2^{a}$, $a\ge3$, and some multiplier induces
inversion; centre the image for it. Every non-principal character value is then real with square $n$, and $n$ is
the square of an integer by the character of order two, so all character values are rational and every
odd power fixes the image. So the condition $\gcd(s,v)=1$ is sufficient for the short proof above and is not
needed for the existence of a common centre. The combined criterion is not found in the sources checked.}

\begin{proof}
For one $t$, Lemma~\ref{lem:centre}(i) gives a translate whose $P$ and $N$ are unions of orbits of
$\langle t\rangle$; if $\gcd(s,v)=1$, Lemma~\ref{lem:centre}(ii) gives one translate fixed by every
$t\in\mathcal M$, so $P$ and $N$ are unions of orbits of the group they generate. The orbit of an
element $x$ of order $d$ is $\{x^{t}\}$, and $x^{t}=x^{t'}$ exactly when $t\equiv t'\pmod d$; so it
has one point for each residue modulo $d$ of the elements of the group.
\end{proof}

\begin{example}\label{ex:341}
$\SDS(341,21,1)$ on $C_{341}$: $n=20$, $s=19$, $|N|=1$, $\beta=3$. A unit that is a power of $2$
or a power of $5$ modulo $341$ has $B\ge4$ or $B\ge5$ by (L), larger than $\beta$; these units
generate a group of order $150$, and $\gcd(s,v)=1$. Its orbits on $C_{341}$ have sizes
$1,10,15,15,150,150$; the negative entry is the fixed point and $20$ is not a sum of the other
sizes. So no such set exists. Here $\gcd(v,n)=1$, but no unit except $1$ is a power of both $2$
and $5$, so~\cite[Theorem~5.1]{gordon} gives nothing.
\end{example}

\begin{example}\label{ex:213}
$\SDS(213,97,22)$ on $C_3\times C_{71}$: $n=75=3\cdot5^{2}$, $|P|=83$, $|N|=14$. Take $t=25$. It
is a power of $5$, so (L) gives $5^{2}$; the Sylow $3$-subgroup is cyclic of order $3$,
$25\equiv1\pmod 3$ and $25$ is a power of $3$ modulo $71$, so (M) gives $3$. Hence $B=n$ and $t$ is
a multiplier. It has order $5$ modulo $71$, so it fixes three points and has $42$ orbits of size
$5$, and $83\equiv3$, $14\equiv4\pmod5$ would need seven fixed points. Here $3\mid\gcd(v,n)$.
\end{example}
\lit{Examples~\ref{ex:341} and~\ref{ex:213}, and Examples~\ref{ex:203} and~\ref{ex:494} below:
the written arguments are not found in the sources checked (these four are the explicit examples
compared in \report{litreport}). Example~\ref{ex:33} below comes from an earlier draft and
was not among the examples compared there; no literature comparison was made for it. On the rows
themselves, by the credit column of~\cite{datasetcur}: for $(213,97,22)$ it is Theorem~B of Leung and
Schmidt~\cite{LeungSchmidt2005} that yields the exclusion, by the argument below (first public source, 2005),
and the row is also decided in the Lean files of~\cite{fourndrxxs} (27 to 28 November 2026), there with the
same unit $t=25$, and by solverz~\cite{solverz} (30 November 2026); the row of Example~\ref{ex:203} is decided
in~\cite{fourndrxxs} (first public source, 27 to 28 November 2026) and also by solverz (30 November to
4 December 2026); the rows of Examples~\ref{ex:341} and~\ref{ex:494} were first public in~\cite{dataset}
(29 November 2026) and are also decided by solverz (5 December, and 30 November to 4 December 2026); and
the row of Example~\ref{ex:33} was already ``No'' in version 2.0 of Gordon's table~\cite{lajolla}. An earlier verdict on a
row does not say whether the argument is the same. A machine reading of December 2026 reports that both Lean
cases (the rows of Examples~\ref{ex:213} and~\ref{ex:203}) are already in the 27 November tree
of~\cite{fourndrxxs}, in \texttt{SignedLong213.lean} and \texttt{SignedSevenCases.lean}.

\emph{The row $(213,97,22)$ from Theorem~B.} In~\cite[Theorem~B]{LeungSchmidt2005} take $u=p=3$ and $w=71$. The
number $F(213,75)$ of that paper is squarefree, $5$ has order $2$ modulo $3$ and order $5$ modulo $71$, so
its hypotheses hold; the subgroup $B$ there is trivial, and so is the group element there whose order divides
$2$. Up to translation, the coefficients of $D$ on each coset of $C_3$ are $(c,c+z,c\pm z)$ with one sign
for all cosets, where $c$ and $z$ are integers that depend on the coset and $Z=\sum z\,g\in\Z[C_{71}]$. A
character of $G$ that is faithful on $C_3$ and trivial on $C_{71}$ takes the value
$|Z|(\zeta_3\pm\zeta_3^{2})$ up to a root of unity; the plus sign would give $|Z|^{2}=75$, which is not a
square. With the minus sign $|\zeta_3-\zeta_3^{2}|^{2}=3$, so every character of $C_{71}$ gives $ZZ^{*}=25$.
The coefficients of $D$ are in $\{-1,0,1\}$, so each non-zero $z$ is $\pm1$ and forces $c=0$. Hence $25$
cosets contain a coefficient $-1$ each, but $|N|=14$.}

\section{Multipliers on the part prime to \texorpdfstring{$n$}{n}}\label{sec:R}

Clause (L) of Lemma~\ref{lem:div} loses $v_q(v)$ powers of every prime $q\mid n$ because it inverts
the Fourier transform over all of $G$. The theorem of this section inverts over the part of a
quotient that is prime to $n$ and loses nothing; the price is that the translation by which $t$
acts may depend on the character of the other part. The starting point is Tan's generalized
multiplier theorem for group rings with cyclotomic coefficients~\cite[Theorem~3.4]{tan} and its
use on the component of one character~\cite[Corollary~3.6 and the proof of Theorem~4.10]{tan};
see also~\cite{Tan2026CW}. Those results treat one component at a time; the statements below on
the translations of different components are compared with them in the line after
Theorem~\ref{thm:R}.

\subsection{Setting}
Let $Q=G/U$ be a quotient of order $u$, $h=|U|$, with image $X$. Split $Q=Q_r\times Q_u$, where
$Q_r$ is the product of the Sylow $p$-subgroups of $Q$ for the primes $p\mid n$ and $Q_u$ the
product of the others; so $\gcd(|Q_u|,n)=1$. Let $e=\exp Q$, $e_r=\exp Q_r$, and for a prime $q$
let $e_q$ be the $q$-free part of $e$. A prime $q\mid n$ is \emph{light} if $q^{2}\nmid n$ and
\emph{heavy} otherwise. Let $T(Q)$ be the set of units $t$ modulo $e$ with $t\equiv1\pmod{e_r}$
such that every prime $q\mid n$ is self-conjugate modulo $e$ or $t$ is a power of $q$ modulo
$e_q$. $T(Q)$ is a group. It acts on $Q$ by $(a,g)\mapsto(a,g^{t})$ for $a\in Q_r$, $g\in Q_u$; for
$Y\in R[Q_u]$, $R$ a ring, $Y^{(t)}=\sum Y(g)g^{t}$. For a character $\psi$ of $Q_r$ the
\emph{$\psi$-component} of $X$ is
\[\textstyle X_\psi=\sum_{g\in Q_u}\Bigl(\sum_{a\in Q_r}\psi(a)x_{ag}\Bigr)g\ \in R[Q_u],\qquad
R=\Z[\zeta_{e_r}],\]
so that $\chi_u(X_\psi)=(\psi\chi_u)(X)$ for every character $\chi_u$ of $Q_u$. The principal
component $X_1=\conj X$ is the image of $D$ in $\Z[Q_u]$, and $\conj X\conj X^{*}=n+\lambda
h|Q_r|\,Q_u$. For $Y\in R[Q_u]$ let $Y^{\dagger}$ be $Y$ with coefficients conjugated and group
elements inverted, so that $\chi_u(Y^{\dagger})=\conj{\chi_u(Y)}$. The map $X\mapsto(X_\psi)_\psi$
is injective and commutes with the action of $t$ and with translations by $Q_u$.

\subsection{The theorem}

\begin{lemma}[components]\label{lem:comp}
Let $t\in T(Q)$ and $\psi$ a character of $Q_r$. There is a unique $g_\psi\in Q_u$ with
$X_\psi^{(t)}=g_\psi X_\psi$. Moreover $g_\psi\in\{x^{1-t}:x\in Q_u\}$, and $g_\psi$ depends only
on the kernel of $\psi$.
\end{lemma}

\begin{proof}
Let $K=\Q(\zeta_e)$. Since $t\equiv1\pmod{e_r}$, $\sigma_t$ fixes $R$ and $\psi$, and
$\chi_u(X_\psi^{(t)})=(\psi\chi_u^{t})(X)=\sigma_t((\psi\chi_u)(X))$. For a non-principal
character $\chi$ of $Q$ put $y=\chi(X)$; by Lemma~\ref{lem:val}, for every prime $q\mid n$ and every
prime $\fQ$ of $K$ above $q$, $v_{\fQ}(\sigma_t(y)\conj y)=v_{\fQ}(n)$. So $\sigma_t(y)\conj y\in
n\cO_K$, and it has absolute value $n$ in every complex embedding, because
$|\sigma_t(y)|^{2}=\sigma_t(y\conj y)=n$.

\emph{$\psi$ non-principal.} Put $F=X_\psi^{(t)}X_\psi^{\dagger}\in R[Q_u]$. For every $\chi_u$,
$\psi\chi_u$ is non-principal and $\chi_u(F)=\sigma_t(y)\conj y$ with $y=(\psi\chi_u)(X)$. By
Lemma~\ref{lem:inv} ($A=Q_u$, $M=n$), $F=nE$ with $E\in R[Q_u]$, and $|\chi_u(E)|=1$ for all
$\chi_u$, in every embedding of $R$. Hence $EE^{\dagger}=1$, so $\sum_g|E(g)|^{2}=1$, and the same
for every Galois conjugate of $E$. Summing over the $\varphi(e_r)$ conjugates,
$\sum_g\Tr(|E(g)|^{2})=\varphi(e_r)$. For non-zero $\alpha\in R$ the inequality of the arithmetic
and geometric means gives $\Tr(|\alpha|^{2})\ge\varphi(e_r)\,|\mathrm N(\alpha)|^{2/\varphi(e_r)}\ge
\varphi(e_r)$, with equality only if all conjugates of $\alpha$ have absolute value $1$, that is,
$\alpha$ is a root of unity. So $E=\eta g$ for one $g\in Q_u$ and a root of unity $\eta$.
Multiplying $X_\psi^{(t)}X_\psi^{\dagger}=n\eta g$ by $X_\psi$ and using $X_\psi
X_\psi^{\dagger}=n$ (all its character values are $n$) gives $X_\psi^{(t)}=\eta gX_\psi$. The
principal character of $Q_u$ gives $\psi(X)=\eta\psi(X)$ and $\psi(X)\ne0$, so $\eta=1$.

\emph{$\psi$ principal.} Put $F=\conj X^{(t)}\conj X^{*}-\lambda h|Q_r|Q_u\in\Z[Q_u]$. Its
non-principal character values are again of the form $\sigma_t(y)\conj y$, and the principal one
is $s^{2}-\lambda v=n$. So $F=nE$ with $E\in\Z[Q_u]$, $EE^{*}=1$, hence $E=\pm g$, and $|E|=1$
gives $E=g$. For non-principal $\chi_u$ this says $\chi_u(\conj X^{(t)})\conj{\chi_u(\conj
X)}=n\chi_u(g)$, and $|\chi_u(\conj X)|^{2}=n$, so $\chi_u(\conj X^{(t)})=\chi_u(g\conj X)$; the
principal character gives $s$ on both sides. Hence $\conj X^{(t)}=g\conj X$.

\emph{Uniqueness.} If $gX_\psi=g'X_\psi$ then $\chi_u(g)=\chi_u(g')$ whenever
$\chi_u(X_\psi)\ne0$, which holds for every $\chi_u$ except possibly the principal one, where
both sides are $1$.

\emph{Location.} If $\chi_u^{t}=\chi_u$ then $\chi_u(X_\psi^{(t)})=\chi_u(X_\psi)$, so
$\chi_u(g_\psi)=1$. The characters with $\chi_u^{t}=\chi_u$ are those trivial on
$\{x^{1-t}\}$, so $g_\psi$ lies in it.

\emph{Kernel.} An automorphism $\tau$ of $\Q(\zeta_{e_r})$ applied to the coefficients maps
$X_\psi$ to $X_{\tau\psi}$ and commutes with the action of $t$; so $g_{\tau\psi}=g_\psi$ by
uniqueness. Two characters of $Q_r$ with the same kernel are conjugate in this way.
\end{proof}

\begin{theorem}[multipliers on the part prime to $n$]\label{thm:R}
Let $D$ be a signed $(v,k,\lambda)$ difference set in $G$, $Q=Q_r\times Q_u$ a quotient of $G$ with
image $X$, $t\in T(Q)$, and $g_\psi$ as in Lemma~\ref{lem:comp}.
\begin{enumerate}
\item[(a)] \emph{Components.} $X_\psi^{(t)}=g_\psi X_\psi$ for every character $\psi$ of $Q_r$.
\item[(b)] \emph{Light primes.} If $\psi=\psi'\psi_q$, where the order of $\psi_q$ is a power of a
light prime $q$ and the order of $\psi'$ is prime to $q$, then $g_\psi=g_{\psi'}$. In particular,
if every prime dividing $|Q_r|$ is light, then $X^{(t)}=g_1X$: $t$ is a multiplier of $X$, and
for $Q=G$ a multiplier of $D$.
\item[(c)] \emph{One heavy prime.} If exactly one heavy prime $q$ divides $|Q_r|$, then either
$g_\psi=g_1$ for all $\psi$ and $X^{(t)}=g_1X$, or there is $b\ne1$ in $\{x^{1-t}:x\in Q_u\}$ with
$\conj X\equiv b\conj X\pmod q$.
\item[(d)] \emph{Exponent $q$.} In (c), suppose that the Sylow $q$-subgroup of $Q_r$ has exponent
$q$ and that the $g_\psi$ are not all equal. Then there is a character $\psi$ of $Q_r$ of order $q$
with $b=g_\psi g_1^{-1}\ne1$, $\conj X\equiv b\conj X\pmod q$, $X_\psi^{(t)}=g_\psi X_\psi$,
$X_\psi X_\psi^{\dagger}=n$ and $X_\psi\equiv\conj X$ modulo $1-\zeta_q$. For $q=2$,
$\Delta=X_\psi$ is an integer vector on $Q_u$ with
\[\textstyle\sum_g\Delta(g)^{2}=n,\qquad\sum_g\Delta(g)=\pm\sqrt n,\qquad
\Delta\equiv b\Delta\pmod 2,\qquad\Delta^{(t)}=g_\psi\Delta ,\]
and $(\conj X(g)\pm\Delta(g))/2$ are the sums of $D$ over the two halves of the fibre of $g$, each
of size $h'=v/(2|Q_u|)$; so both lie in $[-\min(h',|N|),\min(h',|P|)]$; in particular, for
$q=2$, $n$ is a square.
\end{enumerate}
\end{theorem}
\lit{(a): For non-principal $\psi$ with all prime ideals above $n$ fixed, the multiplier up to phase
already follows from Arasu and Ma~\cite[Lemma~1]{ArasuMa1998}, in the form of Leung and
Schmidt~\cite[Result~2.5]{LeungSchmidt2005}. Pass to $Q$ modulo $\ker\psi$ and evaluate the cyclic factor at
its faithful character. The subgroup sums vanish. Since $t$ fixes $Q_r$ here, augmentation of the component
removes the phase. This case is also a special case of Tan~\cite[Theorem~3.4]{tan},
which gives the component multiplier up to a sign and a root of unity; augmentation removes them
here. Tan~\cite[Corollary~3.6]{tan} already removes them, and replaces the element by a translate
fixed by the multiplier, for an abelian $p$-group $V$ with $p$ an odd prime, coefficients in
$\Z[\zeta_u]$ with $p\nmid u$, a square norm $k^{2}$ with $p\nmid k$, and $t\equiv1\pmod u$; the
proof of~\cite[Theorem~4.10]{tan} applies this, for $\lambda=0$ and $G=U\times V$ with $V$ the
Sylow $p$-subgroup, to the component of a character of $U$. Tan treats one component at a time and
does not compare the translations of different components.
Tan~\cite[Lemma~5.1 and Theorem~5.2]{Tan2026CW} carries this case
out, with the removal of the root of unity, for $\lambda=0$, $G=C_{4m}$ with $m$ odd, $n=64$ and the faithful
character of $C_4$; the signed principal component and the
self-conjugate relaxation extend that mechanism; for $Q_r=1$ and units that are powers of every
prime of $n$ it is Gordon~\cite[Theorem~5.1]{gordon} applied to $X$; for $Q_r=1$ with the
self-conjugate relaxation it is claim C25 and Theorem z31 of solverz~\cite{solverz}. (b): In the case $Q=G=C_p\times H$, $m=|H|$, $n=pu$, $\gcd(p,m)=\gcd(u,pm)=1$, the Lean theorem
\texttt{prime\_\allowbreak fibre\_\allowbreak multiplier} of~\cite{fourndrxxs} applies for $t$ equal to $1$ modulo $p$, a
power of $p$ modulo $m$ and a power of each prime dividing $u$ modulo $pm$ (read at the commit of 28 November
2026); the general statement generalizes it. (c), (d): the square norm for even $v$ is found in He and Wu~\cite[Theorem~4.2]{hewu};
the binary constraints of (d) are, for $\lambda=0$ and a kernel $C_4$ in a cyclic group,
Tan~\cite[Lemma~3.2]{Tan2026CW}, and in general the twisted-contraction facts of solverz's claims C42 and C45;
they need no multiplier. The identity $\Delta^{(t)}=g_\psi\Delta$ is part (a) for a character of order $2$;
for $\lambda=0$, $G$ cyclic and $t$ a power of every prime of $n$ it is McFarland's theorem applied to the
integer element $\Delta$, as in the proof of~\cite[Theorem~4.3]{Tan2026CW}. The period is not found in the sources
checked; for a period in a related setting, with the opposite action of $t$ on the two factors, see
Patton~\cite{Patton2026} and question~4 of Section~\ref{sec:status}.

\emph{Torsion multipliers.} For an ordinary difference set $D$ in $G$ and a prime $p\mid n$, $p\nmid v$,
Feng, Kang, K\"olsch, Schmidt and Xiang~\cite[Lemma~6.1 and Section~7]{FKSX2026} write
$D^{(p)}=\mathcal UD$ with a unique unit $\mathcal U$ of $\Q[G]$ and call $p$ a \emph{torsion multiplier}
if $\mathcal U$ has finite order (version~2, 11 December 2026; the notion is not in version~1 of
6 December, by Feng, Kang, Schmidt and Xiang). Their Theorem~6.2 proves finite order for the distinguished
counterexample prime in each of the five families, where $\mathcal U\notin G$, and they
conjecture it for every such $p$. Part (a) has this form for the image $X$: with
$e_\psi=|Q_r|^{-1}\sum_{a}\psi(a^{-1})a$, it says $X^{(t)}=\mathcal UX$ for
$\mathcal U=\sum_\psi e_\psi g_\psi$, which lies in $\Q[Q]$ because $g_\psi$ depends only on
$\ker\psi$ (Lemma~\ref{lem:comp}), and which has finite order because the $g_\psi$ do. The
hypotheses differ, and neither statement contains the other. Part (a) allows signed sets, quotient
images and units $t$ that need not be prime, but it asks that $t$ be $1$ on $Q_r$ and satisfy the condition
of $T(Q)$ at every prime of $n$; the finite order is then a conclusion, and the components of
$\mathcal U$ are group elements. In~\cite{FKSX2026} $p$ acts on all of $G$ and may move the part at
the primes of $n$, and the finite order is proved for the distinguished prime of each family and conjectured in general.
Their Theorem~7.4, that a torsion multiplier acts on a quotient of order prime to $n$ as a
translation, takes the finite order as its hypothesis; the case $Q_r=1$ of (a) has the same conclusion
under the condition of $T(Q)$. The drafts of this paper date from 25 to 27 November 2026 and its version
1.0 from 4 December 2026; no priority is claimed.}

\begin{proof}
(a) is Lemma~\ref{lem:comp}.

(b) Let $\fQ$ be a prime of $K=\Q(\zeta_e)$ above $q$. The values of $\psi_q$ are roots of unity
of $q$-power order, which are $1$ modulo $\fQ$; so $X_\psi\equiv X_{\psi'}$ modulo $\fQ$,
coefficient by coefficient. With (a) for $\psi$ and $\psi'$,
\[g_\psi X_{\psi'}\equiv g_\psi X_\psi=X_\psi^{(t)}\equiv X_{\psi'}^{(t)}=g_{\psi'}X_{\psi'}
\pmod{\fQ}.\]
Suppose $b=g_\psi g_{\psi'}^{-1}\ne1$ and choose a character $\chi_u$ of $Q_u$ with
$\chi_u(b)\ne1$. Applying $\chi_u$ gives $(\chi_u(b)-1)\,y\in\fQ$ for $y=(\psi'\chi_u)(X)$. The
root of unity $\chi_u(b)$ has order prime to $q$, and such roots are distinct modulo $\fQ$, so
$y\in\fQ$, for every prime $\fQ$ above $q$. Now $y$ lies in the cyclotomic field of the order of
$\psi'\chi_u$, which is prime to $q$; there $q$ is unramified, so $y\in q\cO$, and likewise $\conj
y\in q\cO$. Then $q^{2}$ divides $y\conj y=n$ (the character $\psi'\chi_u$ is non-principal because
$\chi_u$ is), against $q^{2}\nmid n$. If every prime dividing $|Q_r|$ is light, removing the
primary parts of $\psi$ one prime at a time gives $g_\psi=g_1$ for every $\psi$. Then $X^{(t)}$
and $g_1X$ have the same components, so they are equal.

(c) By (b), $g_\psi=g_{\psi_q}$, where $\psi_q$ is the $q$-part of $\psi$. If the $g_\psi$ are not
all equal there is $\psi$ of $q$-power order with $g_\psi\ne g_1$. As in (b), $X_\psi\equiv\conj
X$ modulo a prime $\fQ$ above $q$, and $g_\psi\conj X\equiv X_\psi^{(t)}\equiv\conj X^{(t)}=g_1\conj
X$ modulo $\fQ$. Both sides have integer coefficients, and integers congruent modulo $\fQ$ are
congruent modulo $q$. So $b\conj X\equiv\conj X\pmod q$ with $b=g_\psi g_1^{-1}\ne1$, and $b$ lies
in the subgroup $\{x^{1-t}\}$ with $g_\psi$ and $g_1$.

(d) A character of $q$-power order now has order $q$, so $\psi$ in (c) has order $q$; its values
are congruent to $1$ modulo $1-\zeta_q$, which gives $X_\psi\equiv\conj X$. $X_\psi
X_\psi^{\dagger}=n$ was shown in the proof of Lemma~\ref{lem:comp}. For $q=2$, $\psi$ has values
$\pm1$ and lifts to a character of $G$ of order $2$ whose kernel meets each fibre of $G\to Q_u$ in
half of it; $\Delta(g)$ is the sum of $D$ over that half minus the sum over the other half, and
$\conj X(g)$ is the sum over both. Lemma~\ref{lem:coset}(ii) bounds each half. $\sum_g\Delta(g)$ is
the value of that character of $G$ on $D$, an integer of square $n$, and $\sum_g\Delta(g)^{2}$ is
the coefficient of the identity in $\Delta\Delta^{*}=n$. Finally
$\Delta\equiv\conj X\equiv b\conj X\equiv b\Delta$ modulo $2$.
\end{proof}

\begin{remark}\label{rem:Rr}
(i) For ordinary difference sets (b) is empty: $q\mid v$ and $q\mid n$ force $q\mid k$,
$q\mid\lambda$ and $q^{2}\mid n$, so no ramified prime is light. No signed difference set known to
the project has a light ramified prime together with a non-trivial $T(Q)$ on a quotient that keeps
that prime, so (b) has no positive example and its proof is its only support.
(ii) The alternative in (c) occurs: for the signed $(126,94,30)$ difference set in $C_{126}$
of~\cite{dataset}, on $Q=C_2\times C_9$ and $t=11$, the principal component and the sign component
have different translations (checked by \texttt{numbers.py}). For $(126,94,30)$ on $C_{126}$, dataset 1.15
lists this project (25 November 2026), then solverz (30 November to 4 December).
\end{remark}

\begin{example}\label{ex:ten}
On $C_2\times C_5$ let $D$ be $1$ at $(0,0),(1,0),(0,1)$ and $-1$ at $(1,1)$, a signed $(10,4,0)$
difference set. Take $Q=G$, $Q_r=C_2$, $t=7$ (so $t\equiv1\pmod2$, $t\equiv2\pmod5$). The principal
component and the sign component $\Delta$ have different translations; $\Delta$ has square sum $4$,
sum $\pm2$, and is $0$ modulo $2$, so the period of (d) holds trivially, while neither component is
periodic modulo $4$. The half-fibre size is $h'=1$ and $\Delta$ attains the box bound $2$. Allowing
$q^{2}\mid n$ in (b) would therefore be false.
\end{example}

\begin{proposition}[integral faithful projection]\label{prop:integral}
Let $Q=C_d\times Q_u$ be a quotient of $G$ with $C_d$ a cyclic quotient of $Q_r$, $d>1$, and let
$X$ be the image of $D$ on $Q$ and $t\in T(Q)$. For a prime $p\mid d$ let $H_p$ be the subgroup of
order $p$ of $C_d$; put $M=\rad(d)$, $\Pi=\prod_{p\mid d}(p-H_p)$, $Y=\Pi X$ and $L=MX-Y$. Then
$YY^{*}=nM\Pi$, the sum of the squares of the coefficients of $Y$ and of its image on $C_d$ both
equal $nM\varphi(M)$, and $Y^{(t)}=g_dY$, where $g_d$ is the translation of the faithful
characters of $C_d$. If every character of $C_d$ of order a proper divisor of $d$ has translation
$g_1$, and $b=g_dg_1^{-1}\ne1$, then $Y\equiv bY$ and $L\equiv bL$ modulo $M$, and for every
$p\mid d$, $b$ is a period modulo $p$ of $\prod_{\ell\mid d,\,\ell\ne p}(\ell-H_\ell)X_{d/p}$,
where $X_{d/p}$ is the image of $D$ on $C_{d/p}\times Q_u$.
\end{proposition}
\lit{The projector and its norm are consequences of character orthogonality (Arasu and
Hollon~\cite[Theorem~3.11]{arasuhollon}, Gordon and Schmidt~\cite[Result~2.4]{gordonschmidt});
for $d=4$, $\lambda=0$ and $G$ cyclic the norm and $Y^{(t)}=g_dY$ are, in character form,
Tan~\cite[Theorem~5.2]{Tan2026CW}. For a cyclic example that uses a faithful character and
rational idempotents, see Tan~\cite[Section~4.3, Theorems~4.22 and~4.23]{tan}; no period on a
parent image occurs there. The common period modulo $\rad(d)$ and on the parent images are not found in
the sources checked.}

\begin{proof}
For a character $\chi$ of $Q$, $\chi(p-H_p)$ is $p$ if $\chi$ is non-trivial on $H_p$ and $0$
otherwise; so $\chi(\Pi)=M$ if $\chi$ is faithful on $C_d$ and $0$ otherwise, $\Pi=\Pi^{*}$,
$\Pi^{2}=M\Pi$ and $\Pi Q=0$. Hence $YY^{*}=\Pi^{2}(n+\lambda hQ)=nM\Pi$, and $Y$ lives on the
faithful characters, which all have translation $g_d$ by Lemma~\ref{lem:comp}; so
$Y^{(t)}=g_dY$. The coefficient of $1$ in $\Pi$ is $\prod_{p\mid d}(p-1)=\varphi(M)$ (the $H_p$
for distinct $p$ meet trivially), which gives the first square sum; projecting $YY^{*}=nM\Pi$ to
$C_d$ gives the second. Under the hypothesis on proper divisors, $L=(M-\Pi)X$ lives on characters
with translation $g_1$, so $L^{(t)}=g_1L$. Now $Y+L=MX\equiv0$ and
$(Y+L)^{(t)}=g_dY+g_1L\equiv0$ modulo $M$; translating the first by $g_1$ and subtracting gives
$g_dY\equiv g_1Y$, so $Y\equiv bY$, and $L\equiv-Y$ gives $L\equiv bL$. Finally $Y\equiv-H_p\prod_{\ell\ne
p}(\ell-H_\ell)X$ modulo $p$, and $H_pX$ is the inflation of $X_{d/p}$ to $Q$; a period of $Y$ in
$Q_u$ is a period of the inflated element and hence of the element on $C_{d/p}\times Q_u$.
\end{proof}

By Theorem~\ref{thm:R}(b) a least order $d$ with a different translation has only heavy prime
factors. For $d=q^{a}$ the parent period implies that of Theorem~\ref{thm:R}(c), and for $d=2$ the
columns of $Y$ are $(\Delta,-\Delta)$, which recovers the moments of Theorem~\ref{thm:R}(d).

\begin{proposition}[light ramification]\label{prop:moving}
Let $Q$ be a quotient of $G$ and let $t\in(\Z/\exp Q)^{\times}$ be a unit. Suppose that every
prime $q\mid n$ is good for $t$ modulo $\exp Q$ (that is, $t$ is a power of $q$ modulo the
$q$-free part of $\exp Q$ or $q$ is self-conjugate modulo $\exp Q$) and that every prime
$p\mid\gcd(n,|Q|)$ is light. Then every such $p$ is odd and the Sylow $p$-subgroup of $Q$ has
order $p$, and $X^{(t)}$ is a translate of $X$ if and only if, for every such $p$, $t$ is a square
in the unit group $(\Z/p)^{\times}$. No condition $t\equiv1$ on the Sylow $p$-subgroups is
required. (The unit hypothesis is needed: on $C_3$, $D=-[0]+[1]+[2]$ has $n=4$, $2$ is
self-conjugate modulo $3$, no prime of $n$ divides $|Q|$, and for the non-unit $t=0$ the image
$X^{(0)}=[0]$ is not a translate of $X$.)
\end{proposition}
\lit{At $Q=G$ the first sentence ($p$ odd, $v_p(v)=1$) is in the Lean development~\cite{fourndrxxs}
(\texttt{valuation\_\allowbreak one\_\allowbreak coprime}, \texttt{common\_\allowbreak prime\_\allowbreak bounds}), and the ``if'' direction for
$t\equiv1\pmod p$, under the single common prime and power conditions stated after Theorem~\ref{thm:R}, is its
\texttt{prime\_\allowbreak fibre\_\allowbreak multiplier}. For oddness use \texttt{common\_\allowbreak prime\_\allowbreak bounds} when $n/p\ge2$ and the
prime-norm case when $n=p$. When $n$ is odd and self-conjugate modulo $\exp Q$, Leung and
Schmidt~\cite[Proposition~2.11]{leungschmidt16} give every character value as a root of unity times an
integer times a product of quadratic Gauss sums, on which $\sigma_t$ acts by Legendre symbols; the
square-class equivalence in that case should be compared with their result. Outside that case the
square-class equivalence and the
``only if'' direction are not found in the sources checked; the coprime antecedents
(Gordon~\cite[Theorem~5.1]{gordon}, Leung, Ma and Schmidt~\cite[Theorem~1.4]{lms},
Tan~\cite[Theorem~3.4]{tan}) do not give them.}

\begin{proof}
Let $p\mid\gcd(n,|Q|)$, $p\,\|\,n$. From $s^{2}=n+\lambda v$ and $p\mid v$ we get $p\mid s$, so
$v_p(s^{2})\ge2$ and $v_p(\lambda v)=1$: hence $v_p(v)=1$, $p\nmid\lambda$, and the Sylow
$p$-subgroup of $Q$ has order $p$ and $p\nmid h$. If $p=2$, $v$ is even and a character of order
$2$ has an integer value of square $n$, so $n$ is a square, against $2\,\|\,n$; so $p$ is odd. The
proof of Lemma~\ref{lem:div}(M) applies to the integer element $X$ of $\Z[Q]$ with
$XX^{*}=n+\lambda hQ$ in place of $D$ (it uses neither the ternary coefficients nor anything but
this equation, with $\lambda h$ for $\lambda$); with $\ell=p$ and $p\nmid\lambda h$ it shows that $p$
divides every coefficient of $F_Q=X^{(t)}X^{*}-\lambda hQ$ if and only if $t^{(p-1)/2}\equiv1\pmod
p$. For a prime $q\mid n$ with $q\nmid|Q|$, Lemma~\ref{lem:val} and Lemma~\ref{lem:inv} over $Q$
give $q^{v_q(n)}\mid F_Q$. So $n\mid F_Q$ if and only if $t$ is a square modulo every $p$. As in
Lemma~\ref{lem:F}, $F_QF_Q^{*}=n^{2}$, $|F_Q|=n$ and $XF_Q=nX^{(t)}$ (the computation uses only
$XX^{*}=n+\lambda hQ$ and $s^{2}=n+\lambda h|Q|$). If $n\mid F_Q$ then $E=F_Q/n$ has $EE^{*}=1$ and
$|E|=1$, so $E=g$ and $X^{(t)}=gX$. Conversely $X^{(t)}=gX$ gives $F_Q=ng$, divisible by every
$p$.
\end{proof}

\subsection{The criterion}

Translating $D$ translates $X$. If $X^{(t)}=g_1X$, write $g_1=c^{1-t}$; then $cX$ is fixed by $t$.
So Theorem~\ref{thm:R} gives conditions that a parameter set must meet on every quotient.

\begin{corollary}\label{cor:Rcrit}
Let $Q=Q_r\times Q_u$ be a quotient of $G$ such that at most one heavy prime divides $|Q_r|$, and
$t\in T(Q)$. If a signed $(v,k,\lambda)$ difference set exists in $G$, with $s\ge0$, then (A)
holds, or a heavy prime $q$ divides $|Q_r|$ and (B) holds; and if in the second case $q=2$ and the
Sylow $2$-subgroup of $Q_r$ has exponent $2$, then (B) and (C) hold.
\begin{enumerate}
\item[(A)] \emph{Aligned.} There are integers $z_{a,O}$, for $a\in Q_r$ and $O$ an orbit of
$\langle t\rangle$ on $Q_u$, with $-\min(h,|N|)\le z_{a,O}\le\min(h,|P|)$,
\[\textstyle\sum_O|O|\sum_az_{a,O}=s,\qquad\sum_O|O|\sum_az_{a,O}^{2}=n+\lambda h,\qquad
\sum_O|O|\bigl(\sum_az_{a,O}\bigr)^{2}=n+\lambda h|Q_r|,\]
$\sum_O|O|\sum_a\max(0,-z_{a,O})\le|N|$, at most $v-k$ of the $|Q|$ values not congruent to $h$
modulo $2$, and $|Q|\,z_{a,O}\equiv s\pmod{p^{b}}$ for every prime $p\nmid|Q|$ that is
self-conjugate modulo $e$ with $p^{2b}\mid n$.
\item[(B)] \emph{Periodic.} There are integers $z_O$ on the orbits of $\langle t\rangle$ on $Q_u$
meeting the conditions of (A) for the quotient $Q_u$ of $G$ (with kernel of order $v/|Q_u|$ and
$Q_r=1$), and a subgroup $B_0$ of prime order of $\{x^{1-t}:x\in Q_u\}$ such that $z_O\equiv
z_{O'}\pmod q$ whenever $O$ and $O'$ are in one class of the equivalence relation generated by
``$O$ and $O'$ meet a common coset of $B_0$''.
\item[(C)] \emph{Difference.} $n$ is a square, and with the same $B_0$ there are integers $\delta_O$
on the orbits of $\langle t\rangle$ on $Q_u$ with $|\delta_O|\le\min(h',|N|)+\min(h',|P|)$,
$h'=v/(2|Q_u|)$, $\sum_O|O|\delta_O^{2}=n$, $\sum_O|O|\delta_O=\sqrt n$, and
$\delta_O\equiv\delta_{O'}\pmod2$ whenever $O$ and $O'$ are in one class of that relation.
\end{enumerate}
Since $t$ is a unit modulo $\exp Q$, the map $x\mapsto x^{t}$ is an automorphism of $Q_u$ that
sends every subgroup into itself, $B_0$ included; so the classes are exactly the preimages of the
orbits of $\langle t\rangle$ on $Q_u/B_0$.
\end{corollary}
\noindent In (B) the conditions of (A) are those for the quotient $Q_u$, so $\exp Q_u$ takes the place of
$e$ in the residue condition, and $t$ enters only through its orbits on $Q_u$.
\lit{The case $Q_r=1$ of (A) generalizes Arasu, Gordon and Zhang~\cite[Lemma~2.5 and its
applications]{agz}, where the input is a folded cyclic weighing word, and has a concurrent form in
Theorems z28 and z31 of solverz~\cite{solverz} (full autocorrelation and residues, without the
negative-mass bound). (A) with $Q_r\ne1$, (B) and the congruence of (C) are not found in the sources
checked. The remaining conditions of (C) (integers constant on the orbits, with the box, the sum and the
square sum) are conditions on the sign component alone and are used for $\lambda=0$, $G=C_{140}$ by
Tan~\cite[Lemma~3.2, Proposition~4.1 and Theorem~4.3]{Tan2026CW}; the analogous conditions for the faithful
character of $Q_r=C_4$, which this corollary does not state, are~\cite[Theorem~5.2]{Tan2026CW}.}

\begin{proof}
If all $g_\psi$ are equal, $X^{(t)}=g_1X$ and a translate of $X$ is constant on the sets
$\{a\}\times O$; let $z_{a,O}$ be its values. The box, the negative mass and the parity count are
Lemma~\ref{lem:coset}; the three equations are the principal character and Lemma~\ref{lem:image}
for $Q$ and for $Q_u$. For the residue: every non-principal character value of $X$ is divisible by
$p^{b}$ (Corollary~\ref{cor:turyn}), so all character values of $|Q|X-sQ$ are, and
Lemma~\ref{lem:inv} gives $|Q|x_c\equiv s$. This is (A).

Otherwise Theorem~\ref{thm:R}(c) applies. $\conj X^{(t)}=g_1\conj X$ always, so a translate $Y$ of
$\conj X$ is fixed by $t$, is the image of a translate of $D$ on $Q_u$, and satisfies $Y\equiv
bY\pmod q$. Applying $t$ repeatedly, $Y\equiv b^{t^{i}}Y$; the $b^{t^{i}}$ generate a non-trivial
subgroup of $\{x^{1-t}\}$, which contains a subgroup $B_0$ of prime order, and the residue of $Y$
modulo $q$ is constant on the cosets of $B_0$. It is also constant on the orbits, so it is constant
on the classes. This is (B). In the situation of (d), $\Delta^{(t)}=g_\psi\Delta$, so a translate
of $\Delta$ is constant on orbits, its residue modulo $2$ is that of $\conj X$ up to translation
and so has the same periods, and replacing $\Delta$ by $-\Delta$ makes its sum $\sqrt n$. This is
(C). If $B_0^{t}=B_0$, two orbits meet a common coset of $B_0$ exactly when they lie over the same
orbit of $Q_u/B_0$; for cyclic $Q_u$ every subgroup is invariant.
\end{proof}

For fixed $t$ and $B_0$, each of (A), (B), (C) is a finite system of weighted integer equations,
bounds and congruences on boxed unknowns, so a complete finite search, for instance a dynamic
program over the orbits, decides it; and there are finitely many $t$ and $B_0$. The functions
\texttt{coprime-part-multipliers} and \texttt{local-orbit-moments} of~\cite{dataset} are related
to these conditions but are not the same test: Section~\ref{sec:table} says what they add
(centring and orbit-allocation conditions) and how the program's dispatch order and search budgets
decide which of their successes are recorded.

\begin{example}[a light prime]\label{ex:203}
$\SDS(203,131,19)$ on $C_7\times C_{29}$: $n=112=2^{4}\cdot7$, $s=63$, $|P|=97$, $|N|=34$. The
prime $7$ is light and divides $v$. Let $t=36$, so $t\equiv1\pmod7$ and $t\equiv7\pmod{29}$. Then
$t\equiv2^{12}$ modulo $203$, and $7$ is a power of itself modulo $29$; so $t\in T(G)$, and by
Theorem~\ref{thm:R}(b) $t$ is a multiplier of $D$. It has order $7$ on $C_{29}$, so it fixes the
seven points of $C_7\times1$ and has $28$ orbits of size $7$. By Corollary~\ref{cor:orbits}, $|P|$
and $|N|$ are sums of orbit sizes; $97\equiv34\equiv6\pmod 7$ would need twelve fixed points. No
such set exists.
\end{example}

\begin{example}\label{ex:33}
The same argument applies to $(33,16,4)$ on $C_3\times C_{11}$: $n=12$, $s=12$, $|P|=14$,
$|N|=2$. The unit $t=25$ is $1$ modulo $3$ and $3$ modulo $11$, a power of $3$; and $2$ is
self-conjugate modulo $33$ since $2^{5}\equiv-1$. So $t\in T(G)$, $3$ is light, and $t$ is a
multiplier. It fixes three points and has six orbits of size $5$, and $14\equiv4$, $2\equiv2$
modulo $5$ would need six fixed points.
\end{example}

\begin{example}[a heavy prime]\label{ex:494}
$\SDS(494,382,126)$ on $C_2\times C_{13}\times C_{19}$: $n=256$, $s=250$, $|P|=316$, $|N|=66$. Take
$Q=G$, $Q_r=C_2$, and $t=249$, so $t\equiv1\pmod2$ and $t\equiv2\pmod{247}$. On $C_{247}$ its
orbits are $\{1\}$, one of size $12$, one of size $18$ and six of size $36$. \emph{Aligned:} $D$
would, after translation, be constant on the sets $\{a\}\times O$; the two points of $C_2\times1$ are fixed and all
other orbit sizes are multiples of $6$, but $316\equiv4\pmod6$. \emph{Otherwise}
Theorem~\ref{thm:R}(d) gives $\Delta$ on $C_{247}$, constant on orbits after a translation, with
entries in $[-2,2]$ ($h'=1$), $\sum\Delta^{2}=256$ and $\sum\Delta=\pm16$. Let $\delta_0,\alpha,\beta$
be its values on the orbits of sizes $1,12,18$: $\delta_0^{2}+12\alpha^{2}+18\beta^{2}\equiv4\pmod{36}$.
So $\delta_0$ is even. If $\delta_0=0$ then $12\alpha^{2}+18\beta^{2}\equiv4$, impossible since
$12\alpha^{2}\in\{0,12\}$ and $18\beta^{2}\in\{0,18\}$ modulo $36$. If $\delta_0=\pm2$ then
$12\alpha^{2}+18\beta^{2}\equiv0$, so $\alpha=0$ and $\beta\in\{0,\pm2\}$, and
$\sum\Delta\equiv\pm2\pmod{36}$, not $\pm16$. No such set exists.
\end{example}

\section{Prime norm}\label{sec:prime}

The quadratic-character example is Gordon's~\cite[Proposition~2.2]{gordon}. He and
Wu~\cite[Theorem~4.2]{hewu} supply the obstruction for even $v$, the Gauss-sum fact used below for
$v=q$ is a case of Leung and Schmidt~\cite[Proposition~2.11]{leungschmidt16}, and the parameter
conclusion also appears in the public Lean source~\cite{fourndrxxs}.

\begin{theorem}\label{thm:prime}
Let $D$ be a signed $(v,k,\lambda)$ difference set in $G$ with $n=q$ a prime dividing $v$. Then $q$
is odd, $G=C_q$, and $D$ is a translate of $\pm L_q$, where $L_q(i)$ is the Legendre symbol
$(i\mid q)$ (and $L_q(0)=0$). Conversely $L_q$ is a signed $(q,q-1,-1)$ difference set.
\end{theorem}
\lit{The construction is found in Gordon~\cite[Proposition~2.2]{gordon}; He and
Wu~\cite[Theorem~4.2]{hewu} excludes even $v$. The parameters ($|G|=q$, $k=q-1$, $\lambda=-1$, $q$ odd)
are the case $s=1$ of the Lean theorem \texttt{norm\_cofactor\_through\_thirty} of~\cite{fourndrxxs}
(27 November 2026; its Lean build was not run by this project). The case $v=q$ rests on the classical fact
that an element of $\Z[\zeta_q]$ all of whose conjugates have absolute value $\sqrt q$ is a root of unity
times the quadratic Gauss sum, which also underlies the uniqueness of Paley-type sets in groups of prime
order. That fact is the case $m=n=q$ of Leung and Schmidt~\cite[Proposition~2.11]{leungschmidt16}: an
element of $\Z[\zeta_m]$ of squared absolute value $n$, with $n$ odd and self-conjugate modulo $m$, is a root
of unity times an integer times a product of quadratic Gauss sums (compare also Schmidt's theorem as quoted
in~\cite[Result~2.13]{leungschmidt16}). The reduction to $v=q$: if $q$ is self-conjugate modulo
$\exp G$, it follows from results in the cited sources. A non-principal character of order prime to $q$ would
contradict
He and Wu~\cite[Theorem~3.2]{hewu}, since $v_q(n)=1$ is odd; equivalently, by the same
Proposition~2.11 the square-free part $q$ of $n$ divides the order of every non-principal
character. So $G$ is a $q$-group, and $v_q(v)=1$ is the elementary first step of the proof below.
When $q$ is not self-conjugate modulo $\exp G$, the reduction is not found in the sources
checked.}

\begin{proof}
As in the proof of Proposition~\ref{prop:moving}, $q$ is light and ramified, so $q$ is odd,
$v_q(v)=1$ and $q\nmid\lambda$; and $v$ is odd, since for even $v$ the number $n$ would be a square.
Suppose $v>q$ and let $\ell\ne q$ be a prime dividing $v$; it is odd. Project $D$ onto a quotient
$C_q\times C_\ell$ and let $x_{ij}$ ($i$ modulo $q$, $j$ modulo $\ell$) be the image. Put
$a_i=\sum_jx_{ij}$, $z_i=\sum_jx_{ij}\zeta_\ell^{j}$ and $z=\sum_iz_i$. Then $z\conj z=q$ (a
non-principal character value). In $\cO=\Z[\zeta_\ell]$ the prime $q$ is unramified, so $(z)$ and
$(\conj z)$ are coprime squarefree ideals with product $(q)$. Let $V=\sum_iz_i[i]\in\cO[C_q]$;
applying the character $\zeta_\ell$ to the $C_\ell$ coordinate of the image equation gives
$VV^{\dagger}=q$. Let $\mathfrak p$ be a prime of $\cO$ dividing $z$. Modulo $\mathfrak p$, the
group ring of $C_q$ over the field $\cO/\mathfrak p$ of characteristic $q$ is local, and an element
is a unit exactly when its augmentation is non-zero. The augmentation of $V^{\dagger}$ is $\conj
z\notin\mathfrak p$, so $V^{\dagger}$ is a unit there and $V\equiv0\pmod{\mathfrak p}$. So every
$z_i$ is divisible by every prime of $(z)$, hence by $z$, and $W=V/z\in\cO[C_q]$ has
$WW^{\dagger}=1$. Every Galois conjugate of $W$ over $\Q$ satisfies the same equation. By the argument with the means in the proof of Lemma~\ref{lem:comp}, $W$ has a
single non-zero coefficient, a root of unity. The augmentation of $W$ is $z/z=1$, so that
coefficient is $1$ and $W=[i_0]$ for some $i_0\in C_q$. So $z_i=0$ for $i\ne i_0$. Since the minimal polynomial of $\zeta_\ell$ is $1+T+\dots+T^{\ell-1}$, a row
with $z_i=0$ is constant, so $\ell\mid a_i$ for at least $q-1$ values of $i$.

Let $y=\sum_ia_i\zeta_q^{i}$ and $g=\sum_iL_q(i)\zeta_q^{i}$. Then $y\conj y=q=g\conj g$; the
second because $L_q$ has autocorrelation $-1$ at every non-zero shift. At the unique prime above
$q$ in $\Q(\zeta_q)$, which complex conjugation fixes, $y$ and $g$ have equal valuation; away from
it both are units. So $y/g$ is an algebraic integer all of whose conjugates have absolute value
$1$, hence a root of unity $\pm\zeta_q^{j}$ (Kronecker). The polynomial
$\sum_ia_iT^{i}\mp T^{j}\sum_iL_q(i)T^{i}$, reduced modulo $T^{q}-1$, vanishes at $\zeta_q$ and has
degree less than $q$, so its coefficients are all equal: the $a_i$ are $c$ once, $c+1$ and $c-1$
each $(q-1)/2$ times, for some integer $c$. These three values are distinct modulo the odd prime
$\ell$, so at most $(q-1)/2<q-1$ of them are divisible by $\ell$. This contradiction gives $v=q$.

For $v=q$ the same Gauss sum argument applied to $D$ shows that its coefficients are $c+\epsilon
L_q(i-j)$ with $\epsilon=\pm1$; all of $c-1,c,c+1$ occur, so $c=0$ by ternarity. Conversely the
autocorrelation of $L_q$ gives $k=q-1$, $\lambda=-1$ and $n=q$.
\end{proof}

\section{Gluing cyclic images on an elementary abelian group}\label{sec:gluing}

Let $V=\F_p^{r}$, $r\ge2$, and let $D\colon V\to\Z$ be any function with sum $s$. For a non-zero
linear form $a$ on $V$ let $y_a(i)=\sum_{a\cdot x=i}D(x)$, $i\in\F_p$, the image of $D$ on the
cyclic quotient $V/\ker a$. Choose one form $a$ in each of the $(p^{r}-1)/(p-1)$ classes up to
scalars.

\begin{proposition}[inversion]\label{prop:radon}
For every $x\in V$, $p^{r-1}D(x)=\sum_ay_a(a\cdot x)-\frac{p^{r-1}-1}{p-1}\,s$.
\end{proposition}

\begin{proof}
$\sum_ay_a(a\cdot x)=\sum_{x'}D(x')\,\#\{a:a\cdot(x'-x)=0\}$. For $x'=x$ the number is
$(p^{r}-1)/(p-1)$, and for $x'\ne x$ it is $(p^{r-1}-1)/(p-1)$; the difference is $p^{r-1}$.
\end{proof}

\begin{proposition}[moment forms]\label{prop:forms}
For $j\ge1$ let $M_j(a)=\sum_{i\in\F_p}i^{j}y_a(i)\in\F_p$. Then $M_j(a)=\sum_xD(x)(a\cdot x)^{j}$,
a form of degree $j$ in the coordinates of $a$ (we mean this homogeneous polynomial of degree $j$; as a
function on $\F_p^r$ it can also have a representative of lower degree when $j\ge p$). If $p$ is odd and $D$ is a signed
$(p^{r},k,\lambda)$ difference set, then moreover, in $\F_p$,
\[sM_2(a)=M_1(a)^{2},\qquad sM_4(a)-4M_1(a)M_3(a)+3M_2(a)^{2}=0 .\]
If also $p\nmid s$, a translate of $D$ has $M_1(a)=0$ for all $a$ at once, and then
$M_2(a)=M_4(a)=0$ for all $a$.
\end{proposition}
\lit{Fibre back-projection (Proposition~\ref{prop:radon}) is found in rank two in
Ilmavirta~\cite[Section~3, after Lemma~3.4]{ilmavirta}, and in every rank in Bolker's finite Radon
transform~\cite[Theorem~1 and (10), as cited by \report{rediscoveryp3}; not checked against the
original]{bolker} and in claim C43 of solverz~\cite{solverz} (Lean
\texttt{sum\_contract\_flat}); it follows by counting hyperplanes through two points. The paired signed degree-two and degree-four relations are not
found in the sources checked.}

\begin{proof}
The first statement is the partition of $\sum_xD(x)(a\cdot x)^{j}$ by the value of $a\cdot x$. By
Lemma~\ref{lem:image}, $y_ay_a^{*}=n+p^{r-1}\lambda\,C_p$ and $p\mid p^{r-1}$; so for $d>0$,
$\sum_{i,i'}(i-i')^{d}y_a(i)y_a(i')=\sum_m m^{d}(y_ay_a^{*})(m)\equiv0\pmod p$. Expanding
$(i-i')^{2}$ and $(i-i')^{4}$ gives $2sM_2-2M_1^{2}$ and $2sM_4-8M_1M_3+6M_2^{2}$; divide by $2$.
$M_1(a)=a\cdot m$ with $m=\sum_xD(x)x$, and translating $D$ by $c$ adds $sc$ to $m$; so $m=0$ for
one translate when $p\nmid s$.
\end{proof}

\begin{computation}\label{comp:gluing}
On $G=C_7^{3}$ the project excluded rows of Gordon's table by this route: list the centred images on
$C_7$ (sum $s$, the norm equation, $M_1=0$, the box and support bounds), classify the cubic forms on
$\F_7^{3}$ by their values on the $57$ directions, and show for each class that no choice of one
image per direction with the prescribed cubic moment meets the inversion formula
$49D(x)=\sum_ay_a(a\cdot x)-8s$ with ternary $D$. The dataset's search \texttt{cubic-gluing-c7}
re-runs this from the row key (Section~\ref{sec:table}). Its hypotheses and steps, stated with their
proof in the docstring of \texttt{check\_exclusions.py} (lines 3319 to 3415 of the deposited
file): proper support $0<k<v$; $7\nmid s$, so that one translate has first moment $0$
(Proposition~\ref{prop:forms}); the exact menu of centred cyclic images for each value of the
cubic form; the integrality and box constraints on the images of the $57$ quotient planes
$C_7^{2}$; one cubic form from each $\mathrm{GL}_3(\F_7)$-orbit; and a bounded search, run only
where no closed form fires. These exclusions are computations; only the two propositions above are
proved here.
\end{computation}
\lit{The route is not found in the sources checked. On rows: $\SDS(343,324,176)$ on $C_7^{3}$ was first
decided in public by solverz~\cite{solverz} (9 November 2026) and is also decided by the equality clause
of~\cite{proofxivzero} (19 November 2026) and in~\cite{dataset} (29 November 2026), by the credit column
of~\cite{datasetcur}. The equality reduction of~\cite{proofxivzero}, with the ordinary $(343,19,1)$
nonexistence input, also gives this exclusion (Corollary~2 there); one more of these rows is decided by claim C41 of solverz, which also decides rows
that version 1.1 of the dataset leaves open.}

\section{Gordon's table}\label{sec:table}

\subsection{The data}
This section describes version 1.1 of the dataset (29 November 2026), except in
Section~\ref{sec:current}. The dataset~\cite{dataset} records a verdict of the project for each of the \NOpenRows\ rows that are
Open in version~2.0 of Gordon's table: \NSetRows\ with an explicit set, \NNoSetRows\ recorded as
excluded (verdict ``no set''), and \NStillOpenRows\ left open. Each recorded exclusion has an
evidence tier of the dataset (\emph{lean}: a Lean theorem;
\emph{multiple}: more than one record; \emph{single}; \emph{single route, independently
re-derived}). The dataset's program \texttt{check\_exclusions.py} recomputes exclusions from the row
key and, for \NCertRows\ rows, a search hint bundled with the dataset, conditional on the criteria it
implements. Its file \texttt{exclusion-checks.csv}
lists, for each recorded exclusion, the checker labels that the program recorded under its dispatch
order and search budgets. The program tries the closed forms and its enabled bounded programs first and
stops if a criterion tagged ``published'' or ``proved here'' succeeds. For the remaining rows it tests the
bundled hint if there is one, and otherwise tries the budgeted searches until one succeeds. On the
\NControlRows\ rows that Gordon marks Yes or All,
the program's run in the dataset reports that no closed form fires. On \NNoReplay\ rows it
recomputes nothing.

\subsection{Recorded hits by checker function}
Table~\ref{tab:criteria} is computed by \texttt{numbers.py} from that file, read inside the
deposited zip whose SHA-256 it checks. It counts stored hits of checker functions that are
associated with results of this paper. A function and the related result can have different scope;
the paragraphs after the table say how they correspond and what the counted searches cover. The
table also includes two searches, MS and G; G (marked $*$) is not a statement of this paper.

\begin{table}[ht]
\centering\small
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}llrrrrrrr@{}}
\toprule
& & & \multicolumn{4}{c}{tier of the row in the bundle} & listed & \\
\cmidrule(lr){4-7}
& related result & hits & lean & multiple & single & single, re-der. & labels only & alone \\
\midrule
C & Thm.~\ref{thm:descent}(C) & 1{,}903 & 1{,}848 & 48 & 7 & 0 & 0 & 0 \\
F & Thm.~\ref{thm:descent}(F) & 1{,}868 & 1{,}824 & 7 & 10 & 27 & 22 & 0 \\
B & Prop.~\ref{prop:balanced} & 2{,}003 & 1{,}935 & 16 & 19 & 33 & 32 & 3 \\
Z & Thm.~\ref{thm:Z} & 107 & 105 & 1 & 1 & 0 & 5 & 0 \\
K & Thm.~\ref{thm:K}(K) & 968 & 958 & 2 & 4 & 4 & 7 & 6 \\
E & Thm.~\ref{thm:K}(E) & 229 & 198 & 7 & 13 & 11 & 19 & 12 \\
P & Thm.~\ref{thm:plane} & 132 & 98 & 4 & 20 & 10 & 39 & 32 \\
H & Thm.~\ref{thm:holes}, Prop.~\ref{prop:noii} & 13 & 10 & 1 & 1 & 1 & 2 & 2 \\
M & Thm.~\ref{thm:mult}; Lem.~\ref{lem:div}(L) & 1{,}922 & 1{,}837 & 17 & 59 & 9 & 148 & 100 \\
M+ & Thm.~\ref{thm:mult}; Lem.~\ref{lem:div}(I), (M) & 938 & 828 & 14 & 78 & 18 & 155 & 73 \\
MS & Thm.~\ref{thm:mult}, search & 38 & 5 & 1 & 25 & 7 & 34 & 34 \\
R & Cor.~\ref{cor:Rcrit} & 10{,}720 & 10{,}541 & 74 & 83 & 22 & 297 & 64 \\
O & Cor.~\ref{cor:Rcrit}, $Q_r=1$ & 10{,}331 & 10{,}253 & 67 & 9 & 2 & 176 & 1 \\
G & Comp.~\ref{comp:gluing}${}^{*}$ & 30 & 0 & 2 & 12 & 16 & 30 & 30 \\
\midrule
any & one of the above & 13{,}543 & 12{,}999 & 156 & 274 & 114 & 622 & 622 \\
\bottomrule
\end{tabular}
\caption{A dated snapshot: recorded checker hits among the \NNoSetRows{} project exclusions in version
1.1 of the dataset~\cite{dataset} (29 November 2026), by evidence tier. ``Listed labels only'' counts rows whose recorded hits all
come from the functions listed in this table. On the line of one function, ``Alone'' counts rows whose only recorded hit is that function; on the
line \emph{any} it counts rows whose recorded hits are all listed here, including rows with several
listed hits. The related result identifies the mathematical starting point of the function.
Section~\ref{sec:table} explains the implementation differences and the internal comparison.
${}^{*}$: G is the deposited bounded search described in
Computation~\ref{comp:gluing}.}\label{tab:criteria}

\medskip
\footnotesize
\begin{tabular}{@{}ll@{\qquad}ll@{}}
\multicolumn{4}{@{}l}{Key: names of the checker functions in \texttt{check\_exclusions.py}.}\\[2pt]
C & \texttt{descent-congruences} & H & \texttt{six-hole-count}\\
F & \texttt{descent-bound} & M & \texttt{first-multiplier-theorem}\\
B & \texttt{descent-balanced-bound} & M+ & \texttt{ramified-multiplier-extension}\\
Z & \texttt{exponent-zero-count} & MS & \texttt{signed-multiplier-tower}\\
K & \texttt{exponent-support-bound} & R & \texttt{coprime-part-multipliers}\\
E & \texttt{exponent-pair-energy} & O & \texttt{local-orbit-moments}\\
P & \texttt{nine-point-plane} & G & \texttt{cubic-gluing-c7}\\
\end{tabular}
\end{table}

What the numbers count. Every number in the table is a count of \emph{named hits}: rows of
\texttt{exclusion-checks.csv} whose \texttt{criteria} field contains one of the function names of
the key. MS is a search over images invariant under the multipliers of Theorem~\ref{thm:mult}.
The program tries the closed forms first and runs the searches only where no closed
form of kind ``published'' or ``proved here'' fires; it records only the first search that
succeeds under its default budget; and a row decided by replaying a stored certificate is
labelled with the generic name \texttt{certificate} (on \NCertRows\ rows), not with the criterion
that produced the certificate. Among the certificates in the bundle, \NCertTower\ come from MS and
\NCertR\ from R; those rows are not counted under MS or R in the table. ``Listed labels only'' and
``alone'' mean the absence of any function name outside the named set, so the ``listed labels
only'' entry of the last line equals its ``alone'' entry; of those \NOnlyPthree\ rows,
\NOnlyOneLabel\ carry exactly one listed name and \NOnlyManyLabels\ more than one. The \NNoReplay\
rows that need the
repository have no hit at all, and \NSketchOnly\ further rows have hits only of criteria the
program marks as sketched; neither group can enter the table. The referee
record (\report{referee797}, section ``Table~1 and checker mapping'') compares each program
function with the printed statement; in
particular E checks only the two numerical inequalities of Theorem~\ref{thm:K}(E), and M, M+, R and
O add centring, orbit-allocation and budget conditions of the program that the statements here do
not contain.

What a hit can and cannot tell. It says that the checker function, under the program's conditions,
excludes the row from its key; it does not say which argument the record that decided the row used,
nor that a function firing with others was needed. The default run tries the searches MS and G only if no earlier decisive test succeeds and no bundled
hint takes precedence, so their counts are lower bounds of where they would fire. O and R contain
Gordon's~\cite[Theorem~5.1]{gordon} applied to quotients, which explains their large hit
counts; the ``listed labels only'' column removes rows on which a function outside the table (a
classical or other criterion of the program) also fires. It is a statement about recorded labels:
it does not say that the criteria of this paper are the only way to exclude such a row, nor that
the row was first excluded here (see the end of Section~\ref{sec:related}). Of the \NOnlyPthree\
rows all of whose recorded hits come from the listed functions, \NOnlyLean\ have
tier lean, \NOnlyMultiple\ multiple, \NOnlySingle\ single and \NOnlyRederived\ single and
re-derived; the program recomputes \NOnlyClosed\ of them by a closed form, \NOnlyBounded\ by a
bounded program and \NOnlySearch\ by a search. They are listed in \texttt{generated/p3-only.csv}
(the file name keeps the project's working name P3 for this paper).
The tier is the dataset's and describes records of the project, not this paper's proofs.

\emph{How far the printed statements reach.} An independent audit of the statements against the checker
(\report{fidelity814}; its counts below are reported, not recomputed by \texttt{numbers.py}) implemented the criteria of this paper from the printed statements alone. On the C, F, B, Z, K, P and H
columns its rows coincide with the program's. Implementations of the printed statements exclude at least $484$ of the \NOnlyPthree\
rows of the ``listed labels only'' column; this is a lower bound, under the budgets and the sufficient rigidity test of that audit. Of
the other $138$, $59$ had an unresolved R or O search there; the recorded checker labels on the $138$ are M
($44$), M+ ($31$), MS ($33$) and G ($30$), and these named hits use tests of the program beyond the printed
statements: quotient profiles of the multiplier orbits, a residual rigidity test and a shared centring (for M
and M+), and the two searches (MS, G). The total reach of the printed criteria on these rows is open. The columns M and M+ count
the program's functions, not the printed Theorem~\ref{thm:mult} and Lemma~\ref{lem:div} alone. The printed E
and R conditions fire on more rows than the program's restricted enumeration. No criterion fired on any of
the $877$ control rows (Gordon's Yes and All rows and the rows with a set in the dataset). The audit also
found \NThirteen\ rows that version 1.1 lists as open on which Proposition~\ref{prop:balanced} fires (seven of them
also Theorem~\ref{thm:plane}), all with $n=36$: those of $(216,176,140)$ and $(216,196,160)$ on
$C_2\times C_6\times C_{18}$, $C_3\times C_6\times C_{12}$ and $C_6\times C_{36}$, and those of
$(432,410,374)$ on $C_{12}\times C_{36}$, $C_2^{2}\times C_6\times C_{18}$, $C_2\times C_6\times C_{36}$,
$C_3\times C_{12}^{2}$, $C_3\times C_6\times C_{24}$, $C_6^{2}\times C_{12}$ and $C_6\times C_{72}$. The program of
version 1.1 scans only rows with the verdict ``no set'', so the table cannot count them. Version 1.15
records all \NThirteen\ as excluded, with solverz~\cite{solverz} as first public source
(between 22 October and 19 November 2026); the rows of order $432$ are also decided by
Dinkale~\cite{Dinkale} (2 December 2026).

\subsection{Later versions}\label{sec:current}
Table~\ref{tab:criteria} describes version 1.1 of the dataset. Version 1.15~\cite{datasetcur}
(17 December 2026) records \NCurSetRows\ of the \NOpenRows\ rows with a set and \NCurNoSetRows\ as
excluded, and leaves \NCurOpenRows\ open; Gordon's table at version~3.0 (15 December
2026)~\cite{lajolla} marks \NGordonThreeOpen\ of these rows Open. Counted on version 1.15 by the same program, the line
\emph{any} has \NCurAnyPthree\ hits, and \NCurOnlyPthree\ rows have listed labels only. The number of
hits changes on four lines: B from \NOldHitsB\ to \NCurHitsB, P from \NOldHitsP\ to \NCurHitsP, MS
from \NOldHitsMS\ to \NCurHitsMS\ and G from \NOldHitsG\ to \NCurHitsG; on the other lines it is
the same. The evidence tiers of version 1.15 also differ from those printed in the table. These are
counts of records and carry no information on the proofs of this paper.

\section{Related work}\label{sec:related}

The literature labels of this paper are those of a machine-written comparison (\report{litreport}) of
every statement of its three drafts with the literature. That report read, among others, Turyn's
paper~\cite{turyn}, Schmidt and Smith~\cite{schmidtsmith} (author manuscript), Ma and
Schmidt~\cite{maschmidt}, Arasu and Hollon~\cite{arasuhollon}, Arasu and
Seberry~\cite{arasuseberrycw}, Gordon and Schmidt's survey~\cite{gordonschmidt}, Leung, Ma and
Schmidt~\cite{lms}, Tan~\cite{tan}, Arasu, Gordon and Zhang~\cite{agz}, Leung and
Schmidt~\cite{leungschmidt18}, Gordon~\cite{gordon}, He, Chen and Ge~\cite{hecg}, He and
Wu~\cite{hewu}, Ilmavirta~\cite{ilmavirta}, Kiss, Mark\'o, Nagy and Somlai~\cite{kmns} and a
machine-generated preprint on zero positions~\cite{proofxivzero}. It could not obtain Lander's
book~\cite{lander}, Pott's monograph~\cite{pott}, Ma's thesis~\cite{mathesis}, the original
of~\cite{adjm}, Arasu and Xiang's multiplier paper~\cite{ArasuXiang1995} or the multiplier theorems for
difference lists; the verdicts ``not found in the sources checked'' are relative to that list. Tan's 2026
preprint on character and multiplier obstructions for circulant weighing matrices~\cite{Tan2026CW} (the
case $\lambda=0$, $G$ cyclic) was compared separately by a machine reading on 1 December 2026: none of the
statements listed below as not found is in it, and its overlaps are credited at Lemma~\ref{lem:val},
Lemma~\ref{lem:centre}, Theorem~\ref{thm:R}, Proposition~\ref{prop:integral} and
Corollary~\ref{cor:Rcrit}. A further machine review of prior art, dated 3 December 2026, was applied
to this version by a machine session. It added the comparisons with Gerlich's
note~\cite{Gerlich2005}, with Arasu, Leung, Ma, Nabavi and Ray-Chaudhuri~\cite{ArasuEtAlWeight16},
with Best, Kharaghani and Ramp~\cite{BestKharaghaniRamp} and with further results
of~\cite{schmidt1999,tan,lms,leungschmidt16}. The applying session opened the cited passages of the
last five; the first two were opened only by the review, and the lines that use them say so.
A machine review of 24 December 2026 added comparisons with~\cite{adjm}, McFarland's
thesis~\cite{McFarlandThesis}, Bruck~\cite{Bruck1955}, McFarland~\cite{McFarland1965}, McFarland and
Rice~\cite{mcfarlandrice} and Patton~\cite{Patton2026}, which it read in full texts, scans or transcriptions. The
session that wrote version 1.2 could not open these six; what this paper says of their contents rests on that
review. Arasu and Ma~\cite{ArasuMa1998} was opened by neither; its Lemma~1 is cited as Leung and
Schmidt~\cite{LeungSchmidt2005} state it, and both opened that paper.

\emph{Known and used as stated.} The definitions are Gordon's~\cite{gordon}; the multiplier
theorem is McFarland's~\cite[Theorem~1]{McFarlandThesis}, for integer group-ring elements, as quoted by
Gordon~\cite[Theorem~5.1]{gordon}. For ordinary difference sets the cross product and nonnegative-coefficient
test of Lemma~\ref{lem:F} go back to Bruck~\cite{Bruck1955}; see also McFarland~\cite{McFarland1965} and his
thesis~\cite[Lemma~16]{McFarlandThesis}. Lemma~\ref{lem:image} is Gordon's~\cite[Lemma~5.2]{gordon} and He and Wu's~\cite[Lemma~4.1]{hewu}, and
Lemma~\ref{lem:coset}(i) is~\cite[Lemma~4.1]{hewu}; the parity of $v_p(n)$ at unramified self-conjugate primes
is~\cite[Theorem~3.2]{hewu}, and the square norm for even $v$ is~\cite[Theorem~4.2]{hewu}.
Corollary~\ref{cor:turyn} is Turyn's~\cite[Lemma~3]{turyn}; Lemma~\ref{lem:ma} is Ma's, in the form
of~\cite[Result~2.9]{schmidtsmith}. For clause (c) of Theorem~\ref{thm:mult} with $B=n$: for ordinary difference sets
see~\cite[Result~2.5(b)]{gordonschmidt}; the signed case follows by the same norm-one argument as in the
proof of Theorem~3.1 there. The quadratic-character word of Theorem~\ref{thm:prime} is
Gordon's~\cite[Proposition~2.2]{gordon}. Fibre back-projection in rank two is in~\cite{ilmavirta}.

\emph{Special cases and generalizations.} Lemma~\ref{lem:inv} follows from the inversion
formula of~\cite[Theorem~3.11]{arasuhollon}; $p^{a}\le2h$ is a special case of~\cite[Lemma~5]{turyn}; the
certificate of Theorem~\ref{thm:moments} is Farkas' lemma~\cite{goemans}; Theorem~\ref{thm:R}(a) in
the non-principal prime-fixing case follows from~\cite[Lemma~1]{ArasuMa1998}, in the form
of~\cite[Result~2.5]{LeungSchmidt2005}, and is a special case of~\cite[Theorem~3.4]{tan}. The projected
descent follows from the induction in the proof of Lemma~3.1 of~\cite{adjm} (compare~\cite[Lemma~2.3]{maschmidt}); Lemma~\ref{lem:F} and clause (L)
generalize~\cite[Result~2.5 and the proof of Theorem~3.1]{gordonschmidt}; the signed threshold
generalizes~\cite[Theorem~4]{turyn}; the case $Q_r=1$ of Corollary~\ref{cor:Rcrit}
generalizes~\cite[Lemma~2.5]{agz}.

\emph{Concurrent work.} A second comparison (\report{concurrentreport}), against the claims, papers and
Lean statements of the AI-driven projects that decided rows of Gordon's table in 2026, changed several
labels of this paper. The project solverz~\cite{solverz} (claims dated 9 to 19 November 2026, many
with Lean proofs) states Lemma~\ref{lem:S}, Lemma~\ref{lem:descent} and (C), (F) at levels $j=1,2$
(claims C21, C33, C34, C36, C39, crediting the method to~\cite{agz}), the divisibilities of
Corollary~\ref{cor:lambda} (C22, C33), the count of Lemma~\ref{lem:two} and the relations and
certificate of Theorem~\ref{thm:moments} (I24, C46), Theorem~\ref{thm:R}(a) and
Corollary~\ref{cor:Rcrit}(A) for $Q_r=1$ (C25, z28, z31), the binary constraints of
Theorem~\ref{thm:R}(d) (C42, C45) and Proposition~\ref{prop:radon} in rank $r$ (C43). The Lean
development~\cite{fourndrxxs} (27 and 28 November 2026) proves the parameters in Theorem~\ref{thm:prime},
the case $Q=G$, $t\equiv1\pmod p$ of Theorem~\ref{thm:R}(b) under the single common prime and power
conditions stated after Theorem~\ref{thm:R}, and parts of
Proposition~\ref{prop:moving}. The preprint~\cite{proofxivzero} contains the parity identity behind
Lemma~\ref{lem:mod4}(i). These are credited at each statement. The papers~\cite{Kolsch2026} and~\cite{FKSX2026} of December 2026 on
the multiplier conjecture are compared at Theorem~\ref{thm:R}; both were read in full by a machine
session on 23 December 2026. The drafts from which this paper is
consolidated date from 25 to 27 November 2026; no priority over that work is claimed.

\emph{Short deductions not printed elsewhere.} The projected descent follows from the induction in the
proof of Lemma~3.1 of~\cite{adjm}; what is listed here are its consequences for signed sets. An adversarial search (\report{rediscoveryp3}) found
that (C) and (F) for every $j$, Proposition~\ref{prop:balanced}, Theorems~\ref{thm:Z}
and~\ref{thm:K} and Theorem~\ref{thm:plane} follow at once from the Ma step of Schmidt and
Smith~\cite{schmidtsmith} and the coset identities of He and Wu~\cite{hewu}, although none of them is
printed in the sources checked; we present them as such, not as new tools.

\emph{Not found in the sources checked.} In Section~\ref{sec:holes}: Lemma~\ref{lem:mod4}(ii)
and~(iii), Proposition~\ref{prop:cover}, Lemma~\ref{lem:four} and Lemma~\ref{lem:shapes}, which were
compared in \report{litreport}, and the conclusion of Theorem~\ref{thm:holes}, for which the later
search (\report{rediscoveryp3}) looked. Proposition~\ref{prop:noii} was not compared with the literature
as a separate statement. Further: clauses (I) and (M) of Lemma~\ref{lem:div}, the sparse threshold of
Theorem~\ref{thm:mult}, Proposition~\ref{prop:fibres},
Theorem~\ref{thm:R}(b) for general $Q$, the period alternative of Theorem~\ref{thm:R}(c), (d) (not the identity $\Delta^{(t)}=g_\psi\Delta$),
Proposition~\ref{prop:integral}, the square-class equivalence of Proposition~\ref{prop:moving} outside the self-conjugate case,
Corollary~\ref{cor:Rcrit} with $Q_r\ne1$ (apart from the sum and square-sum conditions of (C)), the
reduction to $v=q$ in Theorem~\ref{thm:prime} when $q$ is not self-conjugate modulo $\exp G$, the
degree-four relation of Proposition~\ref{prop:forms}, and the computations. No comparison was made
for Example~\ref{ex:33}. ``Not found'' is relative to the sources named above and is not a claim that
a statement is new.

\emph{Rows of the examples and of Table~\ref{tab:criteria}.} The first public sources of the rows of the
examples are in the lines after Example~\ref{ex:213} and Computation~\ref{comp:gluing}. In particular the
order-$213$ row goes first to Leung and Schmidt (2005), with 4ndrxxs and solverz later. For the
\NOnlyPthree\ rows in the ``listed labels only'' column of Table~\ref{tab:criteria}, the credit column of
version 1.15 of the dataset~\cite{datasetcur} names as first public source of the verdict: this project on \NFirstHere\
rows (on \NFirstHereAlso\ of them another source is also public later), solverz~\cite{solverz} on
\NFirstSolverz, Gordon's repository at its tag v1.1 of 9 March 2023 on \NFirstGordon\ (rows that it lists with
status No and that versions 1.2 and 2.0 list as Open), Leung and Schmidt~\cite{LeungSchmidt2005} on
\NFirstLeungSchmidt\ (field descent, applied to the rows by this project in December 2026) and
4ndrxxs~\cite{fourndrxxs} on \NFirstFourndrxxs. So the column is relative to the labels recorded by the
dataset's program and does not say who excluded a row first.

\section{Open questions}\label{sec:status}

\begin{enumerate}
\item Does $v-k=n/p^{2a}$ occur in Theorem~\ref{thm:Z}?
\item Is there a signed difference set with a light ramified prime and a non-trivial $T(Q)$ on a
quotient that keeps the prime? Theorem~\ref{thm:R}(b) has no positive example.
\item Theorem~\ref{thm:plane} uses $G[3]$ only for Sylow $3$-subgroups $C_3\times C_{3^{e}}$; for
$C_{3^{e}}\times C_{3^{f}}$ with $e,f\ge2$ no line of order $3$ gives a cyclic quotient: every
such line $L$ lies in $3S$ ($S$ the Sylow $3$-subgroup), so $(S/L)/3(S/L)\cong S/3S$ has rank
two. A different second descent would be needed there.
\item In Theorem~\ref{thm:R} the units are $1$ on $Q_r$. Let $t$ be a unit modulo $e$ moving $Q_r$. Drop
only the requirement $t\equiv1\pmod{e_r}$ from the definition of $T(Q)$. Thus for each prime $q$ dividing
$n$, $q$ is self-conjugate modulo $e$ or $t$ is a power of $q$ modulo $e_q$. The proof of
Lemma~\ref{lem:comp} then gives $X_{\psi^{t}}^{(t)}=\eta_\psi g_\psi X_\psi$ with $\eta_\psi$ a root of
unity. For which such images can one translation of $X$ make all $\eta_\psi$ equal to $1$? For ordinary difference sets, Feng, Kang, K\"olsch, Schmidt and
Xiang~\cite[Theorem~6.2]{FKSX2026} study such a unit, a prime $p\mid n$ that moves the part of $G$ at the primes of
$n$: in their families the unit $\mathcal U$ with $D^{(p)}=\mathcal UD$ has finite order and is not a group
element, so its character values, which are roots of unity, are not those of one element of $G$. That does not settle the
question here, because those sets need not satisfy the prime-by-prime condition just retained, which the proof of
Theorem~\ref{thm:R}(a) uses. For ordinary difference sets on $C_p\times H$, Patton~\cite{Patton2026}
obtains a related component equation when $t$ fixes $H$ and acts nontrivially on $C_p$. Under his hypotheses
the phase can be removed and a nonzero translation gives a period modulo $p$ in the fibre sizes. Our
Theorem~\ref{thm:R}(a) instead fixes $Q_r$.
\item Does a signed difference set exist with a cyclic Sylow $p$-subgroup of order $p^{e}\ge p^{2}$,
$p^{4}\mid n$ and $\lambda\ne0$? No set known to the project tests Corollary~\ref{cor:lambda} beyond
$\min(a,e)=1$.
\end{enumerate}

\section{Use of AI systems}\label{sec:ai}

The author directed the work, set its scope, decided what to publish and takes responsibility for
this preprint. The author is not a specialist in this area and has not verified the mathematics.
Claude models (Anthropic) and GPT models (OpenAI), which are large language models (the versions used up to
4 December 2026 were not recorded here), generated the
statements, proofs, examples, programs and text, in sessions of the project recorded
in~\cite{dataset}. \textbf{No person has checked any proof in this paper}, nor checked the cited
sources against the \textsc{Literature} lines.

The paper is consolidated from three drafts written in those sessions. Some statements were
re-derived, when first proposed, by a critic session of the other model family;
\texttt{CLAIMS.md} records, statement by statement, where the proof is and which checks exist, and
for many statements the entry is ``none''. The dataset's evidence tiers describe the records that
decided table rows, not a review of the proofs printed here. A Claude session wrote this
consolidation, re-read each proof it carried over for internal consistency, and wrote
\texttt{numbers.py}. A GPT session wrote the literature comparison (\report{litreport}) from which the
\textsc{Literature} lines start; later machine comparisons that changed them are named in
Section~\ref{sec:related}.

A GPT referee round (\report{referee797}) went through every proof of
Sections~\ref{sec:framework} to~\ref{sec:gluing} and the attribution of every \textsc{Literature}
line, and this version answers its findings; \texttt{CLAIMS.md} lists them. The referee report
records separate calculations for the examples and for the enumerations of
Sections~\ref{sec:plane} and~\ref{sec:holes}. Three further machine reviews by GPT sessions, dated
3 December 2026 (a referee reading, a prior-art comparison and an editorial reading), were applied
to this version by a Claude session, which re-derived each mathematical correction it made and
opened the cited sources where it could; \texttt{CLAIMS.md} lists the changes and the two sources
it could not open. A referee pass of 23 December 2026 by a Claude session (FABLE-HEXREV-A) read every
statement and proof of Sections~\ref{sec:framework} to~\ref{sec:gluing}, reported no mathematical error and asked for
thirteen corrections of citations, credit and dated counts. On the same day another Claude session
(HEXFIX-NONEX) made those corrections and wrote version 1.1; it changed no statement, and added clauses
to four proofs, which \texttt{CLAIMS.md} lists. A GPT session (HEXREF) compared the revised arguments, sources,
dataset records and extracted package in December 2026. It reported no counterexample to a numbered theorem, two
statements outside the theorems that lacked a hypothesis, and ten corrections. A Claude session (HEXFIX-NONEX2)
made these corrections on 24 December 2026 and wrote version 1.2. All of these are machine readings, not a validation by a person.

The program \texttt{numbers.py} runs 21 example checks and reconstructs the table and counts from pinned
extracts of the stored checker output of the published dataset. The
general criteria are supported by their written arguments only. The main proof dependencies to
inspect are the exact divisibility step of Lemma~\ref{lem:div}(I), the light-prime step of
Theorem~\ref{thm:R}(b), and the shape exclusion (Proposition~\ref{prop:noii}) used by
Theorem~\ref{thm:holes}.

\subsection*{Unpublished reports}
The text names five machine-written reports of the project. They are not public and nobody has peer
reviewed them; what the paper takes from them is either written out in it (arguments, sources) or marked
as reported (the counts of the statement-to-checker audit in Section~\ref{sec:table}).
\begin{enumerate}
\renewcommand{\theenumi}{IR\arabic{enumi}}
\renewcommand{\labelenumi}{\theenumi.}
\item\label{rep:litreport} Literature search for the criteria papers, by a GPT session, 28 November 2026.
\item\label{rep:referee797} First cross-family referee round of this paper, by a GPT session,
29 November 2026, with an independent check program.
\item\label{rep:concurrentreport} Comparison of this paper with the theorems of concurrent projects, by a
Claude session, 29 November 2026. No concurrent proof was checked and no Lean was built.
\item\label{rep:rediscoveryp3} Adversarial literature review of this paper, by a GPT session, 29 November 2026.
\item\label{rep:fidelity814} Statement-to-checker fidelity audit, by a GPT session, 29 November 2026. It
implements the printed criteria independently of the deposited checker.
\end{enumerate}

\subsection*{Changes since version 1.0}\phantomsection\label{sec:changes}
Version 1.2 (24 December 2026) changes no numbered theorem, lemma, corollary or computation. It restores the
condition at every prime of $n$ in question~4 of Section~\ref{sec:status} and the hypotheses $n>0$, $B>0$ and
$\gcd(t,v)=1$ in Section~\ref{sec:intro}; credits earlier arguments for the projected descent, the component
multiplier, the cross-product test and the centring of multipliers; states the conditions of the Lean theorem
cited after Theorem~\ref{thm:R}; prints the deduction of the order-$213$ row from Theorem~B of
Leung and Schmidt; corrects the dates and authors given for~\cite{FKSX2026}; adds row credits; and says more
exactly what \texttt{numbers.py} checks.

Version 1.0 is \href{https://doi.org/10.5281/zenodo.24769058}{doi:10.5281/zenodo.24769058}
(4 December 2026). Version 1.1 changes the mathematical content of no theorem, lemma, proposition,
corollary, example or computation. It cites~\cite{Kolsch2026,FKSX2026} and compares them with Theorem~\ref{thm:R}; corrects
the first public sources of the rows of the examples and of Table~\ref{tab:criteria} from the credit column
of~\cite{datasetcur}; deletes one of two printed forms of the field descent bound, which was not compared
again with its source; dates Table~\ref{tab:criteria} to version 1.1 of the dataset and adds
Section~\ref{sec:current}; adds the comparison with He and Wu's parity congruences; moves five
unpublished reports from the bibliography to this section; and adds a few clarifying clauses to
proofs.

\section*{Data availability}

The table rows, the deposited checker and its outputs are in the dataset, version 1.1~\cite{dataset}
(doi:10.5281/zenodo.24643024) and version 1.15~\cite{datasetcur} (doi:10.5281/zenodo.25309777). The
folder \texttt{anc/} of this version contains \texttt{numbers.py}; the columns of the two dataset files that it
reads, with the row statuses of version~3.0 of Gordon's table; the function that re-runs the enumeration of
Computation~\ref{comp:holes}; the list \texttt{generated/p3-only.csv}; and \texttt{moving\_unit\_c39.py} with
its output, an exact check that the relation in question~4 of Section~\ref{sec:status} can fail when the
retained condition does. It uses the set $(39,30,3)$ on $C_{39}$ stored in~\cite{dataset} (by the credit column
of~\cite{datasetcur} first public in this project, 25 November 2026, and later in solverz~\cite{solverz},
Dinkale~\cite{Dinkale} and Stapleton~\cite{Stapleton}; Gordon's list~\cite{GordonAI} credits J\'er\'emy Dauger,
27 November 2026).
\texttt{python3 numbers.py -{}-check} compares these files with their pinned SHA-256 digests, rebuilds
Table~\ref{tab:criteria} and every count of Sections~\ref{sec:table} and~\ref{sec:related} that comes from the dataset
(the counts of the paragraph on the statement-to-checker audit are reported from an unpublished report and are not
rebuilt), and runs 21 example checks. The moment illustrations at orders $352$ and $348$ after
Theorem~\ref{thm:moments} and the non-unit illustration on $C_3$ in Proposition~\ref{prop:moving} are among the
hand checks outside that program. The folder does not contain the raw dataset releases. The supplementary archive of
version 1.0 (doi:10.5281/zenodo.24769058) contains a copy of the whole file of version 1.1 of the dataset.

\bibliographystyle{amsplain}
\bibliography{refs}

@article{gordon,
  author  = {Gordon, D. M.},
  title   = {Signed difference sets},
  journal = {Des. Codes Cryptogr.},
  volume  = {91},
  number  = {5},
  year    = {2023},
  pages   = {2107--2115},
  doi     = {10.1007/s10623-022-01171-8},
  note    = {arXiv:2212.10630; \url{https://doi.org/10.1007/s10623-022-01171-8}}
}

@misc{lajolla,
  author = {Gordon, D. M.},
  title  = {La {J}olla {C}ombinatorics {R}epository: signed difference sets},
  howpublished = {\url{https://github.com/dmgordo/signed-difference-sets}, file \texttt{sds.json}: version 2.0 (12 November 2026, commit \texttt{0363d5b8}), Zenodo, doi:10.5281/zenodo.24170597; version 3.0 (15 December 2026, commit \texttt{ea9eafa5})},
  year   = {2026}
}

@misc{hewu,
  author = {He, Z. and Wu, J.},
  title  = {Nonexistence results and constructions for signed difference sets},
  howpublished = {arXiv:2608.22936v2},
  year   = {2026}
}

@article{turyn,
  author  = {Turyn, R. J.},
  title   = {Character sums and difference sets},
  journal = {Pacific J. Math.},
  volume  = {15},
  number  = {1},
  year    = {1965},
  pages   = {319--346},
  doi     = {10.2140/pjm.1965.15.319},
  note    = {\url{https://doi.org/10.2140/pjm.1965.15.319}}
}

@article{tan,
  author  = {Tan, M. M.},
  title   = {Group invariant weighing matrices},
  journal = {Des. Codes Cryptogr.},
  volume  = {86},
  number  = {12},
  year    = {2018},
  pages   = {2677--2702},
  doi     = {10.1007/s10623-018-0466-5},
  note    = {arXiv:1610.01914; \url{https://doi.org/10.1007/s10623-018-0466-5}}
}

@misc{solverz,
  author = {Schneider, D. R.},
  title  = {solverz: signed difference sets},
  howpublished = {Public repository \url{https://github.com/qedavid/solverz}, file \texttt{problems/signed-difference-sets/instances.csv}, main branch at commit \texttt{b6867622} (19 November 2026); machine-written; also commit \texttt{ef1a05f5} (4 December 2026) and \emph{Signed difference sets in abelian groups}, record \url{https://doi.org/10.5281/zenodo.24845874} (5 December 2026), as dated in dataset 1.15},
  year   = {2026}
}

@article{schmidtsmith,
  author  = {Schmidt, B. and Smith, K. W.},
  title   = {Circulant weighing matrices whose order and weight are products of powers of 2 and 3},
  journal = {J. Combin. Theory Ser. A},
  volume  = {120},
  number  = {1},
  pages   = {275--287},
  year    = {2013},
  doi     = {10.1016/j.jcta.2012.08.004},
  note    = {\url{https://doi.org/10.1016/j.jcta.2012.08.004}}
}

@article{maschmidt,
  author  = {Ma, S. L. and Schmidt, B.},
  title   = {The structure of the abelian groups containing {M}c{F}arland difference sets},
  journal = {J. Combin. Theory Ser. A},
  volume  = {70},
  number  = {2},
  year    = {1995},
  pages   = {313--322},
  doi     = {10.1016/0097-3165(95)90096-9},
  note    = {\url{https://doi.org/10.1016/0097-3165(95)90096-9}}
}

@incollection{adjm,
  author    = {Arasu, K. T. and Davis, J. A. and Jedwab, J. and Ma, S. L. and McFarland, R. L.},
  title     = {Exponent bounds for a family of abelian difference sets},
  booktitle = {Groups, Difference Sets, and the Monster},
  series    = {Ohio State Univ. Math. Res. Inst. Publ.},
  volume    = {4},
  publisher = {de Gruyter},
  address   = {Berlin},
  pages     = {129--144},
  year      = {1996},
  doi       = {10.1515/9783110893106.129},
  note      = {\url{https://doi.org/10.1515/9783110893106.129}}
}

@phdthesis{mathesis,
  author = {Ma, S. L.},
  title  = {Polynomial addition sets},
  school = {University of Hong Kong},
  year   = {1985}
}

@article{arasuseberrycw,
  author  = {Arasu, K. T. and Seberry, J.},
  title   = {On circulant weighing matrices},
  journal = {Australas. J. Combin.},
  volume  = {17},
  year    = {1998},
  pages   = {21--37},
  note    = {\url{https://ajc.maths.uq.edu.au/pdf/17/ocr-ajc-v17-p21.pdf}}
}

@article{arasuhollon,
  author  = {Arasu, K. T. and Hollon, J. R.},
  title   = {Group developed weighing matrices},
  journal = {Australas. J. Combin.},
  volume  = {55},
  year    = {2013},
  pages   = {205--233},
  note    = {\url{https://ajc.maths.uq.edu.au/pdf/55/ajc_v55_p205.pdf}}
}

@article{gordonschmidt,
  author  = {Gordon, D. M. and Schmidt, B.},
  title   = {A survey of the multiplier conjecture},
  journal = {Des. Codes Cryptogr.},
  volume  = {78},
  number  = {1},
  year    = {2016},
  pages   = {221--236},
  doi     = {10.1007/s10623-015-0153-8},
  note    = {\url{https://doi.org/10.1007/s10623-015-0153-8}}
}

@article{hallryser,
  author  = {Hall, Jr., M. and Ryser, H. J.},
  title   = {Cyclic incidence matrices},
  journal = {Canad. J. Math.},
  volume  = {3},
  year    = {1951},
  pages   = {495--502}
}

@article{agz,
  author  = {Arasu, K. T. and Gordon, D. M. and Zhang, Y.},
  title   = {New nonexistence results on circulant weighing matrices},
  journal = {Cryptogr. Commun.},
  volume  = {13},
  number  = {5},
  year    = {2021},
  pages   = {775--789},
  doi     = {10.1007/s12095-021-00492-0},
  note    = {arXiv:1908.08447v3, whose numbering is used; \url{https://doi.org/10.1007/s12095-021-00492-0}}
}

@article{arasuma,
  author  = {Arasu, K. T. and Ma, S. L.},
  title   = {Some new results on circulant weighing matrices},
  journal = {J. Algebraic Combin.},
  volume  = {14},
  number  = {2},
  year    = {2001},
  pages   = {91--101},
  doi     = {10.1023/A:1011903510338},
  note    = {\url{https://doi.org/10.1023/A:1011903510338}}
}

@misc{goemans,
  author = {Goemans, M. X.},
  title  = {Linear programming and polyhedral combinatorics},
  howpublished = {18.433 Combinatorial Optimization, Handout 6, Massachusetts Institute of Technology, 20 February 2009, \url{https://math.mit.edu/~goemans/18433S09/polyhedral.pdf}},
  year   = {2009}
}

@book{pott,
  author    = {Pott, A.},
  title     = {Finite Geometry and Character Theory},
  series    = {Lecture Notes in Math.},
  volume    = {1601},
  publisher = {Springer},
  year      = {1995},
  doi       = {10.1007/BFb0094449},
  note      = {\url{https://doi.org/10.1007/BFb0094449}}
}

@book{lander,
  author    = {Lander, E. S.},
  title     = {Symmetric Designs: An Algebraic Approach},
  series    = {London Mathematical Society Lecture Note Series},
  number    = {74},
  publisher = {Cambridge University Press},
  year      = {1983},
  doi       = {10.1017/CBO9780511662164},
  note      = {\url{https://doi.org/10.1017/CBO9780511662164}}
}

@book{washington,
  author    = {Washington, L. C.},
  title     = {Introduction to Cyclotomic Fields},
  edition   = {2nd},
  series    = {Graduate Texts in Math.},
  volume    = {83},
  publisher = {Springer},
  year      = {1997},
  doi       = {10.1007/978-1-4612-1934-7},
  note      = {\url{https://doi.org/10.1007/978-1-4612-1934-7}}
}

@misc{ilmavirta,
  author = {Ilmavirta, J.},
  title  = {On {R}adon transforms on finite groups},
  howpublished = {arXiv:1411.3829; author copy at \url{https://users.jyu.fi/~jojapeil/pub/finite-radon.pdf}},
  year   = {2014}
}

@misc{proofxivzero,
  author = {{GPT-6 (AI model by OpenAI), run by bay-astra2}},
  title  = {Zero positions in signed difference sets form a difference cover under a parity condition},
  howpublished = {ProofXiv, version 1, submitted 19 November 2026, \url{https://proofxiv.org/papers/d2f7c98f-11cd-4839-ba80-4ddb8d9e84f9}},
  year   = {2026},
  note   = {Machine-written}
}

@article{hecg,
  author  = {He, Z. and Chen, T. and Ge, G.},
  title   = {New constructions of signed difference sets},
  journal = {Des. Codes Cryptogr.},
  volume  = {92},
  number  = {8},
  year    = {2024},
  pages   = {2323--2340},
  doi     = {10.1007/s10623-024-01389-8},
  note    = {arXiv:2306.05631; \url{https://doi.org/10.1007/s10623-024-01389-8}}
}

@article{lms,
  author  = {Leung, K. H. and Ma, S. L. and Schmidt, B.},
  title   = {A multiplier theorem},
  journal = {J. Combin. Theory Ser. A},
  volume  = {124},
  year    = {2014},
  pages   = {228--243},
  doi     = {10.1016/j.jcta.2014.02.001},
  note    = {\url{https://doi.org/10.1016/j.jcta.2014.02.001}}
}

@article{leungschmidt18,
  author  = {Leung, K. H. and Schmidt, B.},
  title   = {Structure of group invariant weighing matrices of small weight},
  journal = {J. Combin. Theory Ser. A},
  volume  = {154},
  year    = {2018},
  pages   = {114--128},
  doi     = {10.1016/j.jcta.2017.08.016},
  note    = {\url{https://doi.org/10.1016/j.jcta.2017.08.016}}
}

@misc{kmns,
  author = {Kiss, G. and Mark{\'o}, {\'A}. and Nagy, Z. L. and Somlai, G.},
  title  = {Cylinder type and $p$-divisible sets in $\mathbb{F}_p^3$},
  howpublished = {arXiv:2601.09910v1},
  year   = {2026}
}

@misc{dataset,
  author = {Johnson, Addison J.},
  title  = {Signed difference sets in abelian groups of order up to 499: existence and nonexistence for the open cases of {Gordon's} table},
  howpublished = {version 1.1 (29 November 2026), Zenodo, \url{https://doi.org/10.5281/zenodo.24643024}, file \texttt{sds-2026-11-v1.1.zip}},
  year   = {2026}
}

@misc{datasetcur,
  author = {Johnson, Addison J.},
  title  = {Signed difference sets in abelian groups of order up to 499: existence and nonexistence for the open cases of {Gordon's} table},
  howpublished = {version 1.15 (17 December 2026), Zenodo, \url{https://doi.org/10.5281/zenodo.25309777}, file \texttt{sds-2026-12-v1.15.zip}; the first public sources are in its files \texttt{classification.csv} (column \texttt{novelty}) and \texttt{CREDITS.md}},
  year   = {2026}
}

@misc{Kolsch2026,
  author = {K{\"o}lsch, Lukas},
  title  = {A new family of abelian difference sets disproving the multiplier conjecture},
  howpublished = {arXiv:2612.07668, version 1 of 4 December 2026, version 2 of 14 December 2026 (which says that it is merged into arXiv:2612.09665)},
  year   = {2026}
}

@misc{FKSX2026,
  author = {Feng, Tao and Kang, Lihong and K{\"o}lsch, Lukas and Schmidt, Bernhard and Xiang, Qing},
  title  = {Counterexamples to the multiplier conjecture for abelian difference sets},
  howpublished = {arXiv:2612.09665, version 2 of 11 December 2026; version 1 of 6 December 2026 is by Feng, Kang, Schmidt and Xiang, \emph{Five infinite families of counterexamples to the multiplier conjecture}},
  year   = {2026}
}

@article{LeungSchmidt2005,
  author  = {Leung, K. H. and Schmidt, B.},
  title   = {The field descent method},
  journal = {Des. Codes Cryptogr.},
  volume  = {36},
  pages   = {171--188},
  year    = {2005},
  doi     = {10.1007/s10623-004-1703-7},
  note    = {\url{https://doi.org/10.1007/s10623-004-1703-7}}
}

@misc{fourndrxxs,
  author = {{4ndrxxs}},
  title  = {Signed difference sets with norm cofactor at most 30},
  howpublished = {Public Lean repositories \url{https://github.com/4ndrxxs/formal-combinatorics} (commit \texttt{d3ad1543}, 27 November 2026) and \url{https://github.com/4ndrxxs/signed-difference-set-cofactors} (commit \texttt{c2dc261f}, 28 November 2026)},
  year   = {2026},
  note   = {The Lean build was not run by this project}
}

@article{mcfarlandrice,
  author = {McFarland, R. L. and Rice, B. F.},
  title  = {Translates and multipliers of abelian difference sets},
  journal = {Proc. Amer. Math. Soc.},
  volume = {68},
  number = {3},
  pages  = {375--379},
  year   = {1978},
  doi    = {10.1090/S0002-9939-1978-0462976-4},
  note   = {\url{https://doi.org/10.1090/S0002-9939-1978-0462976-4}}
}

@misc{gkamal,
  author = {Gokanakonda, Kamal Babu},
  title  = {Hyperoval constructions and coefficient obstructions for signed difference sets},
  howpublished = {Preprint, Zenodo, version 1.0.0 (13 September 2026), doi:10.5281/zenodo.22741544; public repository \url{https://github.com/gkamal666/signed-difference-sets-elementary-abelian} at commit \texttt{297e4fa0}},
  year   = {2026}
}

@mastersthesis{millar,
  author = {Millar, Goldwyn},
  title  = {Circulant weighing matrices},
  year   = {2010},
  school = {University of Manitoba},
  type   = {{M.Sc.} thesis},
  note   = {\url{http://hdl.handle.net/1993/21612}}
}

@incollection{bolker,
  author = {Bolker, Ethan D.},
  title  = {The finite {R}adon transform},
  booktitle = {Integral Geometry},
  series = {Contemp. Math.},
  volume = {63},
  publisher = {Amer. Math. Soc.},
  year   = {1987},
  pages  = {27--50},
  doi    = {10.1090/conm/063/876312},
  note   = {\url{https://doi.org/10.1090/conm/063/876312}}
}

@article{ArasuXiang1995,
  author  = {Arasu, K. T. and Xiang, Q.},
  title   = {Multiplier theorems},
  journal = {J. Combin. Des.},
  volume  = {3},
  number  = {4},
  year    = {1995},
  pages   = {257--268},
  doi     = {10.1002/jcd.3180030403},
  note    = {\url{https://doi.org/10.1002/jcd.3180030403}}
}

@article{AngArasuMaStrassler2008,
  author  = {Ang, M. H. and Arasu, K. T. and Ma, S. L. and Strassler, Y.},
  title   = {Study of proper circulant weighing matrices with weight 9},
  journal = {Discrete Math.},
  volume  = {308},
  number  = {13},
  year    = {2008},
  pages   = {2802--2809},
  doi     = {10.1016/j.disc.2004.12.029},
  note    = {\url{https://doi.org/10.1016/j.disc.2004.12.029}}
}

@book{BethJungnickelLenz,
  author    = {Beth, T. and Jungnickel, D. and Lenz, H.},
  title     = {Design Theory. {V}ol. {I}},
  edition   = {2nd},
  publisher = {Cambridge University Press},
  year      = {1999},
  doi       = {10.1017/CBO9780511549533},
  note      = {\url{https://doi.org/10.1017/CBO9780511549533}}
}

@phdthesis{McFarlandThesis,
  author = {McFarland, R. L.},
  title  = {On multipliers of abelian difference sets},
  school = {Ohio State University},
  type   = {{PhD} dissertation},
  year   = {1970},
  note   = {OhioLINK ETD \texttt{osu1486662399718989}. Chapter III, Lemma 10 and Theorem 1, Chapter IV, Theorem 4, and Chapter V, Lemma 16, pp. 65-66 and Theorem 6, consulted by a machine review of December 2026}
}

@misc{Tan2026CW,
  author = {Tan, M. M.},
  title  = {Character and multiplier obstructions for circulant weighing matrices},
  howpublished = {arXiv:2608.18468v2},
  year   = {2026}
}

@article{schmidt1999,
  author  = {Schmidt, B.},
  title   = {Cyclotomic integers and finite geometry},
  journal = {J. Amer. Math. Soc.},
  volume  = {12},
  number  = {4},
  pages   = {929--952},
  year    = {1999},
  doi     = {10.1090/S0894-0347-99-00298-2},
  note    = {\url{https://doi.org/10.1090/S0894-0347-99-00298-2}}
}

@article{leungschmidt16,
  author  = {Leung, Ka Hin and Schmidt, Bernhard},
  title   = {The anti-field-descent method},
  journal = {J. Combin. Theory Ser. A},
  volume  = {139},
  pages   = {87--131},
  year    = {2016},
  doi     = {10.1016/j.jcta.2015.11.005},
  note    = {\url{https://doi.org/10.1016/j.jcta.2015.11.005}}
}

@article{Gerlich2005,
  author  = {Gerlich, G.},
  title   = {A note on the multiplier conjecture},
  journal = {J. Geom.},
  volume  = {82},
  number  = {1--2},
  year    = {2005},
  pages   = {63--70},
  doi     = {10.1007/s00022-004-1720-8},
  note    = {\url{https://doi.org/10.1007/s00022-004-1720-8}}
}

@article{ArasuEtAlWeight16,
  author  = {Arasu, K. T. and Leung, K. H. and Ma, S. L. and Nabavi, A. and Ray-Chaudhuri, D. K.},
  title   = {Determination of all possible orders of weight 16 circulant weighing matrices},
  journal = {Finite Fields Appl.},
  volume  = {12},
  number  = {4},
  year    = {2006},
  pages   = {498--538},
  doi     = {10.1016/j.ffa.2005.06.009},
  note    = {\url{https://doi.org/10.1016/j.ffa.2005.06.009}}
}

@article{BestKharaghaniRamp,
  author  = {Best, D. and Kharaghani, H. and Ramp, H.},
  title   = {On unit weighing matrices with small weight},
  journal = {Discrete Math.},
  volume  = {313},
  number  = {7},
  year    = {2013},
  pages   = {855--864},
  doi     = {10.1016/j.disc.2012.12.022},
  note    = {arXiv:1209.4581v2, whose numbering is used; \url{https://doi.org/10.1016/j.disc.2012.12.022}}
}

@misc{Dinkale,
  author = {Dinkale, A.},
  title  = {Signed difference sets},
  howpublished = {Public repository \url{https://github.com/abhidinkale/signed-difference-sets}, commit \texttt{3de508e0} (2 December 2026)},
  year   = {2026}
}

@misc{Stapleton,
  author = {Stapleton, M. D.},
  title  = {Settling 3,924 live 2026 open signed difference sets},
  howpublished = {Zenodo, \url{https://doi.org/10.5281/zenodo.24971475} (8 December 2026)},
  year   = {2026}
}

@article{ArasuMa1998,
  author  = {Arasu, K. T. and Ma, S. L.},
  title   = {Abelian difference sets without self-conjugacy},
  journal = {Des. Codes Cryptogr.},
  volume  = {15},
  number  = {3},
  year    = {1998},
  pages   = {223--230},
  doi     = {10.1023/A:1008323907194},
  note    = {\url{https://doi.org/10.1023/A:1008323907194}}
}

@misc{Patton2026,
  author = {Patton, Luke Thomas},
  title  = {No abelian difference set with parameters $(26{,}059, 2{,}323, 207)$},
  howpublished = {Preprints.org, \url{https://www.preprints.org/manuscript/202612.2085}, version 1, 18 December 2026},
  year   = {2026}
}

@article{Bruck1955,
  author  = {Bruck, R. H.},
  title   = {Difference sets in a finite group},
  journal = {Trans. Amer. Math. Soc.},
  volume  = {78},
  year    = {1955},
  pages   = {464--481},
  doi     = {10.1090/S0002-9947-1955-0069791-3},
  note    = {\url{https://doi.org/10.1090/S0002-9947-1955-0069791-3}}
}

@article{McFarland1965,
  author  = {McFarland, R. L.},
  title   = {A generalization of a result of {N}ewman on multipliers of difference sets},
  journal = {J. Res. Nat. Bur. Standards Sect. B},
  volume  = {69B},
  number  = {4},
  year    = {1965},
  pages   = {319~ff.},
  note    = {\url{https://nvlpubs.nist.gov/nistpubs/jres/69B/jresv69Bn4p319_A1b.pdf}}
}

@misc{GordonAI,
  author = {Gordon, D. M.},
  title  = {{AI} results},
  howpublished = {La Jolla Combinatorics Repository, \url{https://dmgordon.org/AI_Results/}, page of 23 December 2026},
  year   = {2026}
}

\end{document}